\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{amssymb,microtype,booktabs}
\usepackage{mathtools,needspace,array}
\usepackage{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={Sharp constants for Fourier factorization defects: universal ceilings, strong mixing and interaction measures},pdfsubject={Article and GHZ proof supplement, Zenodo version 3, 17 November 2026},pdfkeywords={Characteristic functions, strong mixing, multilinear constants, GHZ}}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}\newcommand{\T}{\mathbb T}\newcommand{\Cov}{\mathrm{Cov}}
\allowdisplaybreaks
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\odd}{\mathcal O}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Corr}{\operatorname{Corr}}

\begin{document}
\raggedbottom
\title[Sharp constants for Fourier factorization defects]{Sharp constants for Fourier factorization defects:\\ universal ceilings, strong mixing and interaction measures}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{Independent Researcher, Lithuania. Email: \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}. ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}.}
\thanks{DOI: \href{https://doi.org/10.5281/zenodo.24293935}{10.5281/zenodo.24293935}.}
\date{17 November 2026}
\begin{abstract}
The size of a Fourier factorization defect depends both on the admissible
probability laws and on the class of observables used to test them. We determine
sharp comparison constants while keeping these two restrictions separate.
Under strong mixing, the covariance constant for real Hilbert-space observables
of dimension $k$ is $4K_G(k)$; for complex scalars it is $4\sqrt2$.
For several factors we determine the sharp small-mixing slope. For multilinear
forms real on real functions, the sharp real and complex factors are $2^n$
and $2^n\kappa_n$. The proof companion determines the planar GHZ constant
$\kappa_n$ for $n\ge4$ and gives a computer-assisted lower bound
$\kappa_3\ge2.0351194490139527\ldots$.
For the different, centred interaction we determine every dimension-dependent
constant $L_d$, including its equality cases, disk and conditional extensions,
and an all-order asymptotic remainder. The proofs pair a bound on the relevant
test class with a probability law attaining it. In the centred problem this
pairing is explicit: after fixing the means, an affine majorant supplies the
bound and its contacts determine the extremizing law. No independence or
symmetry of that law is assumed. The mixing and centred-interaction results
do not depend on the three-party computer verification.
\end{abstract}

\maketitle

\begin{center}
\begin{minipage}{0.93\textwidth}\footnotesize
\phantomsection\label{sec:author-ai-disclosure}
\textbf{AI assistance disclosure.} AI systems used in the research and manuscript workflow included
\href{https://openai.com/index/gpt-5-6/}{OpenAI GPT-5.6 Sol} and
\href{https://www.anthropic.com/claude-opus-5-5}{Anthropic Claude Opus 5.5}.
They were used for mathematical exploration, proof development and critique, symbolic and numerical verification,
literature search, and manuscript drafting and editing. AI systems are not authors. The author reviewed the
mathematical statements and proofs and takes full responsibility for the content.
\end{minipage}
\end{center}
\medskip

\enlargethispage{3pt}

\section{Introduction}\label{sec:intro}
Characteristic functions turn independence into factorization: random blocks $X_1,\dots,X_d$ are mutually independent if and only if
$\varphi_X(t_1,\dots,t_d)=\prod_j\varphi_{X_j}(t_j)$ for all $t$, and the uniform size of the \emph{factorization defect}
\[D_d(X)=\sup_{t}\Bigl|\varphi_X(t_1,\dots,t_d)-\prod_j\varphi_{X_j}(t_j)\Bigr|\]
is the dependence functional used here in an unnormalised block convention.
The supremum-based approach to characteristic-function dependence for scalar
coordinates was studied by Kharin and Martinevskii in 2002
\cite{KharinMartinevskii2002}. For a later two-block treatment, see
Dani\v{u}sis et al.\ \cite{Daniusis2025}. At fixed frequencies,
$Z_j=e^{i\langle t_j,X_j\rangle}$ are unimodular and $D_d$ becomes the multilinear defect
\[G_d(Z)=\Bigl|\E\prod_{j=1}^dZ_j-\prod_{j=1}^d\E Z_j\Bigr|,\qquad|Z_j|\le1.\]
Paper I \cite{PaperI} proves that $\sup G_d=\sup_XD_d(X)=C_d:=\max_{0\le\theta\le\pi/d}\{\cos^d\theta-\cos d\theta\}$, that the same constant is
sharp for the sub-independence and one-variable defects, and that $C_d\uparrow2$. The present paper asks how the sharp constant changes when
additional structure is imposed, and it records where the universal ceiling applies directly.

\medskip\noindent\textbf{The question and the proof mechanism.}
A useful sharp inequality has to preserve the restrictions that give its
constant a meaning. A bound for a relaxed tensor problem is not yet sharp
for probability laws; a construction with the right value is not yet extremal
against all observables. We therefore use the same two-step discipline throughout:
first compare the permitted test classes, then realize equality by an actual
law or prove that the proposed extremizer is admissible. This is a common
proof strategy, not an assertion that all the constants below are the norm
of the same object.

For two $\sigma$-fields, the zero row and column sums of the partition
covariance matrix turn the mixing coefficient into a sign norm. Grothendieck's
comparison with vector tests gives $4K_G(k)$, and a positive tensor lift proves
that no smaller factor is possible (Section~\ref{sec:mixing}). The familiar
real factor $4$ becomes $4\sqrt2$ for complex scalars; the corresponding
three-dimensional value remains tied to the unknown exact $K_G(3)$.
For sequentially mixed factors, telescoping supplies the upper slope and an
explicit Markov law makes the leading contributions add without cancellation
(Section~\ref{sec:several}). The sharp slope is not a formula for the entire
mixing-budget profile.

For several $\sigma$-fields at once, a parity lift identifies the exact
real and complex comparison factors as $2^n$ and $2^n\kappa_n$
(Section~\ref{sec:multi}). The constant $\kappa_n$ concerns multilinear
forms real on real functions; this restriction is part of the theorem.
Its harmonic computation is developed in the GHZ proof companion~\cite{GHZCompanion}: a local
square-wave model gives an upper bound, and a functional of local norm at
most one gives the reverse bound. The bounds coincide for $n\ge4$.
For $n=3$, the finite $D_{41}$ witness gives a strictly smaller lower bound
with a computer-assisted norm proof. Neither its value at contact strategies
nor its arithmetic coefficients alone prove that norm.

The remaining questions change either the phase alphabet or the interaction
itself. Restricting phases lowers the original ceiling
(Section~\ref{sec:phases}). By contrast, centring each coordinate gives
$L_2=L_3=1$ and $L_d=\Lambda_d$ for $d\ge4$, with
$L_d\sim2^d/(ed)$ (Section~\ref{sec:lancaster}). Thus centring does not
preserve the dimension-free ceiling $C_d<2$. The even-order proof uses a
scalar chord; the odd-order proof must preserve cancellation between the two
signs. In both cases we optimize a majorant on each fibre of fixed means,
not a symmetrized replacement of an arbitrary law. The contact conditions
then give the equality cases. Appendix~\ref{app:odd-centred} supplies the
complete odd-order argument, including the separate fifth order.

The later applications in Section~\ref{sec:apps} use the original ceiling
again. Section~\ref{sec:open} separates the remaining budget and interaction
problems from the constants determined here. In particular, the centred
Lancaster result does not determine the corresponding ordinary cumulant or
Streitberg extremum.

\medskip\noindent\textbf{Relation to the literature.} For real bounded variables the constant $4$ goes back to Ibragimov \cite{Ibragimov1962} and is sharp.
For complex variables, the lemma of Volkonskii and Rozanov \cite{VolkonskiiRozanov1959} is stated with the constant $16$, obtained by splitting into real
and imaginary parts, and Bradley and Bryc \cite[Theorem~4.1(v)]{BradleyBryc1985} obtain $36$ from a general interpolation argument and note that
Dvoretzky \cite[Lemma~5.3]{Dvoretzky1972} had the constant $2\pi$; in the form $\E|\E(\xi\mid\mathcal G)-\E\xi|\le2\pi\alpha$ for $|\xi|\le1$ this is the version
used in the literature on invariance principles. For Hilbert-space valued variables, Dehling and Philipp \cite[Lemma~2.2]{DehlingPhilipp1982} used
Grothendieck's inequality \cite{Grothendieck1953,Pisier2012} to reduce mean-zero variables to the scalar case (see \cite[Section~4.3]{BradleyBryc1985});
in Bradley's terminology \cite[Section~1.2]{Bradley2005} this gives the equivalence of $R^H_{\infty,\infty}$ with $\alpha$. Theorem~\ref{thm:hilbert} applies
Grothendieck's inequality directly to the covariance matrix of two partitions, which has zero row and column sums; this removes the centring, keeps
track of the dimension, and, together with the matching lower bound, gives the exact constant. For $B=\ell^\infty,\ell^1,c_0$, Bradley, Bryc and Janson
\cite{BBJ1987} showed $R^B_{\infty,\infty}=2\beta$; their study of norms of the covariance bilinear form \cite{BradleyBryc1985,BBJ1987b} is the natural
framework for Theorem~\ref{thm:banach}. The extremal pair in
Corollary~\ref{cor:complex} is built on the CHSH matrix, whose vector-to-sign ratio $\sqrt2$ is Tsirelson's bound \cite{Tsirelson1980}. Lancaster
interactions and their kernel tests are discussed in \cite{Streitberg1990,Sejdinovic2013}.

\section{The universal ceiling}\label{sec:ceiling}
This section fixes the benchmark against which the restricted problems are
compared. We recall only the results of \cite{PaperI} used below; their proofs
are given there. The mean profile describes the unrestricted phase geometry,
whereas the next sections impose mixing, multilinear, or centring constraints.
A change of constraint must therefore be checked before the ceiling is reused.
\begin{theorem}[{\cite[Thms~2.1, 3.1, 4.1, 4.3 and Cor.~4.2]{PaperI}}]\label{thm:Cd}
For $d\ge2$ and complex $|Z_j|\le1$, $G_d(Z)\le C_d$, and the bound is attained by $Z_j=e^{i\varepsilon\theta_d^*}$ with a common fair sign $\varepsilon$ and the
unique maximizer $0<\theta_d^*\le\pi/d$, with $\theta_2^*=\pi/2$ and $\theta_d^*<\pi/d$ for $d\ge3$. The same constant is the sharp supremum of $D_d$, of the sub-independence defect
$\sup_t|\varphi_{X_1+\dots+X_d}(t)-\prod_j\varphi_{X_j}(t)|$, and of the one-variable defect $\sup_t|\varphi_X(dt)-\varphi_X(t)^d|$. Moreover
$C_d=\|T_d-x^d\|_{L^\infty[-1,1]}$, $C_2=1$, $C_3=2/\sqrt3$, $C_4=9/7$, and $C_d\uparrow2$.
\end{theorem}
The two diagonal assertions are immediate consequences of the unrestricted
bound: sub-independence restricts the joint frequencies to $(t,\ldots,t)$,
and the one-variable defect further sets $X_1=\cdots=X_d=X$.
Both attain $C_d$ for $X_j=\varepsilon$ and $t=\theta_d^*$.
More precisely \cite[Thm~2.1]{PaperI}, if $|\E Z_j|=r_j$ are prescribed, the sharp bound is the profile
\[\mathcal C_d(r_1,\dots,r_d)=\prod_jr_j-\cos\Bigl(\min\Bigl\{\sum_j\arccos r_j,\ \pi\Bigr\}\Bigr),\]
whose maximum over $[0,1]^d$ is $C_d$; for $d=2$ it equals $\sqrt{(1-r_1^2)(1-r_2^2)}$.
For real $|X_j|\le1$ the sharp constant is $1+(1-2/d)^d$ \cite[Prop.~8.1]{PaperI}, and every Gaussian law satisfies $D_d\le1$, with $D_d<1$ when its joint covariance is positive definite. The normalized
coefficient $D_d(X)/C_d$ takes values in $[0,1]$ and vanishes exactly under mutual independence; its unrestricted empirical version degenerates
\cite[Props.~2.1--2.2]{P11}.
For the Gaussian assertion, write the defect as
$|e^{-t^\top\Sigma t/2}-e^{-t^\top B t/2}|$, where $B$ is the block diagonal
of $\Sigma$. It is at most one. If $\Sigma\succ0$, both terms vanish at
infinity and their continuous difference is strictly smaller than one on
any fixed compact set. Singularity matters: $X_1=X_2=Z$ with $Z$ standard
normal has $D_2=1$, approached at frequencies $(t,-t)$.

\section{Covariance under strong mixing: the Grothendieck constant}\label{sec:mixing}
For $\sigma$-fields $\mathcal F,\mathcal G$ let $\alpha(\mathcal F,\mathcal G)=\sup\{|\mathbb P(A\cap B)-\mathbb P(A)\mathbb P(B)|:A\in\mathcal F,B\in\mathcal G\}$.
For $k\in\{1,2,\dots\}\cup\{\infty\}$ let $K_G(k)$ be the \emph{real Grothendieck constant of order $k$}: the least $K$ such that for all $m,n$, all real
$m\times n$ matrices $(a_{rs})$ and all $x_r,y_s$ in the unit ball of $\mathbb R^k$ (of $\ell^2$ if $k=\infty$),
\begin{equation}\label{eq:GI}
\Bigl|\sum_{r,s}a_{rs}\langle x_r,y_s\rangle\Bigr|\le K\max_{\sigma\in\{\pm1\}^m,\ \tau\in\{\pm1\}^n}\sum_{r,s}a_{rs}\sigma_r\tau_s .
\end{equation}
Then $K_G(1)=1$, $K_G(2)=\sqrt2$ \cite{Krivine1979}, $K_G(k)$ is nondecreasing, and $K_G(\infty)=K_G$, the real Grothendieck constant, with
$1.676<K_G\le\pi/(2\log(1+\sqrt2))\approx1.782$ \cite{Krivine1979,Pisier2012}. (Replacing the unit sphere by the unit ball does not change the supremum,
since the left side is affine in each vector.)

For a real Hilbert space $H$ and $a\in(0,\frac14]$ put
\[c_H(a)=\sup\bigl\{|\E\langle X,Y\rangle-\langle\E X,\E Y\rangle|:\ \|X\|\le1,\ \|Y\|\le1\ \text{a.s.},\ \alpha(\sigma(X),\sigma(Y))\le a\bigr\},\]
the supremum over all probability spaces and all (strongly measurable) $H$-valued $X,Y$.
\begin{theorem}\label{thm:hilbert}
Let $H$ be a real Hilbert space of dimension $k\in\{1,2,\dots\}\cup\{\infty\}$. Then for all $\mathcal F$-measurable $X$ and $\mathcal G$-measurable $Y$
with values in $H$,
\begin{equation}\label{eq:hilbert}
|\E\langle X,Y\rangle-\langle\E X,\E Y\rangle|\le4K_G(k)\,\alpha(\mathcal F,\mathcal G)\,\|\|X\|\|_\infty\|\|Y\|\|_\infty ,
\end{equation}
and the constant is optimal: $c_H(a)\le4K_G(k)\,a$ for all $a$, and $c_H(a)/a\to4K_G(k)$ as $a\downarrow0$.
\end{theorem}
\begin{proof}\emph{Upper bound.} By homogeneity let $\|X\|,\|Y\|\le1$. Simple functions are dense in $L^1(\Omega,\mathcal F;H)$, and composing with the
radial retraction onto the unit ball (a $1$-Lipschitz map) keeps them in the ball; since both sides of \eqref{eq:hilbert} change by at most
$2\E\|X-X'\|+2\E\|Y-Y'\|$ under such replacements, it suffices to take $X=\sum_rx_r\mathbf 1_{A_r}$ and $Y=\sum_sy_s\mathbf 1_{B_s}$ with finite partitions
$\{A_r\}\subset\mathcal F$, $\{B_s\}\subset\mathcal G$ and $\|x_r\|,\|y_s\|\le1$. Then
\[\E\langle X,Y\rangle-\langle\E X,\E Y\rangle=\sum_{r,s}\mu_{rs}\langle x_r,y_s\rangle,\qquad\mu_{rs}=\mathbb P(A_r\cap B_s)-\mathbb P(A_r)\mathbb P(B_s),\]
and the vectors lie in a subspace of dimension at most $k$. By \eqref{eq:GI} the modulus is at most $K_G(k)\max_{\sigma,\tau}\sum\mu_{rs}\sigma_r\tau_s$.
The rows and columns of $\mu$ sum to zero, so for $\sigma=2\mathbf 1_A-1$, $\tau=2\mathbf 1_B-1$ with $A=\bigcup_{\sigma_r=1}A_r$, $B=\bigcup_{\tau_s=1}B_s$,
\begin{equation}\label{eq:signs}
\sum_{r,s}\mu_{rs}\sigma_r\tau_s=4\bigl(\mathbb P(A\cap B)-\mathbb P(A)\mathbb P(B)\bigr)\le4\alpha(\mathcal F,\mathcal G).
\end{equation}

\emph{Sharpness.} Fix $\eta>0$, a real $m\times n$ matrix $M\ne0$ with $\max|M_{rs}|\le1$ and unit vectors $x_r,y_s\in H$ in a $k$-dimensional subspace
such that $\sum M_{rs}\langle x_r,y_s\rangle\ge(K_G(k)-\eta)\|M\|$, where $\|M\|=\max_{\sigma,\tau}\sigma^\top M\tau$. Let $J=\bigl(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\bigr)$
and $N=J\otimes M$, indexed by $(p,r)$ and $(q,s)$ with $p,q\in\{1,2\}$, and put $\epsilon_1=1$, $\epsilon_2=-1$. The rows and columns of $N$ sum to zero,
\[\sum N_{(p,r),(q,s)}\langle\epsilon_px_r,\epsilon_qy_s\rangle=\Bigl(\sum_{p,q}J_{pq}\epsilon_p\epsilon_q\Bigr)\sum_{r,s}M_{rs}\langle x_r,y_s\rangle=4\sum_{r,s}M_{rs}\langle x_r,y_s\rangle,\]
and for sign vectors $\sigma=(\sigma^1,\sigma^2)$, $\tau=(\tau^1,\tau^2)$ one has $\sigma^\top N\tau=(\sigma^1-\sigma^2)^\top M(\tau^1-\tau^2)\le4\|M\|$, since
$\frac12(\sigma^1-\sigma^2)\in\{-1,0,1\}^m$ and $u\mapsto u^\top Mv$ is maximized over $[-1,1]^m$ at sign vectors. For $0<\varepsilon\le1/(4mn)$ let the pair of
indices have the law $\frac1{4mn}+\varepsilon N$ (a probability, with uniform marginals), and let $X=\epsilon_px_r$, $Y=\epsilon_qy_s$. Then $\E X=\E Y=0$ and
$\E\langle X,Y\rangle=4\varepsilon\sum M_{rs}\langle x_r,y_s\rangle$, while by \eqref{eq:signs} applied to the partitions by indices,
$\alpha(\sigma(X),\sigma(Y))\le\varepsilon\max_{\sigma,\tau}\frac14\sigma^\top N\tau\le\varepsilon\|M\|$. Hence $c_H(a)\ge4(K_G(k)-\eta)a$ for $a=\varepsilon\|M\|$ small.
\end{proof}
\begin{corollary}[complex and real variables]\label{cor:complex}
If $X$ is $\mathcal F$-measurable and $Y$ is $\mathcal G$-measurable with $|X|,|Y|\le1$, then $|\Cov(X,Y)|\le4\sqrt2\,\alpha(\mathcal F,\mathcal G)$ for
complex and $\le4\alpha(\mathcal F,\mathcal G)$ for real variables. Both constants are attained: for complex variables $\sup|\Cov(X,Y)|=4\sqrt2\,a$ over
$\alpha\le a$, for every $a\in(0,\frac18]$.
\end{corollary}
\begin{proof}$|\Cov(X,Y)|=\max_\varphi\mathrm{Re}(e^{i\varphi}\Cov(X,Y))$, and $\mathrm{Re}(e^{i\varphi}xy)=\langle u(x),v_\varphi(y)\rangle$ with
$u(x)=(\mathrm{Re}\,x,\mathrm{Im}\,x)$ and $v_\varphi(y)=(\mathrm{Re}(e^{i\varphi}y),-\mathrm{Im}(e^{i\varphi}y))$, norm-preserving maps into $\mathbb R^2$. Apply
Theorem~\ref{thm:hilbert} with $k=2$ and $K_G(2)=\sqrt2$, and with $k=1$. For attainment take $M=\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$ (the CHSH
matrix, $\|M\|=2$) and, in complex notation, $x=(1,-i)$, $y=(e^{i\pi/4},e^{-i\pi/4})$: then $\sum M_{rs}x_ry_s=2\sqrt2$, and the construction above with
$\varepsilon\le\frac1{16}$ gives four-point variables with $\Cov=8\sqrt2\,\varepsilon$ and $\alpha=2\varepsilon$ (equality in \eqref{eq:signs} holds for the full
partitions, whose atoms carry distinct values). For real variables take $X=2\mathbf 1_A-1$, $Y=2\mathbf 1_B-1$.\end{proof}
\begin{remark}\label{rem:hilbert}
(o) Taking $\eta=\overline{\mathrm{sgn}}(\E(\xi\mid\mathcal G)-\E\xi)$ shows that $\sup_\eta|\Cov(\xi,\eta)|=\E|\E(\xi\mid\mathcal G)-\E\xi|$ over $\mathcal G$-measurable
$|\eta|\le1$. Hence Corollary~\ref{cor:complex} is the sharp form of Dvoretzky's inequality: $\E|\E(\xi\mid\mathcal G)-\E\xi|\le4\sqrt2\,\alpha(\sigma(\xi),\mathcal G)$
for complex $|\xi|\le1$, and $4\sqrt2$ cannot be replaced by a smaller constant.

(a) If $H$ is a complex Hilbert space of complex dimension $k$, then $|\E\langle X,Y\rangle-\langle\E X,\E Y\rangle|=\max_\varphi\mathrm{Re}(\cdot)$ and
$\mathrm{Re}\langle e^{i\varphi}x,y\rangle$ is the real inner product of the realifications, which are isometric in $\mathbb R^{2k}$; conversely every real
configuration in $\mathbb R^{2k}$ arises this way. Hence the sharp constant is $4K_G(2k)$; for $k=1$ this is Corollary~\ref{cor:complex}.

(a$'$) The tensor factor $J$ in the proof of sharpness is the two-point mechanism of the earlier papers \cite{PaperI,Marginals}: the extremal variables are
$X=\epsilon_px_r$, $Y=\epsilon_qy_s$, whose sign indices $(p,q)$ form a pair of correlated fair signs, exactly as the common fair sign $\varepsilon$ produces the
extremizer of $C_d$ in Theorem~\ref{thm:Cd}. Grothendieck's inequality then chooses the configuration $(x_r),(y_s)$ on which the signs act.

(b) By Theorem~\ref{thm:hilbert}, determining the optimal covariance constant under strong mixing for $\mathbb R^3$-valued bounded random vectors is
equivalent to determining $K_G(3)$, which is open.

(c) Four-point laws suffice for $k\le2$; for larger $k$ the extremal configurations are those of Grothendieck's inequality, lifted by the tensor
factor $J$, which is what makes the covariance matrix $\mu$ have zero marginals.
\end{remark}

\noindent\textbf{Banach spaces.} Let $B\ne\{0\}$ be a real Banach space with dual $B^*$, and define $\gamma_B\in[1,\infty]$ as the least constant in
\eqref{eq:GI} with $x_r$ in the unit ball of $B$, $y_s$ in the unit ball of $B^*$ and $\langle x_r,y_s\rangle=y_s(x_r)$. Following
\cite[Section~1.2]{Bradley2005}, let $R^B(\mathcal F,\mathcal G)=\sup|\E\langle X,Y\rangle-\langle\E X,\E Y\rangle|$ over simple $\mathcal F$-measurable $X$
and $\mathcal G$-measurable $Y$ with values in the unit balls of $B$ and $B^*$.
\begin{theorem}\label{thm:banach}
$R^B(\mathcal F,\mathcal G)\le4\gamma_B\,\alpha(\mathcal F,\mathcal G)$ for all $\sigma$-fields, and $\sup R^B(\mathcal F,\mathcal G)/\alpha(\mathcal F,\mathcal G)=4\gamma_B$.
Moreover $R^B\ge\alpha$ whenever $B\ne\{0\}$. Consequently, if $\gamma_B<\infty$ then $R^B$ and $\alpha$ are equivalent measures of dependence, with
$\alpha\le R^B\le4\gamma_B\alpha$.
\end{theorem}
\begin{proof}The proof of Theorem~\ref{thm:hilbert} uses only bilinearity of the pairing and the definition of the constant, so it applies verbatim
(for simple variables no approximation is needed). For $R^B\ge\alpha$ take a unit vector $x\in B$ and, by the Hahn--Banach theorem, $y\in B^*$ with $\|y\|=1=y(x)$, and put
$X=x\mathbf 1_A$, $Y=y\mathbf 1_{B'}$: then $\E\langle X,Y\rangle-\langle\E X,\E Y\rangle=\mathbb P(A\cap B')-\mathbb P(A)\mathbb P(B')$.\end{proof}
\begin{proposition}\label{prop:lp}
$\gamma_{\ell^p}=\infty$ for every $p\in[1,\infty]\setminus\{2\}$, while $\gamma_{\ell^2}=K_G$. Consequently $R^{\ell^p}_{\infty,\infty}$ is not linearly dominated by
$\alpha$ for $p\ne2$.
\end{proposition}
\begin{proof}Let $H_n$ be an $n\times n$ Hadamard matrix ($n=2^m$); since its operator norm is $\sqrt n$, $\|H_n\|=\max_{\sigma,\tau}\sigma^\top H_n\tau\le n^{3/2}$. For
$2<p\le\infty$ take $x_r=n^{-1/p}(H_n)_{r\cdot}\in\ell^p_n$ (norm $1$) and $y_s=e_s^*$ (norm $1$ in $\ell^q_n$): then $\sum(H_n)_{rs}y_s(x_r)=n^{-1/p}\sum(H_n)_{rs}^2=n^{2-1/p}$,
so the ratio in the definition of $\gamma_{\ell^p}$ is at least $n^{1/2-1/p}\to\infty$. For $1\le p<2$ interchange the roles: $x_r=e_r\in\ell^p_n$ and
$y_s=n^{-1/q}(H_n)_{\cdot s}\in\ell^q_n$ give the ratio $n^{1/2-1/q}\to\infty$. Finite sections embed isometrically, and $\gamma_{\ell^2}=K_G(\infty)$ by definition.
The last statement follows from Theorem~\ref{thm:banach}.\end{proof}
\begin{remark}For $B=\ell^\infty$ one may even take $x_r(s)=\mathrm{sgn}\,M_{rs}$ and coordinate functionals $y_s$, which gives
$\sum M_{rs}\langle x_r,y_s\rangle=\sum|M_{rs}|$; this is consistent with $R^{\ell^\infty}=2\beta$ \cite{BBJ1987}, a measure not dominated by $\alpha$. Theorem~\ref{thm:banach} thus answers Question~1 of \cite{Bradley2005} affirmatively for every
space with $\gamma_B<\infty$: for instance every Hilbert space, where $\gamma_H=K_G(\dim H)$, and every space isomorphic to a Hilbert space $H$, with
$\gamma_B\le\|T\|\,\|T^{-1}\|\,K_G(\dim H)$ for an isomorphism $T:B\to H$ (write $y(x)=\langle(T^{-1})^*y,Tx\rangle$); in particular every finite-dimensional
space. When $\gamma_B=\infty$ it only shows that a domination of $R^B$ by $\alpha$, if it holds, cannot be linear.
\end{remark}

\section{Products of several factors}\label{sec:several}
The two-block estimate controls one error in factorization. To combine several
blocks we first expose those errors by telescoping, then ask whether one law
can make all of them nearly extremal at the same time. The latter requirement
is the sharpness problem; it is not answered by adding upper bounds.
For complex $|Z_j|\le1$ put $\Pi_j=Z_1\cdots Z_j$ and $\alpha_j=\alpha(\sigma(Z_1,\dots,Z_{j-1}),\sigma(Z_j))$, $2\le j\le d$. The telescoping identity
\begin{equation}\label{eq:tele}
\E\Pi_d-\prod_{j=1}^d\E Z_j=\sum_{j=2}^d\Cov(\Pi_{j-1},Z_j)\prod_{k=j+1}^d\E Z_k
\end{equation}
follows from $\E\Pi_j=\Cov(\Pi_{j-1},Z_j)+\E\Pi_{j-1}\E Z_j$.
\begin{corollary}[Volkonskii--Rozanov with a ceiling]\label{cor:vr}
\[\Bigl|\E\prod_jZ_j-\prod_j\E Z_j\Bigr|\le\min\Bigl\{4\sqrt2\sum_{j=2}^d\alpha_j,\ C_d\Bigr\};\]
for real variables $4\sqrt2$ can be replaced by $4$ and $C_d$ by $1+(1-2/d)^d$.
\end{corollary}
\begin{proof}Apply Corollary~\ref{cor:complex} to each term of \eqref{eq:tele}, using $\sigma(\Pi_{j-1})\subset\sigma(Z_1,\dots,Z_{j-1})$ and $|\E Z_k|\le1$,
and Theorem~\ref{thm:Cd} (or \cite[Prop.~8.1]{PaperI}) for the ceiling.\end{proof}
\noindent Compared with the constants $16(d-1)$ of \cite{VolkonskiiRozanov1959} and $2\pi(d-1)$ obtained from Dvoretzky's inequality, the slope is
$4\sqrt2(d-1)$. The next theorem shows that it cannot be improved further. If the moduli $r_j=|\E Z_j|$ are known, the same identity combines with the
exact profile of \cite{PaperI}:
\begin{corollary}[mixing and profile]\label{cor:profile}
With $r_j=|\E Z_j|$,
\[\Bigl|\E\prod_jZ_j-\prod_j\E Z_j\Bigr|\le\min\Bigl\{4\sqrt2\sum_{j=2}^d\alpha_j\prod_{k=j+1}^dr_k,\ \ \mathcal C_d(r_1,\dots,r_d)\Bigr\}.\]
\end{corollary}
\begin{proof}In \eqref{eq:tele}, $|\prod_{k>j}\E Z_k|=\prod_{k>j}r_k$; the second bound is \cite[Thm~2.1]{PaperI}.\end{proof}
\begin{theorem}[sharp small-mixing slope]\label{thm:slope}
Let $V_d(a)$ be the supremum of $|\E\prod_jZ_j-\prod_j\E Z_j|$ over complex $|Z_j|\le1$ with $\alpha_j\le a$ for $2\le j\le d$, and $V_d^{\mathbb R}(a)$ the
same over real variables. Then $V_2(a)=4\sqrt2\,a$ for $a\le\frac18$, and for $d\ge3$
\[4\sqrt2(d-1)a\Bigl(1-\tfrac92(d-2)a\Bigr)\le V_d(a)\le4\sqrt2(d-1)a\qquad(0<a\le\tfrac1{72d}),\]
\[4(d-1)a\Bigl(1-\tfrac52(d-2)a\Bigr)\le V_d^{\mathbb R}(a)\le4(d-1)a\qquad(0<a\le\tfrac1{20d}).\]
In particular $V_d(a)/a\to4\sqrt2(d-1)$ and $V_d^{\mathbb R}(a)/a\to4(d-1)$ as $a\downarrow0$.
\end{theorem}
\begin{proof}The upper bounds are Corollary~\ref{cor:vr}, and $V_2$ is Corollary~\ref{cor:complex}. For the lower bound (complex case) let
$\omega=e^{i\pi/4}$, $x^0=(1,-i,-1,i)$, $y^0=(\omega,\bar\omega,-\omega,-\bar\omega)$, and let $N=J\otimes M$ be the $4\times4$ matrix of
Corollary~\ref{cor:complex}, so that $\sum_{r,s}N_{rs}x^0_ry^0_s=8\sqrt2$ and $\max_{A,B}|N(A\times B)|=2$. Put $\varepsilon=a/2$.

We construct a Markov chain in which $Z_j$ depends on the past only through $\Pi_{j-1}$. Let $Z_1$ be uniform on $\{x^0_r\}$, and let $(Z_1,Z_2)$ take the value
$(x^0_r,y^0_s)$ with probability $\frac1{16}+\varepsilon N_{rs}$. Then $\Pi_2$ takes values in $\omega\mu_4=\{\omega x^0_r\}$. For $j\ge3$, suppose that $\Pi_{j-1}$
takes the values $\omega x^0_r$ with probabilities $p_r\ge p_{\min}>0$; let $\delta_j=4\varepsilon/p_{\min}$ and let $Z_j$ take the values
$z_s=\bar\omega y^0_s=(1,-i,-1,i)$ with probabilities $q=(1-\frac34\delta_j,\frac14\delta_j,\frac14\delta_j,\frac14\delta_j)$, coupled with $\Pi_{j-1}$ by
$\mathbb P(\Pi_{j-1}=\omega x^0_r,Z_j=z_s)=p_rq_s+\varepsilon N_{rs}\ge0$, and conditionally independent of $Z_1,\dots,Z_{j-2}$ given $\Pi_{j-1}$. Then
$\Pi_j=\Pi_{j-1}Z_j\in\omega\mu_4$ again.

\emph{Mixing coefficients.} If $Z_j$ is conditionally independent of the past given $\Pi_{j-1}$, then for $A\in\sigma(Z_1,\dots,Z_{j-1})$ and $B\in\sigma(Z_j)$,
$\mathbb P(A\cap B)-\mathbb P(A)\mathbb P(B)=\Cov(g(\Pi_{j-1}),\mathbf 1_B)$ with $g=\mathbb P(A\mid\Pi_{j-1})\in[0,1]$, and
$\Cov(g,\mathbf 1_B)=\int_0^1\Cov(\mathbf 1_{\{g>u\}},\mathbf 1_B)\,du$; hence $\alpha_j=\alpha(\sigma(\Pi_{j-1}),\sigma(Z_j))=\varepsilon\max_{A,B}|N(A\times B)|=2\varepsilon=a$.

\emph{Covariances and means.} By construction $\Cov(\Pi_{j-1},Z_j)=\varepsilon\sum N_{rs}(\omega x^0_r)(\bar\omega y^0_s)=8\sqrt2\,\varepsilon=4\sqrt2\,a$ for every
$j\ge2$ (for $j=2$ without the rotation), a positive real number, and $\E Z_j=1-\delta_j$ for $j\ge3$, since the four values $z_s$ sum to zero.

\emph{Control of $p_{\min}$.} $\Pi_1$ is uniform. The law of $\Pi_j$ is $\mathbb P(\Pi_j=v)=\sum_rp_rq_{s(r,v)}+\varepsilon\sum_rN_{r,s(r,v)}$, where
$s(r,v)$ is the index with $\omega x^0_rz_s=v$ (for $j=2$, $x^0_ry^0_s=v$); the first sum is an average of the $p_r$, hence at least $p_{\min}$, and the
second is at least $-4\varepsilon=-2a$. Thus the smallest probability of $\Pi_{j-1}$ is at least $\frac14-2a(j-2)\ge\frac14-2ad\ge\frac29$ for $a\le\frac1{72d}$,
so $\delta_j\le9a$ (and $\frac34\delta_j<1$).
These estimates also justify every transition probability in the induction.
For $s\ge2$, $p_rq_s\ge p_{\min}\delta_j/4=\varepsilon$.
For the first column,
$p_rq_1\ge(2/9)(1-27a/4)>\varepsilon$
under $a\le1/(72d)$, $d\ge3$. Since $|N_{rs}|\le1$, all entries
$p_rq_s+\varepsilon N_{rs}$ are nonnegative. The initial
$1/16+\varepsilon N_{rs}$ are nonnegative under the same restriction.

\emph{Conclusion.} By \eqref{eq:tele}, all terms are positive and
\[\E\prod Z_j-\prod\E Z_j=4\sqrt2\,a\sum_{j=2}^d\prod_{k=j+1}^d(1-\delta_k)\ge4\sqrt2\,a\sum_{j=2}^d\bigl(1-9a(d-j)\bigr)\]
and the last sum equals $(d-1)(1-\frac92(d-2)a)$.
The real case is identical with $x^0=y^0=z=(1,-1)$, $N=J$ (so $\sum N_{rs}x^0_ry^0_s=4$ and $\max|N(A\times B)|=1$), $\varepsilon=a$, $Z_1$ a fair sign,
$q=(1-\frac12\delta_j,\frac12\delta_j)$ with $\delta_j=2\varepsilon/p_{\min}$, $\E Z_j=1-\delta_j$, $\Cov=4a$, and $p_{\min}\ge\frac12-2ad\ge\frac25$ for
$a\le\frac1{20d}$, so $\delta_j\le5a$.\end{proof}
\begin{remark}
The construction is probabilistically exact; the lower estimate loses
only the explicit products of the subsequent means. The layer-cake
argument in the proof establishes $\alpha_j=a$ for every step, without
a supplementary enumeration of events.
\end{remark}
\noindent\textbf{Block sums.} Let $S=B_1+\dots+B_k$ be a sum of blocks of a strongly mixing sequence, separated by gaps of length $m$, and $Z_j=e^{itB_j}$.
Corollary~\ref{cor:vr} gives $|\varphi_S(t)-\prod_j\varphi_{B_j}(t)|\le\min\{4\sqrt2(k-1)\alpha(m),\,C_k\}$. Estimates of this type are the first step of
blocking arguments in limit theorems for dependent sequences \cite{VolkonskiiRozanov1959,Jakubowski1993,BJMW2011}. The ceiling $C_k$ cannot be improved
(Theorem~\ref{thm:Cd}); the constant $4\sqrt2$ per block cannot be improved for the sequential coefficients of Corollary~\ref{cor:vr} (Theorem~\ref{thm:slope}),
while for the coefficients $\alpha(m)$ of a stationary sequence, which control the whole future, we do not claim sharpness.

\section{Several \texorpdfstring{$\sigma$}{sigma}-fields: sharp constants and the GHZ state}\label{sec:multi}
Section~\ref{sec:several} used the sequential coefficients $\alpha_j$. Measures of dependence between $n$ $\sigma$-fields at once go back to
Statulevi\v{c}ius, \v{Z}urbenko and Mase (see \cite{Mase1982} and \cite[Sec.~4.2]{BradleyBryc1985}); the natural analogue of $\alpha$ is
\[\alpha^{(n)}(\mathcal F_1,\dots,\mathcal F_n)=\sup\Bigl|\mathbb P\Bigl(\bigcap_kA_k\Bigr)-\prod_k\mathbb P(A_k)\Bigr|,\qquad A_k\in\mathcal F_k.\]
Following \cite{BradleyBryc1985}, for an $n$-linear form $B$ on simple functions, measurable with respect to $\mathcal F_1,\dots,\mathcal F_n$ and real on real
functions, let $d_\infty(B)=\sup|B(\mathbf 1_{A_1},\dots,\mathbf 1_{A_n})|$ and let $\|B\|^{\mathbb K}$ be the supremum of $|B(f_1,\dots,f_n)|$ over simple
$\mathbb K$-valued $f_k$ with $|f_k|\le1$. For the product defect $\Delta_n(f)=\E\prod_kf_k-\prod_k\E f_k$ one has $d_\infty(\Delta_n)=\alpha^{(n)}$.
Bradley and Bryc proved $\|B\|^{\mathbb C}\le6^n d_\infty(B)$ and noted that the constant is not sharp \cite[Thm~3.5 and the remark after it]{BradleyBryc1985}.
The sharp constants are governed by the quantity
\[\kappa_n=\sup_{m\ge1}\ \sup_{L}\ \frac{\max\{|L_{\mathbb C}(z_1,\dots,z_n)|:\ z_k\in\T^m\}}{\max\{|L(x_1,\dots,x_n)|:\ x_k\in\{\pm1\}^m\}},\]
the supremum being over nonzero real $n$-linear forms $L$ on $\mathbb R^m\times\dots\times\mathbb R^m$ and $L_{\mathbb C}$ denoting the complex extension. In this section $\kappa_n$ is a Bell/multilinear complexification constant, not the fixed-marginal phase profile $\kappa_d(F)$ studied in P02.
\begin{theorem}\label{thm:multi}
For every $n$-linear form $B$ that is real on real functions,
\[\|B\|^{\mathbb R}\le2^n\,d_\infty(B),\qquad\|B\|^{\mathbb C}\le2^n\kappa_n\,d_\infty(B).\]
Both constants are sharp, already for $B=\Delta_n$ and for the joint cumulant $B=\mathrm{Cum}_n$. In particular, for simple $\mathcal F_k$-measurable $f_k$ with
$|f_k|\le1$,
\[\Bigl|\E\prod_kf_k-\prod_k\E f_k\Bigr|\le2^n\alpha^{(n)}\ \ (\text{real}),\qquad\le2^n\kappa_n\,\alpha^{(n)}\ \ (\text{complex}),\]
and neither constant can be lowered.
\end{theorem}
\begin{proof}\emph{Upper bounds.} Refine to finite partitions $\{E_{k,r}\}_r$ generating the relevant parts of $\mathcal F_k$ and write $f_k=\sum_rz_k(r)\mathbf 1_{E_{k,r}}$.
Then $B(f)=L_{\mathbb C}(z_1,\dots,z_n)$ for the real form $L$ with coefficients $B(\mathbf 1_{E_{1,r_1}},\dots,\mathbf 1_{E_{n,r_n}})$. By multilinearity the
supremum over $|z_k(r)|\le1$ is attained on $\T^m$ (complex case) or on $\{\pm1\}^m$ (real case), so $\|B\|^{\mathbb C}\le\kappa_n\|B\|^{\mathbb R}$ and
$\|B\|^{\mathbb R}$ is a supremum over $\{\pm1\}$-valued $\sigma_k=\mathbf 1_{A_k}-\mathbf 1_{A_k^c}$. Expanding $B(\sigma_1,\dots,\sigma_n)$ gives $2^n$ terms
$\pm B(\mathbf 1_{A_1^{\pm}},\dots,\mathbf 1_{A_n^{\pm}})$, each of modulus at most $d_\infty(B)$.

\emph{Sharpness.} Let $T$ be a real tensor on $[m]^n$ and let $(p_k,r_k)\in\{\pm1\}\times[m]$ be the coordinates of $\Omega=(\{\pm1\}\times[m])^n$, with
$\mathcal F_k=\sigma(p_k,r_k)$ and
\[\mathbb P(p,r)=(2m)^{-n}+\varepsilon\Bigl(\prod_kp_k\Bigr)T(r),\qquad0<\varepsilon\le(2m)^{-n}/\max|T|.\]
Summing over any $p_k$ kills the second term, so every proper subfamily of the coordinates is uniformly distributed and independent; hence all terms of
$\mathrm{Cum}_n$ other than $\E\prod_kf_k$ reduce to $\prod_k\E f_k$ and $\mathrm{Cum}_n=\Delta_n=\varepsilon\sum_{p,r}(\prod_kp_k)T(r)\prod_kf_k(p_k,r_k)$. For
indicators, $\sum_{p_k}p_k\mathbf 1_{A_k}(p_k,r_k)=u_k(r_k)\in\{-1,0,1\}$, so $d_\infty=\varepsilon\max_{u_k\in[-1,1]^m}|T(u_1,\dots,u_n)|=\varepsilon\|T\|_{\pm1}$.
For $f_k(p,r)=p\,z_k(r)$ one gets $\Delta_n=\varepsilon2^nT_{\mathbb C}(z_1,\dots,z_n)$. Taking $m=1$, $T=1$ gives the ratio $2^n$ in the real case; taking
the supremum over $T$ and $z_k\in\T^m$ gives $2^n\kappa_n$.\end{proof}
\noindent For $n=2$ this is Corollary~\ref{cor:complex} again: $\kappa_2=\sqrt2$ by Krivine's $K_G(2)=\sqrt2$ \cite{Krivine1979}, giving $4$ and $4\sqrt2$.
The extremal law is the common-sign mechanism of Theorem~\ref{thm:Cd} in multiplicative form: a parity $\prod_kp_k$ of fair signs, lifting an arbitrary
real tensor.

\medskip\noindent\textbf{The constant $\kappa_n$ and the GHZ state.} If $z_k(r)=e^{i\theta_{k,r}}$, then
$\mathrm{Re}\,L_{\mathbb C}(z)=\sum L_{r}\cos(\theta_{1,r_1}+\dots+\theta_{n,r_n})$, and $\cos(\theta_1+\dots+\theta_n)$ is the correlation of the
$n$-qubit Greenberger--Horne--Zeilinger state for the planar observables $\cos\theta_k\,\sigma_x+\sin\theta_k\,\sigma_y$ \cite{Mermin1990}. Rotating one $z_k$
makes $L_{\mathbb C}(z)$ real, so $\kappa_n$ is exactly the largest violation factor of full-correlation Bell inequalities by the GHZ state with planar
measurements, i.e.\ $\kappa_n=1/v^{\mathrm{GHZ}_n}_{XY}$, the inverse of its white-noise nonlocality threshold. (With vanishing marginals, averaging a local
model over the flips of an even number of outcomes removes all lower-order correlators, so the full and the correlation-only thresholds coincide.)
\medskip\noindent\textbf{The two sides of sharpness.}
For any fixed finite sets of settings, let $\mathcal L$ be the convex hull
of deterministic sign tensors. Its polar description gives
$\gamma_{\mathcal L}(G)=\max_{h_{\mathcal L}(A)\le1}\langle A,G\rangle$.
A local model for $G/Q$ proves an upper bound $Q$; an admissible functional
with value $Q$ proves the reverse bound. In the continuous formulation,
vertex inversion makes the difference an explicit nonnegative sum.
The companion proves the finite-to-continuous passage constructively,
including the bound
\[
 \cos(\pi/L)\operatorname{sinc}(\pi/L)^n\kappa_n
 \le\kappa_{n,L}^{\rm grid}\le\kappa_n
\]
for even $L\ge4$. Here the middle quantity uses a common uniform grid and
is not asserted to equal its lower bound. This gives a quantitative passage
to finite scenarios, not a replacement for the full norm proof.

\medskip\noindent\textbf{The harmonic argument.}
Write
\[
 \mathcal K_n=\frac12(\pi/2)^n
       \frac{\zeta(n)}{(1+2^{-n})\zeta(2n)}.
\]
This is not the factorization ceiling $C_d$. A mixture of square-wave convolutions, with coefficients obtained by M\"obius inversion, proves $\kappa_n\le\mathcal K_n$. For the reverse inequality, the supplement constructs a diagonal Fourier functional whose first coefficient is $\mathcal K_n$. Any violation of its local norm would force every response close to a square wave. Different leading frequencies are excluded by one separation estimate; a common frequency is handled by its total defect. This yields the exact formula for $n\ge4$. At $n=3$ the same first-order tail diverges, and one instead studies finite signed witnesses. The finite $D_{41}$ witness and its complete norm proof are described below.

\begin{proposition}\label{prop:kappa}
(i) $\kappa_1=1$ and $\kappa_2=\sqrt2$.

(ii) If $m=2$, the supremum in the definition of $\kappa_n$ equals $2^{(n-1)/2}$ for every $n$.

(iii) $\kappa_n\le\sqrt2\,(\pi/2)^{n-2}$ for $n\ge2$.

(iv) $\displaystyle B_{41}\le\kappa_3\le\frac{105\zeta(3)}{2\pi^3}<2.03533$. For every $n\ge4$, $\kappa_n>2^{(n-1)/2}$. The explicit coefficient $B_{41}$ is given in \eqref{eq:mainL3} below.

(v) For every $n\ge2$, $\kappa_n\le\dfrac{(\pi/2)^n\,\zeta(n)}{2(1+2^{-n})\,\zeta(2n)}$; in particular $\kappa_3\le\dfrac{105\,\zeta(3)}{2\pi^3}$ and $\kappa_4\le\dfrac{105}{34}$.

(vi) For every $n\ge1$, $\kappa_n\ge\frac12(\pi/2)^n$. Consequently $\frac12(\pi/2)^n\le\kappa_n\le\frac12(\pi/2)^n\prod_{p>2}(1+p^{-n})$, so $\kappa_n=\frac12(\pi/2)^n\bigl(1+O(3^{-n})\bigr)$.

(vii) For every integer $n\ge4$,
\[
 \kappa_n=\frac{(\pi/2)^n\zeta(n)}{2(1+2^{-n})\zeta(2n)}.
\]
This is a supremum over all finite numbers of settings, not a statement of attainment at one fixed number; in particular $\kappa_4=105/34$.
\end{proposition}
\begin{proof}(i) For $n=1$ both suprema equal $\sum|L_r|$. For $n=2$, $\mathrm{Re}(z_rw_s)$ is the inner product of $(\mathrm{Re}\,z_r,\mathrm{Im}\,z_r)$ and
$(\mathrm{Re}\,w_s,-\mathrm{Im}\,w_s)$, so $\kappa_2=K_G(2)=\sqrt2$.

(ii) For $u\in\mathbb C^2$ put $u^\pm=(u_1\pm u_2)/2$; then $L(u_1,\dots,u_n)=\sum_{\sigma\in\{\pm\}^n}c_\sigma\prod_ku_k^{\sigma_k}$ with real $c_\sigma$. For
$x\in\{\pm1\}^2$ exactly one of $x^\pm$ is nonzero and equals $\pm1$, so the real maximum is $c:=\max_\sigma|c_\sigma|$. For $z=(e^{i\alpha},e^{i\beta})$,
$z^+=e^{i\gamma}\cos\delta$ and $z^-=ie^{i\gamma}\sin\delta$ with $\gamma=(\alpha+\beta)/2$, $\delta=(\alpha-\beta)/2$. Hence
$|L_{\mathbb C}(z)|^2=R^2+I^2$, where $R$ and $I$ collect the terms with an even and an odd number of minus signs, and $|R|\le cE$, $|I|\le cO$ with
$E\pm O=\prod_k(a_k\pm b_k)$, $a_k=|\cos\delta_k|$, $b_k=|\sin\delta_k|$. Thus $|L_{\mathbb C}|^2\le\frac{c^2}2\bigl[\prod_k(1+s_k)+\prod_k(1-s_k)\bigr]$ with
$s_k=|\sin2\delta_k|\in[0,1]$; the bracket is affine in each $s_k$ and its maximum over $[0,1]^n$ is $2^n$. Equality holds for $\delta_k=\pi/4$ and
$c_\sigma=(-1)^{\lfloor|\sigma|_-/2\rfloor}$, the Mermin--Ardehali--Belinski\u{\i}--Klyshko form \cite{Mermin1990,WernerWolf2001}.

(iii) If $c\in\mathbb C^m$ and $\psi$ is uniform on $[0,2\pi)$, then $\E_\psi\sum_r|\mathrm{Re}(e^{-i\psi}c_r)|=\frac2\pi\sum_r|c_r|$, so some $x\in\{\pm1\}^m$
satisfies $|\sum_rc_rx_r|\ge\frac2\pi\sum_r|c_r|=\frac2\pi\max_{z\in\T^m}|\sum_rc_rz_r|$. Replacing $z_1,\dots,z_{n-2}$ successively by sign vectors costs at
most $(\pi/2)^{n-2}$; the remaining form in $(z_{n-1},z_n)$ has real coefficients, and (i) applies.

(iv) The companion's Theorem~\ref{S-D-thm:D41} proves the full
norm of the finite $D_{41}$ witness, whose first Bell coefficient is $B_{41}$.
Its analytic reduction preserves the arithmetic signs, and the remaining
inequalities are checked with exact rational witnesses. The constructive
finite-setting transfer in companion Lemma~\ref{S-lem:cell-transfer} yields
finite tensors with value $B_{41}\operatorname{sinc}(\pi/L)^3$ for even
$L\ge44$. Letting $L\to\infty$ proves the stated lower bound. For the
strict Mermin comparison when $n\ge4$, the bound in (vi) already suffices:
its ratio to $2^{(n-1)/2}$ increases by $\pi/(2\sqrt2)>1$.

(v) For odd $k$ let $q_k(\theta)=\operatorname{sgn}\cos(k\theta)$, and let $\lambda_1,\dots,\lambda_{n-1}$ be independent and uniform on $[0,2\pi)$. The outcomes $A_i=q_k(\theta_i-\lambda_i)$ ($i<n$) and $A_n=q_k(\theta_n+\lambda_1+\dots+\lambda_{n-1})$ form a local model with $\E\prod_iA_i=F_k(\theta_1+\dots+\theta_n)$, where $F_k=q_k*\dots*q_k$ is the $n$-fold normalised convolution; flipping one outcome gives $-F_k$. Since $\operatorname{sgn}\cos\theta=\frac4\pi\sum_{j\ \mathrm{odd}}\chi(j)\cos(j\theta)/j$ with $\chi$ the non-principal character modulo $4$, we get $F_k(S)=2(2/\pi)^n\sum_{j\ \mathrm{odd}}\chi(j)^nj^{-n}\cos(jkS)$. The function $a(j)=\chi(j)^nj^{-n}$ on odd integers is completely multiplicative, so its Dirichlet inverse is $\mu(j)a(j)$; hence $\cos S=\sum_{k\ \mathrm{odd}}c_kF_k(S)$ with $c_k=\frac12(\pi/2)^n\mu(k)\chi(k)^nk^{-n}$, the series converging uniformly because $\sum|c_k|<\infty$ and $|F_k|\le1$ (both sides have the same Fourier coefficients). Therefore $v\cos S$ with $v=1/\sum_k|c_k|$ is a convex combination of the local models $\pm F_k$, valid for all planar settings, and $\kappa_n\le\sum_k|c_k|=\frac12(\pi/2)^n\prod_{p>2}(1+p^{-n})=\frac{(\pi/2)^n\zeta(n)}{2(1+2^{-n})\zeta(2n)}$. For $n=3$, $\zeta(6)=\pi^6/945$ gives $105\zeta(3)/(2\pi^3)$; for $n=4$, $\zeta(4)/\zeta(8)=105/\pi^4$ gives $105/34$.

(vi) This is the functional Bell inequality of \.Zukowski \cite{Zukowski1993,SenDeSenZukowski2002}. For a deterministic strategy with outcomes $A_i(\theta_i)\in\{\pm1\}$, $(2\pi)^{-n}\int\prod_iA_i(\theta_i)\cos(\theta_1+\dots+\theta_n)\,d\theta=\mathrm{Re}\prod_i\hat A_i(1)$ with $|\hat A_i(1)|\le2/\pi$, the bound being attained by $\operatorname{sgn}\cos$; averaging, every local model has this pairing at most $(2/\pi)^n$, whereas $v\cos(\theta_1+\dots+\theta_n)$ gives $v/2$. Hence $v^{\mathrm{GHZ}_n}_{XY}\le2(2/\pi)^n$; approximating the integrals by Riemann sums over regularly spaced settings gives the same bound for finitely many settings, so $\kappa_n\ge\frac12(\pi/2)^n$. The product $\prod_{p>2}(1+p^{-n})=\zeta(n)/((1+2^{-n})\zeta(2n))$ equals $1+3^{-n}+O(5^{-n})$.

(vii) The supplement, Theorem~\ref{S-thm:largen}, proves the reverse norm bound. Its Lemma~\ref{S-lem:line} and Proposition~\ref{S-prop:budget} localize a possible violation. Proposition~\ref{S-prop:mixed} excludes different leading frequencies without a least-common-multiple case analysis. The common-frequency proof uses one local estimate for all $n\ge5$. Only $n=4$ needs Lemma~\ref{S-lem:sharpenergy}, now in the simple form $\sum_{N>0}|\pi\widehat g(N)|^4\le7a^{3/2}$; the localization gives total cost $A<13/250$. Finally Lemma~\ref{S-lem:finite} transfers the continuous functional to finite real Bell tensors. None of these steps depends on the three-party witness or a finite computational certificate. Together with (v), this proves (vii).\end{proof}
\begin{corollary}\label{cor:BB}
For the subclass of multilinear forms that take real values on real functions, the sharp real and complex comparison constants established here are $2^n$ and $2^n/v^{\mathrm{GHZ}_n}_{XY}$. Bradley--Bryc\cite[Thm~3.5(i)]{BradleyBryc1985} treats a broader class of multilinear forms; the present sharp identification is not asserted for that broader class. Numerically,
$c_2=4\sqrt2\approx5.66$ (instead of $36$), $8B_{41}\le c_3\le420\zeta(3)/\pi^3<16.2827$ (instead of $216$), and for $n\ge4$, $2^{(3n-1)/2}<c_n\le\pi^n\zeta(n)/(2(1+2^{-n})\zeta(2n))$; asymptotically $c_n=2^n\kappa_n=\frac12\pi^n\bigl(1+O(3^{-n})\bigr)$. For every $n\ge4$, the upper bound is attained as a supremum:
\[c_n=\frac{\pi^n\zeta(n)}{2(1+2^{-n})\zeta(2n)}.\]
\end{corollary}
\noindent Thus the sharp mixing constant for $n$ $\sigma$-fields is a Bell-nonlocality constant: the two-setting value $2^{(3n-1)/2}$ corresponds to Mermin's
inequality, and every improvement of the noise robustness of the GHZ state raises the constant. Determining $\kappa_3$ exactly is equivalent to determining the
planar nonlocality threshold of the three-qubit GHZ state, a problem studied numerically in \cite{DesignolleFW2023,DesignolleVP2024}.

For comparison, the companion also proves a bound without a filtering
loss when the origin of one equally spaced grid may be optimized:
\[
 \operatorname{sinc}\!\left(\frac\pi{2N}\right)^n\kappa_n
 \le\kappa_{n,N}^{\rm rot}\le\kappa_n,
 \qquad
 \kappa_n-\kappa_{n,N}^{\rm rot}
 \le\frac{n\pi^2}{24N^2}\kappa_n.
\]
Here $N\ge2$ is the number of half-circle settings per party.
The superscript distinguishes this class from a prescribed common grid;
no exact finite-setting optimum is claimed. The proof uses direct cell
integration, its alias formula and averaging a single grid origin.

\subsection{The three-party witness and the common-budget proof}\label{sec:threeparty}
The companion derives the critical pair from bounded measurable responses
using balanced transfers and a positive mixture of fractional windows. Its
uniform pair budget is the proved rational bound $13/250$. The finite
window checks use that same bound; the probability model is not replaced
by arbitrary densities of a prescribed cost.

Let $D_{41}$ be the odd squarefree integers at most $41$:
\[
 D_{41}=\{1,3,5,7,11,13,15,17,19,21,23,29,31,33,35,37,39,41\}.
\]
The current lower bound is
\begin{equation}\label{eq:mainL3}
 \begin{gathered}
 B_{41}=\frac{\pi^3}{16}\sum_{k\in D_{41}}k^{-3}
       =2.0351194490139527\ldots,\\
 B_{41}\le\kappa_3\le\frac{105\zeta(3)}{2\pi^3}.
 \end{gathered}
\end{equation}
The inverse visibility therefore lies between these constants; equivalently,
\[
0.4913209555546416\ldots\le v^{\mathrm{GHZ}_3}_{XY}
\le0.4913716492093453\ldots.
\] These endpoints do not coincide.

Put $z_N(f)=(\pi/2)\widehat f(N)$ and
$S_D(N)=\sum_{m:Nm\in D}m^{-3}$. The witness is
\[
 V_D(f_1,f_2,f_3)=\sum_{N\ \mathrm{odd}}\mu(N)\chi(N)S_D(N)
                       \Re\prod_{j=1}^3z_N(f_j).
\]
A finite divisor identity gives
$V_D(q_k,q_k,q_k)=\mu(k)\chi(k)\mathbf1_D(k)$.
These values locate the desired contacts; they do not prove the norm on
all responses. The companion proves $|V_{D_{41}}|\le1$ on the entire
measurable class, by analytic reduction and directed rational verification. It first localizes a possible violation spectrally, then
uses defect budgets at the possible frequencies. Near the first frequency,
absolute harmonic bounds are too expensive: signed compensation is kept
through exact elimination of one response and Peano profiles. The exact
half-period variation formula makes this reduction independent of the total
phase, removing three auxiliary phase inequalities. Atomic and
window bounds finish this region. The proof includes 564 exact checks for
the vertex part and 85 for the small-cost signed part; they are part of the
proof, not a numerical search over response functions.

The last-response step is an exact $L^\infty$--$L^1$ dual identity,
valid for measurable responses. The subsequent positivity still uses the
geometry and balance of the actual window pieces: a nonnegative density
with the same small cosine budget need not be admissible. The companion
makes this distinction explicit in Remark~\ref{S-D-rem:budget-not-sufficient}.

There is also a concrete finite-setting consequence. Cell integration of
this degree-$41$ multiplier at $L=260$, followed by exact antipodal
grouping, gives an explicit real tensor with only $130$ settings per party,
sign norm at most one and cosine value
\[
 B_{41}\operatorname{sinc}(\pi/260)^3
       =2.03497088992741\ldots,
\]
already above the earlier published endpoint $2.03496815354849\ldots$.
The strict comparison follows with rational arithmetic from
$\operatorname{sinc}x\ge1-x^2/6$ and $\pi<22/7$.
The construction uses 18 rational multipliers and a cyclic trigonometric
formula with algebraic entries. It does not assert minimality of $130$
settings or a new value of $\kappa_3$.

The earlier K7 construction is preserved in the history of the proof
supplement. The present value uses a different witness and does not infer
its norm from the older numerical bound. Likewise, the finite witness is
not an admissible functional on the full infinite face: it has zero contact
values at squarefree indices above $41$. The arithmetic barriers for that
infinite problem are discussed separately in \cite{RH2026}; none is used
in this finite norm theorem.

\noindent In the large-window part of the companion (Lemma~\ref{S-D-lem:fw}), balancing the end is
expressed by two trigonometric moments. It preserves the signed quadratic
remainder rather than paying separately for holes, shifts and imbalance.
The existing numerical envelopes use a weaker conservative consequence;
no change of the Bell coefficients or of the lower bound is involved.

\section{Restricted phase sets}\label{sec:phases}
We now restrict the values of the phase variables rather than their mixing
coefficients. This is a different constraint from fixing the number of
measurement settings in the GHZ problem. The unrestricted ceiling remains an
upper bound, while rounding an extremizing angle gives a quantitative lower
bound for a finite phase alphabet.
If the phases take values in a closed subgroup of the circle, the sharp constant can only decrease. For $n\ge2$ let $\mu_n$ be the $n$-th roots of unity and
$c_d(n)=\sup G_d(Z)$ over $\mu_n$-valued $Z_1,\dots,Z_d$. By Theorem~\ref{thm:Cd}, $c_d(n)\le C_d$, and $c_d(n)\le c_d(n')$ if $n\mid n'$.
\begin{proposition}\label{prop:roots}
(i) $c_2(n)=1$ for all $n\ge2$, and $c_d(2)=1+(1-2/d)^d$.

(ii) $c_d(n)\ge\max_{0\le k<n}|\cos(d\pi k/n)-\cos^d(\pi k/n)|$.

(iii) $C_d-\pi^2d^2/(4n^2)\le c_d(n)\le C_d$; in particular $c_d(n)\to C_d$. For $n=d+1$ and $d\ge4$, (ii) gives
$C_d-c_d(d+1)\le\pi^6/(4d^4)$, and $C_d-c_d(d+1)\le\pi^6/(8d^4)+O(d^{-5})$ as $d\to\infty$.
\end{proposition}
\begin{proof}(i) $c_2(n)\le C_2=1$, and $Z_1$ uniform on $\mu_n$ with $Z_2=\bar Z_1$ gives $\E Z_1Z_2=1$, $\E Z_1=0$. For $n=2$ the variables are real $\pm1$, and the
real constant of \cite[Prop.~8.1]{PaperI} is attained by $\pm1$-valued variables.

(ii) Let $\varepsilon$ be a fair sign and $Z_j=e^{i\pi k/n}e^{i\varepsilon\pi k/n}\in\{1,e^{2\pi ik/n}\}\subset\mu_n$. Multiplying each $Z_j$ by a constant of modulus
one does not change $G_d$, so $G_d(Z)=|\E e^{id\varepsilon\pi k/n}-(\E e^{i\varepsilon\pi k/n})^d|=|\cos(d\pi k/n)-\cos^d(\pi k/n)|$.

(iii) Let $g(\theta)=\cos^d\theta-\cos d\theta$ and $\theta^*_d\in(0,\pi/d]$ its maximizer (the endpoint occurs only for $d=2$), so $g'(\theta_d^*)=0$. Since
$g''=d(d-1)\cos^{d-2}\theta\sin^2\theta-d\cos^d\theta+d^2\cos d\theta$, $|g''|\le2d^2$. Choose $k$ with $|\pi k/n-\theta^*_d|\le\pi/(2n)$; by (ii) and Taylor's
formula, $c_d(n)\ge g(\pi k/n)\ge C_d-d^2(\pi/(2n))^2$. For $n=d+1$ and $k=1$ the value in (ii) is $\widetilde C_d=\cos\frac\pi{d+1}+\cos^d\frac\pi{d+1}$, and
$C_d-\widetilde C_d$ is bounded in \cite[Prop.~6.1]{PaperI} and computed asymptotically in \cite[Prop.~6.2]{PaperI}.\end{proof}
\noindent The common-sign construction is not always optimal. For $(d,n)=(3,4)$, write $Z_j=i^{k_j}$ and give the exponent triples
$(3,0,2),(0,2,3),(0,1,0),(1,1,3)$ the probabilities $\frac37,\frac4{21},\frac4{21},\frac4{21}$. An exact computation gives
\[G_3(Z)^2=\frac{101936960}{85766121}>\frac98=\Bigl(\cos\frac\pi4+\cos^3\frac\pi4\Bigr)^2,\]
so $c_3(4)\ge1.09020>1.06066$, the best common-sign value. Maximizing $G_d$ over all laws on $\mu_n^d$ (multi-start local optimization, which gives lower
bounds only) yields
\begin{center}\small\begin{tabular}{lccc}\toprule
$(d,n)$ & common-sign value (ii) & largest value found & $C_d$\\\midrule
$(3,3)$ & $9/8=1.12500$ & $1.12500$ & $1.15470$\\
$(4,4)$ & $5/4=1.25000$ & $1.25000$ & $1.28571$\\
$(3,4)$ & $1.06066$ & $1.09020$ & $1.15470$\\\bottomrule
\end{tabular}\end{center}
For $(3,4)$ the best law found numerically has the four support points above, with weights $(1-3u,u,u,u)$, $u\approx0.19055$, and three means of equal modulus
$\approx0.449$; it is not of common-sign type. We conjecture that the largest values found in the table are the exact optima; the numerical search does not establish a global upper bound. For a character $\chi$ of an
abelian group, the values $\chi(g)$ lie in $\mu_n$ or are dense in the circle; so for random elements $g_j$ and characters $\chi_j$ with values in $\mu_n$,
$|\E\prod\chi_j(g_j)-\prod\E\chi_j(g_j)|\le c_d(n)$. For groups of exponent two (e.g.\ $\mathbb F_2^m$) this is $1+(1-2/d)^d$, the sharp worst case of Matsui's
piling-up lemma \cite{Matsui1994} under arbitrary dependence \cite[Prop.~8.1]{PaperI}.

\section{Centred interactions: exact dimension-dependent constants}\label{sec:lancaster}
Centring removes lower-order terms, but it also changes the size of the
observable. The question is therefore not whether the old ceiling survives,
but which laws maximize the new mixed product. We construct an upper majorant
valid for every law with prescribed means, then identify when all its losses
vanish. The difference between even and odd order is a difference in the
phase cancellation that this majorant must retain.
The centred product differs from the factorization defect. Its Fourier form is
\[
 K_d(Z)=\E\prod_{j=1}^d(Z_j-\E Z_j),\qquad
 L_d=\max_{P\in\mathcal P(\T^d)}|K_d(P)|.
\]
There are no independence, symmetry, equal-marginal or finite-support assumptions.
No conjugations occur in this product. The maximum exists by weak compactness
and continuity of the finitely many moments. This is the centred Lancaster
functional; it is not an ordinary joint cumulant or the general Streitberg
interaction \cite{Streitberg1990,Sejdinovic2013}.

\begin{theorem}[Exact centred constants and equality]\label{thm:Ld}\label{prop:lanc}
One has $L_1=0$, $L_2=L_3=1$, and, for $d\ge4$,
\[
 \boxed{L_d=\Lambda_d:=2^d\max_{0\le p\le1/2}
       \{p(1-p)^d+(-1)^d(1-p)p^d\}.}
\]
For $d\ge4$ the maximizing $p_d$ is unique in $(0,1/2)$. Equality holds
exactly for $Z_j=u_jS$, $|u_j|=1$, where the same sign $S$ has
$\Pr(S=-1)=p_d$; simultaneous sign reversal is absorbed in the $u_j$.
For $d=2,3$ equality instead means $\E Z_j=0$ for all $j$ and
$\prod_jZ_j$ constant of modulus one almost surely. In particular
$L_4=4/3$ and $L_5=16/5^{5/4}$.
\end{theorem}

The upper bound is a dual estimate on each fibre of prescribed means, followed
by a scalar optimisation. The mean fibre must be fixed first: the original
centred functional is not linear in an arbitrary probability law.

\begin{lemma}[A centred affine majorant]\label{lem:centred-dual}
Fix $m_j=\E Z_j$ and a direction $\phi$. If, pointwise on $\T^d$,
\[
 \Re\left(e^{-i\phi}\prod_j(z_j-m_j)\right)
 \le a+\Re\sum_j\overline\lambda_j(z_j-m_j),
\]
then $\Re(e^{-i\phi}K_d)\le a$ for every law on that fibre. A law on the
contact set attaining the required means attains this bound.
\end{lemma}
\begin{proof}Integrate: every linear correction has expectation zero.\end{proof}
This certificate is explicit. It does not require an assertion that an
infinite-dimensional dual problem always attains its infimum.

\subsection{The scalar chord, small orders and even orders}
Rotate coordinates so $m_j=r_j\ge0$, and put
\[
 \psi_{d,r}(x)=(1+r^2-2rx)^{d/2},\quad
 F_d(r)=\frac{1+r}{2}(1-r)^d+\frac{1-r}{2}(1+r)^d.
\]
The chord $\ell_{d,r}$ of $\psi_{d,r}$ on $[-1,1]$ satisfies
\[
 |z-r|^d\le\ell_{d,r}(\Re z),\qquad
 \ell_{d,r}(r)=F_d(r).
\]
The one-variable absolute moment inequality is elementary; related sharp
normal-element estimates are classical \cite{Leka2015}. Combining the chords
with pointwise AM--GM gives a concrete affine majorant:
\[
 \Re\left(e^{-i\phi}\prod_j(z_j-r_j)\right)
 \le \frac1d\sum_j\ell_{d,r_j}(\Re z_j).
\]
For even $d$, its expected price is at most $\max_rF_d(r)=\Lambda_d$,
and the common biased sign attains it. For even $d\ge4$, equality can be
read step by step from the nonnegative remainders in
\eqref{eq:even-slack}. First, every $F_d(r_j)$ must attain its maximum;
uniqueness of the scalar maximiser gives the same $r_j=r_*>0$.
Second, strictness of the scalar chord for $0<r_*<1$ forces each rotated
$Z_j$ to lie in $\{-1,1\}$. Third, equality in AM--GM forces
$|Z_j-r_*|$ to coincide almost surely. Since $1-r_*\ne1+r_*$,
all signs coincide almost surely. Finally, $(S-r_*)^d>0$, so the
phase remainder vanishes for this common sign. This proves necessity
and sufficiency of the stated even-order equality form.

For $d=2$, Cauchy--Schwarz proves the assertion and its equality case.
For $d=3$, $F_3(r)=1-r^4$ gives $L_3\le1$ and forces all means to vanish
in equality. Then $|\E\prod_jZ_j|=1$ is equivalent to constancy of the
unit-modulus product. The next result records more than the value $L_3=1$: it measures exactly the
loss imposed by the largest mean. To see the right auxiliary expression,
first separate the third coordinate and remove the term that is constant in
the first two. The remaining two-coordinate fluctuation has a companion
square whose expectation completes it to one.

\begin{proposition}[The exact three-variable mean profile]\label{prop:L3profile}
For $0\le r\le1$,
\[
 \max_{\max_j|\E Z_j|=r}|K_3|=\sqrt{1-r^2}.
\]
\end{proposition}
\begin{proof}
For $|X|=|Y|=1$, $a=\E X$, $b=\E Y$, set
$F=XY-aY-bX$ and $G=\bar a X-\bar bY$. Since
$(X-a)(Y-b)=F+ab$, the constant $ab$ disappears when multiplied by
$Z-\E Z$. The two squared norms are
\[
 \E|F|^2=1-|a|^2-|b|^2+2\Re(a\bar b\,\E[Y\bar X]),
 \qquad
 \E|G|^2=|a|^2+|b|^2-2\Re(a\bar b\,\E[Y\bar X]).
\]
Their sum is one. Thus $K_3=\E[F(Z-\E Z)]$, and Cauchy--Schwarz gives
$|K_3|^2\le1-|\E Z|^2$. Permute the coordinates.
For attainment take independent fair signs $S,T$ and
$(Z_1,Z_2,Z_3)=(S,ST,r+i\sqrt{1-r^2}T)$.
\end{proof}

\subsection{A dual certificate with its exact slack}
The preceding upper bound is sharp only if every inequality used in it is
sharp. Rather than recover these conditions from a chain of inequalities,
we keep their nonnegative remainders in one identity. This also distinguishes
loss in the means, loss in the support, and cancellation of the product phase.
Let $W_j=Z_j-r_j$ and define
\[
 A=\E\left[\frac1d\sum_j|W_j|^d-\prod_j|W_j|\right],\qquad
 B=\E\prod_j|W_j|-\left|\E\prod_jW_j\right|.
\]
Both are nonnegative. For every even $d\ge4$ there is the exact decomposition
\begin{equation}\label{eq:even-slack}
 L_d-|K_d|=\frac1d\sum_j\{L_d-F_d(r_j)
       +\E[\ell_{d,r_j}(\Re Z_j)-\psi_{d,r_j}(\Re Z_j)]\}+A+B.
\end{equation}
Indeed, the expected chord equals $F_d(r_j)$, and the remaining terms telescope.
This is also a quantitative form of the equality argument. For $0<r<1$,
\[
 \ell_{d,r}(x)-\psi_{d,r}(x)
 \ge\frac{d(d-2)}2r^2(1-r)^{d-4}(1-x^2),
\]
since $\psi''_{d,r}\ge d(d-2)r^2(1-r)^{d-4}$ and subtracting this
quadratic curvature leaves a convex function. For $d=4$ this is an identity;
the endpoint $r=0$ follows directly, and for $d>4$ the endpoint $r=1$
is understood as the zero lower bound.

In particular, $F_4(r)=4/3-3(r^2-1/3)^2$. With $Y_j=\Im Z_j$,
\begin{equation}\label{eq:L4slack}
 \frac43-|K_4|=\frac34\sum_j(r_j^2-1/3)^2+
                    \sum_jr_j^2\E Y_j^2+A+B.
\end{equation}
The common sign with mean $1/\sqrt3$ attains $4/3$. The identity shows why:
radial mismatch, transverse energy, unequal magnitudes and phase cancellation
must all vanish. No finite search is used.

\subsection{Why odd orders require a different certificate}
The absolute chord gives a sum of the two signs, whereas the desired odd
moment is their difference. For example its absolute maximum at order five
is $(160\sqrt{10}-448)/27$, strictly greater than $16/5^{5/4}$.
Thus discarding phases before constructing the majorant loses sharpness.

After excluding mean vectors that cannot compete with the common sign,
Appendix~\ref{app:odd-centred} constructs an affine correction $J$ with
$\E J=0$ and a real affine radius $R$ such that
\[
 |P-J|\le R,\qquad
 P=\prod_j\frac{z_j-r_j}{1+r_j}.
\]
Writing $H=\prod_j(1+r_j)$, the price of this certificate is
\[
 C(r):=H\E R=\frac{1-\bar r}{2}\prod_j(1+r_j)
               -\frac{1+\bar r}{2}\prod_j(1-r_j),\qquad
 \bar r=d^{-1}\sum_jr_j.
\]
It is the \emph{price}, not the original law, that can then be smoothed to
an equal-mean vector. The appendix proves $C(r)\le\Lambda_d$ on the
necessary mean cube, separately for $d=5$ and odd $d\ge7$.
For $\phi=\arg\E(P-J)$ the exact identity
\begin{equation}\label{eq:odd-slack}
 C(r)-|K_d|=H\E[R-|P-J|]+H\E[|P-J|-\Re(e^{-i\phi}(P-J))]
\end{equation}
separates the pointwise contact loss and phase cancellation. The strict
remainders in the appendix force only the two common-sign contacts in
equality. This completes Theorem~\ref{thm:Ld}; no symmetry of the initial
law is assumed.

\subsection{Disk, conditional and asymptotic consequences}
The circle problem is the decisive one because a conditional lift to the
boundary preserves both the means and their centred mixed product. The lift
adds auxiliary randomness, not independence between the original coordinates.
It therefore gives sharp universal disk bounds without changing the
probabilistic question.
\begin{corollary}\label{cor:Ld-disks}
If $|X_j-c_j|\le R_j$ almost surely, then
\[
 \left|\E\prod_j(X_j-\E X_j)\right|\le L_d\prod_jR_j.
\]
The universal norm relative to $\prod_j\operatorname{rad}_\infty(X_j)$
is $L_d$, where $\operatorname{rad}_\infty(X)=\inf_c\|X-c\|_\infty$.
For $d\ge4$ and all $R_j>0$, equality in the displayed bound has exactly
the common-sign form $X_j=c_j+R_ju_jS$. The analogous conditional-centred
bound holds almost surely for regular conditional laws, with conditional
centres and bounds. Partial conjugations preserve the constant.
\end{corollary}
\begin{proof}
If some $R_j=0$, then $X_j$ is almost surely constant and both sides
of the asserted inequality vanish. Otherwise normalise to the unit disks.
Conditional on the entire original vector,
lift each coordinate to a circle-valued variable $U_j$ of that conditional
mean, using auxiliary signs independently. Then the centred mixed product
and all means are preserved. Apply Theorem~\ref{thm:Ld}. In equality the
lift has a common sign; $|\E U_i\overline{U_j}|=1$ and conditional
independence force the original coordinates to lie on their boundaries.
The minimal enclosing disk exists, proving the radius formulation.
Apply the same argument to each regular conditional law for the conditional
statement. On a fixed probability space the optimal event probability need
not be available; no fixed-space attainment is asserted.
\end{proof}

The exponential scale can be read from the common-sign law at
$p=1/(d+1)$. Its value and the absolute chord differ only by a
super-polynomially small relative term; expanding the leading value then
gives an all-order remainder without locating the exact optimum numerically.
\begin{proposition}[All-order asymptotic remainder]\label{prop:Ld-asymptotic}
For $d\ge4$ and every integer $m\ge1$,
\[
 \left|\log\frac{edL_d}{2^d}-
       \sum_{j=1}^{m}\frac{(-1)^j}{j(j+1)d^j}\right|
 \le\frac1{(m+1)(m+2)d^{m+1}}+3d^{1-d}.
\]
In particular,
\[
 L_d=\frac{2^d}{ed}\left(1-\frac1{2d}+\frac7{24d^2}
             -\frac3{16d^3}+\frac{743}{5760d^4}+O(d^{-5})\right).
\]
\end{proposition}
\begin{proof}
Put $\mathsf M_d=2^dd^d/(d+1)^{d+1}$ and $e_d=d^{1-d}$. Substitution
$p=1/(d+1)$ in the signed formula and the scalar chord imply
$\mathsf M_d(1-e_d)\le L_d<\mathsf M_d(1+ee_d)$. For the latter, the absolute scalar
maximizer has $p<1/d$ by Appendix~\ref{app:scalar-maximum}; the first term is at most $\mathsf M_d/2^d$, and the
second at most $(d-1)/d^{d+1}$; its relative ratio to $\mathsf M_d$ is
$e_d(1-1/d^2)(1+1/d)^d<ee_d$. Thus
$|\log(L_d/\mathsf M_d)|\le3e_d$. Finally
$\log(ed\mathsf M_d/2^d)=\sum_{j\ge1}(-1)^j/[j(j+1)d^j]$;
the alternating remainder and exponentiation prove the claims.
\end{proof}
There is no dimension-independent bound. This conclusion concerns the
centred interaction, not a resolution of the corresponding general
Streitberg or ordinary cumulant extremal problems.

\section{Further occurrences of the ceiling}\label{sec:apps}
We return here to the uncentred factorization defect. Each application
below is an instance of Theorem~\ref{thm:Cd}, not an application of the
centred constants $L_d$ or of the Bell constant $\kappa_n$. The stated
ceiling is sharp in the unrestricted class; additional marginal or empirical
constraints require their own hypotheses.

\noindent\emph{Phase coupling.} For phases $\vartheta_1,\dots,\vartheta_d$ and integer harmonics $n_j$, the excess coherence
$|\E e^{i\sum_jn_j\vartheta_j}-\prod_j\E e^{in_j\vartheta_j}|$ is at most $C_d$, so its ratio to $C_d$ is a normalized multi-phase coupling index,
complementing the bivariate phase-locking value \cite{Lachaux1999} and the trigonometric-moment tests for toroidal data \cite{GarciaPortugues}.

\noindent\emph{Frequency multiplication.} Multiplying a carrier frequency by $N$ multiplies its phase noise $\vartheta$, so the carrier amplitude is
$\E e^{iN\vartheta}$, whereas $N$ independent copies give $(\E e^{i\vartheta})^N$; the difference is the one-variable defect, at most $C_N$ for every
phase-noise law. For Gaussian phase noise it equals $e^{-N\sigma^2/2}-e^{-N^2\sigma^2/2}$.

\noindent\emph{Aggregation of risks.} If only the marginal laws of $X_1,\dots,X_d$ are known, replacing $\varphi_{X_1+\dots+X_d}$ by $\prod_j\varphi_{X_j}$
incurs an error at most $C_d$, attained by comonotone symmetric Bernoulli risks; fixing the marginal laws lowers the constant, as quantified in
\cite{Marginals}.

\noindent\emph{Convolution without independence.} Deconvolution rests on $\varphi_{X+U}=\varphi_X\varphi_U$, which holds exactly under sub-independence;
tests of this property use $\varphi_{X+U}-\varphi_X\varphi_U$ \cite{Schennach2019}, and Schennach observes that the error made by using the convolution
theorem without sub-independence is governed by the distance to sub-independence. This error can be quantified exactly: for $X_1+\dots+X_d$ it is at most
$C_d$ uniformly in $t$, with the sharp refinement $\mathcal C_d(|\varphi_{X_1}(t)|,\dots,|\varphi_{X_d}(t)|)$ at each $t$ \cite[Thm~2.1]{PaperI}, and the
smaller sharp constants of \cite{Marginals} when the marginal laws are fixed.

\noindent\emph{Indices of sub-independence.} The profile also gives the correct normalization of integrated indices. Yin \cite{Yin2026} defines, for
$X_1,\dots,X_n$ and a weight $\rho_\alpha(t)\propto|t|^{-\alpha-1}$, the ratio of $\int|\varphi_{X_1+\dots+X_n}-\prod_j\varphi_{X_j}|^2\rho_\alpha$ to
$\int\prod_j(1-|\varphi_{X_j}|^2)\rho_\alpha$, and proves that it lies in $[0,1]$ for $n=2$, where the pointwise bound
$|\varphi_{X_1+X_2}-\varphi_{X_1}\varphi_{X_2}|^2\le(1-|\varphi_{X_1}|^2)(1-|\varphi_{X_2}|^2)$ is the case $d=2$ of the profile. For $n\ge3$ the pointwise bound
fails: if $X_1=X_2=X_3$ is a fair sign, then $|\cos3t-\cos^3t|^2=9\cos^2t\sin^4t$, which exceeds $\sin^6t$ whenever $\tan^2t<9$, and the ratio equals
$3.00$ for $\alpha=1$ ($2.29$ and $4.08$ for $\alpha=\frac12,\frac32$). More explicitly,
for $0<\alpha<2$ this example has ratio
\[
 \frac{9(2^\alpha+2\cdot4^\alpha-6^\alpha)}
 {15\cdot2^\alpha-6\cdot4^\alpha+6^\alpha}.
\]
To obtain it, expand $\sin^6t$ and $\cos^2t\sin^4t$ into cosines
of $2t,4t,6t$ and use
$\int_0^\infty(1-\cos bt)t^{-1-\alpha}dt
 =b^\alpha\int_0^\infty(1-\cos t)t^{-1-\alpha}dt$;
the common positive factor cancels. Replacing the denominator by
$\int\mathcal C_n(|\varphi_{X_1}(t)|,\dots,|\varphi_{X_n}(t)|)^2\rho_\alpha(t)\,dt$ gives an index in $[0,1]$ for every $n$, and the pointwise bound behind it is sharp.

For unrestricted empirical suprema these statements require the hypotheses
of \cite[Props.~2.1--2.2]{P11}: coordinatewise rational independence gives
saturation at $C_d$ for even sample size, and the two-block case saturates
at $C_2=1$ for every sample size $N\ge2$. For $d\ge3$ and odd $N$, the
supremum is strictly smaller than $C_d$; the $O_d(N^{-2})$ bound controls
the shortfall from above, not by a matching lower bound.

\section{Open problems}\label{sec:open}
The constructions above settle constants in specified classes, not every
nearby extremal problem. The remaining questions concern a larger mixing
budget, a restricted phase alphabet, a different interaction operator, or a
missing global norm estimate. These are different proof obligations.
\begin{enumerate}
\item The exact function $V_d(a)$ beyond the small-mixing regime; is $V_d(a)=\min\{4\sqrt2(d-1)a,C_d\}$ for some range of $a$?
\item The constants $c_d(n)$ and their extremal laws; is the common-sign value exact for $n=d$?
\item Determine the corresponding sharp constants for Streitberg interactions and ordinary cumulants. The centred Lancaster problem is solved in Theorem~\ref{thm:Ld}, but these different operators are not covered.
\item Is $\kappa_3=105\zeta(3)/(2\pi^3)$, i.e.\ is the square-wave
model of Proposition~\ref{prop:kappa}(v) optimal? The proven finite $D_{41}$
lower bound in Section~\ref{sec:threeparty} is smaller than that upper
bound, so the exact value remains undetermined.
Proposition~\ref{prop:kappa}(vii) settles the corresponding equality
for every $n\ge4$.
\item The optimal covariance constant for $\mathbb R^3$-valued variables, equivalently $K_G(3)$ (Remark~\ref{rem:hilbert}). Which Banach spaces have
$\gamma_B<\infty$? Is it true only for spaces isomorphic to a Hilbert space (Proposition~\ref{prop:lp})?
\end{enumerate}

\section*{Verification and review status}
Independent human peer review has not been completed. The article and its proof supplement appeared together on Zenodo on 17 November 2026
(\href{https://doi.org/10.5281/zenodo.24293935}{version 3}).
The associated archive \texttt{P04\_Supplementary\_Material.zip} contains the exact
verification data and programs for the three-party lower bound.
The source proofs, computational evidence and unresolved qualifications are recorded in the accompanying review material. Final author approval and responsibility for any submitted version remain with the author.

\section*{Supplementary material}
The accompanying proof supplement uses the same Fourier normalization
and distinguishes the factorization ceiling $C_d$, the arithmetic
constant $\mathcal K_n$, and the three-party lower bound $B_{41}$.
Its analytic reductions and exact rational checking programs complete
the $D_{41}$ norm proof; their scope is specified in companion
Section~\ref{S-D-sec:D41}, with the exact circular boundary in
Section~\ref{S-sec:circle-boundary}. They are not needed for
its analytic $n\ge4$ argument. The exact three-party constant remains
open as stated in Supplement Section~\ref{S-sec:remaining}.

\appendix
\section{The odd centred certificate and its global domain}\label{app:odd-centred}
The odd-order proof has four steps. First, an absolute-moment bound excludes
mean vectors that cannot compete with the common-sign construction. Second,
a mean-zero affine correction produces a candidate disk on the remaining
cube. Third, estimates in the middle and near its two contacts prove that
disk inequality. Finally, averaging pairs of means raises the price to its
equal-mean upper bound and identifies its equality cases. Only the last scalar price
is optimized sharply; the constants that separate the regions are sufficient
analytic margins. The law itself is never replaced by an equal-mean law.

The fifth order uses the same disk but a different localized cube and different
margins. It is proved separately below. The argument for odd $d\ge7$ cannot
be substituted at $d=5$ without those changes.

\subsection{The scalar maximum and localisation}\label{app:scalar-maximum}
With $x=p/(1-p)$ the derivative of
$(x+(-1)^dx^d)/(1+x)^{d+1}$ has numerator
\[
 N_d(x)=1-dx+(-1)^dx^{d-1}(d-x).
\]
For odd $d$, $N_d'(x)=-d[1+(d-1)x^{d-2}-x^{d-1}]<0$ on $(0,1)$,
and its unique zero lies in $(0,1/d)$. For the absolute moment, or for
even $d\ge4$, the plus numerator factors as
\[
 (1-x)\left[1+x^{d-1}-(d-1)\sum_{j=1}^{d-2}x^j\right].
\]
The derivative of the bracket is
\[
 (d-1)\left[x^{d-2}-\sum_{j=1}^{d-2}j x^{j-1}\right]<0
 \qquad(0<x<1),
\]
since the sum is at least one. The numerator is positive at $x=1/d$
and negative at $x=1/(d-1)$; the latter is equivalent to
$d(d-1)-1<(d-1)^{d-1}$. Thus the zero is unique in that interval,
and the absolute optimum has $p<1/d$.

Let $d\ge7$ be odd, $\mathsf M_d=2^dd^d/(d+1)^{d+1}$ and $e_d=d^{1-d}$.
The common sign gives $\Lambda_d\ge \mathsf M_d(1-e_d)$ and the absolute chord
gives $U_d:=\max F_d<\mathsf M_d(1+3e_d)$. If $|K_d|\ge\Lambda_d$, then
H\"older forces, for each $j$,
\[
 F_d(r_j)\ge \Lambda_d^d/U_d^{d-1}
 \ge \mathsf M_d[1-(4d-3)e_d]>\tfrac{99}{100}\mathsf M_d.
\]
The middle inequality follows from Bernoulli's inequality and
$(1+u)^{-k}\ge1-ku$, with nonnegative right sides here.
At $p_-=1/[2(d+1)]$ and $p_+=3/[2(d+1)]$ the ratios of the leading
term $p(1-p)^d$ to its maximum are less than
$\sqrt e/2<5/6$ and $3/(2\sqrt e)<15/16$, respectively. The ratios
of the second terms are
\[
 \frac{2d+1}{2^{d+1}d^d},\qquad
 (d-\tfrac12)\left(\frac3{2d}\right)^d,
\]
both less than $1/1000$ for $d\ge7$ (their consecutive ratios are less
than one, and the initial inequalities hold by integer arithmetic).
Scalar unimodality therefore implies the necessary mean cube
\begin{equation}\label{eq:odd-cube}
 \frac{d-2}{d+1}<r_j<\frac d{d+1}.
\end{equation}
Thus proving the certificate on this cube proves a global bound; no
symmetrisation of a competing law has been used.

\subsection{One disk and a phase identity}
Write $h_j=1+r_j$, $d_j=1-r_j$, and
\[
 \begin{gathered}
 H=\prod_jh_j,\quad A=\prod_jd_j,\quad\delta=A/H,\quad
 \chi=\prod_j\frac{r_j}{h_j},\\
 c_j=\frac\chi{dr_j},\quad
 P=\prod_j\frac{z_j-r_j}{h_j},\quad J=\sum_jc_j(z_j-r_j).
 \end{gathered}
\]
Set $t=\sum_j(1-\Re z_j)/(2d)$, $s=1-t$, and
\[
 G=P-J,\qquad R=t-\delta(1-t)+\Re J.
\]
On the torus we shall prove
\begin{equation}\label{eq:odd-disk}
 R-|G|\ge\frac15\min(t,s,\chi)\qquad(d\ge7).
\end{equation}
For the qualitative disk bound on a polydisk one can then apply separate
harmonicity to $R-\Re(e^{-i\phi}G)$; the quantitative torus remainder
is not automatically transferred by that argument.

The following identity keeps all phases tied to the same product. For
contractions $a_j$, positive weights $\omega_j$, write
$f=\prod_ja_j$, $v=|f|>0$, $w=f/v$, $b=\sum\omega_j$,
$q=\sum\omega_ja_j$, and $E=b-\Re(\bar wq)$. Then
\begin{align}
 D_0&=b\sum_j\omega_j(1-|a_j|^2)
          +\sum_{i<j}\omega_i\omega_j|a_i-a_j|^2=b^2-|q|^2\ge0,
 \label{eq:aligned-D}\\
 |f-q|^2&=(v-b)^2+2vE-D_0.\label{eq:aligned-exact}
\end{align}
If $b<v$, taking the tangent upper bound for the square root gives
\begin{equation}\label{eq:aligned-bound}
 |f-q|\le v-b+\frac{vE}{v-b}.
\end{equation}
Moreover, since $|a_j|\ge v$, telescoping the unit phases and applying
$|\sum_{l\ne j}u_l|^2\le(d-1)\sum_{l\ne j}|u_l|^2$ yield
\begin{equation}\label{eq:phase-E}
 E\le\sum_j\omega_j(1-\Re a_j)
       +\frac{d-1}{v}\sum_j(b-\omega_j)(1-\Re a_j).
\end{equation}
For completeness, write $a_j=\rho_j u_j$, $|u_j|=1$.
$1-\rho_j\Re(\prod_{l\ne j}\bar u_l)$ is at most
$(1-\rho_j)+(d-1)\sum_{l\ne j}(1-\Re u_l)$, and
$1-\Re u_l\le(1-\Re a_l)/\rho_l\le(1-\Re a_l)/v$.
Summing with weights proves \eqref{eq:phase-E}.
The identity \eqref{eq:aligned-exact} still holds at $b=v$, but its
linearised bound \eqref{eq:aligned-bound} does not.

\begin{lemma}[The exact signed affine envelope]\label{lem:signed-affine}
Let $\beta_j\ge0$, $|z_j|\le1$, $\rho\ge0$, and put
$S=\sum_j\beta_j$, $U=\sum_j\beta_j(1-z_j)$ and
$A=\sum_j\beta_j(1-\Re z_j)$. Then $0\le A\le2S$ and
\begin{align*}
 |-\rho+U|^2&=\rho^2+2(S-\rho)A-\mathcal D,\\
 \mathcal D&=S\sum_j\beta_j(1-|z_j|^2)
       +\sum_{i<j}\beta_i\beta_j|z_i-z_j|^2\ge0.
\end{align*}
For fixed weights, $\rho$ and $A\in[0,2S]$, the sharp upper envelope is
\[
 \max|-\rho+U|=\sqrt{\rho^2+2(S-\rho)A}.
\]
If $S>0$, equality requires and is attained by a common unimodular value
for all $z_j$ of positive weight, with real part $1-A/S$.
For $\rho>0$ one may use the signed tangent
\begin{equation}\label{eq:signed-affine-tangent}
 |-\rho+U|\le\rho+\frac{S-\rho}{\rho}A
       \le\rho+\frac{(S-\rho)_+}{\rho}A.
\end{equation}
For $\rho=0$ the sharp bound is $\sqrt{2SA}$, not a formula with $1/\rho$.
\end{lemma}
\begin{proof}
Writing $q=\sum_j\beta_jz_j$ gives $S^2-|q|^2=\mathcal D$ and
$U=S-q$; expansion proves the identity. The radicand is nonnegative
on $[0,2S]$, since its endpoint values are $\rho^2$ and $(\rho-2S)^2$.
The common value $z$ with $|z|=1$ and $\Re z=1-A/S$ makes
$\mathcal D=0$ and proves sharpness. Conversely, the two nonnegative
sums defining $\mathcal D$ give the stated equality conditions.
For $\rho>0$, the tangent inequality for the square root at $A=0$
holds with the signed slope $(S-\rho)/\rho$, including when it is negative.
The case $S=0$ has $A=0$ and is immediate.
\end{proof}
The subsequent estimates use the weaker last bound in
\eqref{eq:signed-affine-tangent}, so their hypotheses and constants are
unchanged. The sharper envelope records the available cancellation and
its equality conditions without identifying a local contact margin with
a global sharp constant.

\subsection{Uniform estimates for odd \texorpdfstring{$d\ge7$}{d >= 7}}
On \eqref{eq:odd-cube} put $v_d=2^{1-d}/3$ and $q_d=3/(2d-1)$.
The following bounds follow directly from the endpoints:
\begin{gather*}
 r_j\ge5/8,\quad h_j\ge13/8,\quad
 \chi\le[d/(2d+1)]^d\le v_d\le1/192,\\
 c_{\max}\le8\chi/(5d),\quad \sum c_j\le8\chi/5,
 \quad b:=\sum c_jh_j\le13\chi/5,\\
 \delta\le q_d^d,\qquad q_d^d\le\chi/(2d),\qquad
 d[3/(d-2)]^{d-1}<1,\qquad dv_d\le7/192.
\end{gather*}
The two bounds involving $\delta$ and $\chi$ have distinct inputs:
\[
 \frac{\delta}{\chi}=\prod_j\frac{d_j}{r_j}
 \le\left(\frac3{d-2}\right)^d,\qquad
 \chi\ge\left(\frac{d-2}{2d-1}\right)^d,
 \quad
 \frac{q_d^d}{\chi}\le\left(\frac3{d-2}\right)^d\le\frac1{2d}.
\]
For the last inequality, the initial value is
$14(3/5)^7=30618/78125<1$. The consecutive ratio of
$2d(3/(d-2))^d$ is
$\frac{3(d+1)}{d(d-1)}(\frac{d-2}{d-1})^d<1$ for $d\ge7$.
Thus the uniform bound for $q_d^d$ is justified separately from the
pointwise ratio $\delta/\chi$.
For example $(1+1/(2d))^d\ge3/2$ gives the bound by $v_d$;
the remaining exponentially decreasing bounds follow by taking consecutive
ratios, with their initial value at $d=7$.

\paragraph{Where the uniform contact constants come from.}
The following comparisons hold for every integer $d\ge7$, not merely a
finite sample of dimensions. With $v_d=2^{1-d}/3$,
\[
 \frac9{(d+1)^2}+\frac{32dv_d}{d-2}
 \le\frac9{64}+\frac7{30}=\frac{359}{960},
 \qquad
 \frac{64}{15}v_d[d(d-1)+1]\le\frac{43}{45}.
\]
For the first bound both summands decrease: the consecutive ratio of
$dv_d/(d-2)$ is $(d+1)(d-2)/(2d(d-1))<1$.
For the second the ratio is
$(d(d+1)+1)/(2[d(d-1)+1])<1$.
Similarly, $dv_d\le7/192$ follows from the ratio $(d+1)/(2d)<1$,
and $dK_d<1/6$ below follows from its displayed initial value and ratio.
The coefficient $128/25$ in the positive contact is exactly
$(16d/5)(8/(5d))$; the concluding margin is
\[
 2\left(\frac12-\frac{128}{25}\frac7{192}-\frac16\right)
 =\frac{22}{75}.
\]
These are sufficient margins on the already localised cube, not new
extremal constants or claims outside it.

\paragraph{Middle region.}
If $t,s\ge8\chi$, AM--GM gives
$|P|\le f_d(t):=[q_d^2+(1-q_d^2)t]^{d/2}$.
Since $f_d(0)=q_d^d$, $f_d(1)=1$ and
$f_d(1/2)\le(17/32)^{7/2}<1/8$, its two convex chords imply
\[
 t-f_d(t)\ge\tfrac34\min(t,s)-q_d^d.
\]
Using $|J|\le b$ gives
$R-|G|\ge t-f_d(t)-\delta-2b
\ge(4/5-1/d)\chi>\chi/5$.

\paragraph{Positive contact.}
Suppose $t\le8\chi$. Put $\zeta_j=1-z_j$, $D=\sum\Re\zeta_j=2dt$,
$\rho=\sum c_jd_j-\delta\ge\chi/(2d)$ and
$a_j=c_j-\delta/d_j>0$. Positivity follows from
$d\prod_{l\ne j}d_l/r_l<1$. Taylor's formula with integral remainder gives
\[
 G=-\rho+\sum_ja_j\zeta_j+E_2,\quad
 E_2=\frac2H\sum_{i<j}\zeta_i\zeta_j
       \int_0^1(1-u)\prod_{l\ne i,j}(d_l-u\zeta_l)\,du.
\]
Here $\sum|\zeta_j|^2=2D$ and
\[
 d_{\max}^2+\frac{\sum|\zeta_j|^2}{d-2}
 \le\frac9{(d+1)^2}+\frac{32dv_d}{d-2}
 \le\frac{359}{960}<\frac{25}{64}.
\]
AM--GM on the remaining $d-2$ factors and
$\sum_{i<j}|\zeta_i\zeta_j|\le(d-1)D$ yield
\[
 |E_2|\le K_dD,\qquad K_d=\frac{64(d-1)5^{d-2}}{13^d}<\frac1{6d}.
\]
Indeed $7K_7=8400000/62748517<1/6$ and the consecutive ratio of $dK_d$
is $5(d+1)/(13(d-1))<1$.
Put $S_a=\sum a_j$ and $\alpha=(S_a-\rho)_+/\rho$.
Lemma~\ref{lem:signed-affine} bounds the affine term by
$\rho+\alpha\sum a_j\Re\zeta_j$.
The exact radius is
$R=\rho+\sum_j[(1+\delta)/(2d)-c_j]\Re\zeta_j$.
Since $a_j\le c_j\le8\chi/(5d)$ and $S_a/\rho\le16d/5$,
\[
 \alpha a_j+c_j\le\max(1,S_a/\rho)c_{\max}
                    \le128\chi/25.
\]
Combining this with the Taylor remainder and $d\chi\le7/192$ gives
\[
 R-|G|\ge\frac Dd\left(\frac12-\frac{128}{25}\frac7{192}
                                  -\frac16\right)
           =\frac{22t}{75}>\frac t5.
\]
At $t=0$, $G=-R=-\rho$.

\paragraph{Negative contact.}
Suppose $s\le8\chi$. Set $\xi_j=1+z_j$, $D=2ds$,
$a_j=(r_j-z_j)/h_j$, $f=\prod a_j$, $v=|f|$,
$\omega_j=c_jh_j$, $q=\sum\omega_ja_j=-J$ and $b=\sum\omega_j$.
Oddness gives $P=-f$, so $|G|=|f-q|$.
The circle relation gives $v^2\ge1-ds\ge17/24$, hence $v>5/6$,
$b/v\le13/800<1/16$ and $v/(v-b)<16/15$.
Inequality \eqref{eq:phase-E}, $h_j\ge13/8$ and the bounds on $c_j$ give
\[
 E\le4\chi[d(d-1)+1]s,\qquad
 \frac{64}{15}\chi[d(d-1)+1]\le\frac{43}{45}<1.
\]
Indeed the two sums in \eqref{eq:phase-E} are bounded respectively by
$(16/5)\chi s$ and $(96/25)\chi d(d-1)s$, each at most its
corresponding term with coefficient $4$. The first uses
$c_{\max}\sum\Re\xi_j$; the second uses $v>5/6$,
$h_j\ge13/8$ and $b\le13\chi/5$.
Thus $|f-q|\le v-b+s$. Also
$v\le\exp(-4ds/9)\le1-2ds/5$, since
$4ds/9\le7/54<1/5$ and $e^{-x}\le1-9x/10$ there.
Now $R\ge1-(1+\delta)s-b$, so
\[
 R-|G|\ge(2d/5-2-\delta)s\ge11s/20>s/5.
\]
At $s=0$, $G=-R=-(1-b)$. The three regions cover the torus, proving
\eqref{eq:odd-disk}, with strictness away from the two common-sign points.

\subsection{Order five: the same disk with different margins}
The fifth absolute moment is $F_5(r)=1+5r^2-5r^4-r^6$, with maximum
$U_5=(160\sqrt{10}-448)/27<58/27$.
Outside $[3/5,3/4]$, unimodality gives $F_5\le32896/15625$;
the other endpoint value $8407/4096$ is smaller. The rational inequality
\[
 \frac{32896}{15625}\left(\frac{58}{27}\right)^4
       <\left(\frac{520}{243}\right)^5
       \le\left(\frac{16}{5^{5/4}}\right)^5
\]
and H\"older exclude a competitor outside this cube. The last bound comes
from $4r(1-r^4)$ at $r=2/3$.

On $[3/5,3/4]^5$ use the same $P,J,R,t,s,H,\chi,\delta$ as above.
We prove
\begin{equation}\label{eq:five-disk}
 R-|G|\ge\tfrac18\min(t,s,1/25).
\end{equation}
Here
\[
 \chi\le243/16807<1/64,\quad\delta\le1/1024,
 \quad c_{\max}\le\chi/3,\quad b\le8\chi/3<1/24.
\]
For $w_j=d_j/r_j\in[1/3,2/3]$,
\[
 \rho=\chi[\tfrac15\sum w_j-\prod w_j]\ge80\chi/243,
 \qquad a_j=c_j-\delta/d_j>0.
\]
The bracket increases in every coordinate because
$1/5-(2/3)^4=1/405>0$, and
$a_j=c_j[1-5\prod_{l\ne j}w_l]>0$.

\paragraph{Positive contact: $t\le1/10$.}
Set $D=10t\le1$ and use the same integral Taylor remainder.
For $S_a=\sum a_j\le5\chi/3$, the bound on $\rho$ gives
$S_a/\rho\le81/16$. Lemma~\ref{lem:signed-affine} and $a_j\le c_j$
therefore give, with $\alpha=(S_a-\rho)_+/\rho$,
$\alpha a_j+c_j\le(27/16)\chi$.
The precise circle identity yields, for $0\le u\le1$,
\[
 \left|\frac{d_l-u\zeta_l}{h_l}\right|^2
 \le\frac1{16}+\frac{25}{32}[u(u-1/4)]_+\Re\zeta_l.
\]
AM--GM for the three remaining factors bounds their product by
$[1/16+(25/96)[u(u-1/4)]_+D]^{3/2}$.
On $0\le x\le25/128$, the convex chord gives
$(1/16+x)^{3/2}\le1/64+3x/5$; the endpoint inequality follows from
$33^3<17^2\cdot128$. Keeping the integral weight, rather than taking its
supremum, and using
$\int_{1/4}^1(1-u)u(u-1/4)\,du=45/1024$, gives
\[
 |E_2|\le\frac{12025}{262144}D<\frac3{64}D.
\]
Substitution in the exact radius, using $\chi<1/64$, gives
\[
 R-|G|\ge D\left(\frac1{10}-\frac{27}{1024}-\frac3{64}\right)
           =\frac{137D}{5120}=\frac{137t}{512}>\frac t5.
\]

\paragraph{Middle region: $t,s\ge1/10$.}
Here $|P|\le[1/16+(15/16)t]^{5/2}$. Concavity of $t-f(t)$ and
$(5/32)^{5/2}<1/100$, $(29/32)^{5/2}<4/5$ give $t-f(t)>9/100$.
Consequently
$R-|G|>9/100-1/1024-1/12=437/76800>1/200$.

\paragraph{Negative contact: $s\le1/10$.}
For $a_j=(r_j-z_j)/(1+r_j)$, $e_j=1-\Re a_j$, the circle supplies
\[
 1-|a_j|=\frac{2r_je_j}{(1+r_j)(1+|a_j|)},\qquad
 1-\Re(a_j/|a_j|)\le\frac{e_j}{(1+r_j)|a_j|}.
\]
These are stronger than an unrestricted contraction bound. With $D=10s$,
$v^2\ge1-D/2\ge1/2$, $v>7/10$, $b/v<1/16$. Applying the phase
argument with the two displayed circle estimates yields
\[
 E\le(8/51+100/21)\chi D<5\chi D\le25s/32.
\]
Indeed, $1-|a_j|\le(5/17)\Re(1+z_j)$ and
$\omega_j\le8\chi/15$, giving $8\chi/51$ for the first sum.
For the phase sum use $b-\omega_j\le32\chi/15$,
$(1+r_j)^2\ge64/25$ and $|a_j|>7/10$; its coefficient is
$4(32/15)(25/64)(10/7)\chi=100\chi/21$.
Since $v/(v-b)<16/15$, \eqref{eq:aligned-bound} gives
$|f-q|\le v-b+5s/6$.
Finally $r/(1+r)^2\ge15/64$, so
$v\le e^{-75s/32}\le1-2s$ on $[0,1/10]$. Therefore
$R-|G|\ge(1/6-\delta)s\ge509s/3072>s/8$.
This proves \eqref{eq:five-disk}.

\subsection{Smoothing the price, equality and deficits}
Expectation gives $\E J=0$ and the price stated in the main text.
Put $u_j=(1-r_j)/2$ and $q_0=d^{-1}\sum u_j$; then
\[
 C(r)=2^d\left[q_0\prod_j(1-u_j)-(1-q_0)\prod_ju_j\right].
\]
On a cube $u_j\in[l,h]$ assume
$\gamma=l(1-h)^{d-2}-(1-l)h^{d-2}>0$.
Replacing a pair $x\pm\eta$ by $x,x$ keeps $q_0$ fixed and increases
$C$ by at least $2^d\gamma\eta^2$; it decreases
$\sum_j(r_j-\bar r)^2$ by $8\eta^2$.
Repeated averaging of a minimal and a maximal coordinate converges to
$(\bar r,\ldots,\bar r)$, hence
\[
 C(r)\le S_d(\bar r)-2^{d-3}\gamma\sum_j(r_j-\bar r)^2,
 \quad S_d(r)=\tfrac{1-r^2}{2}[(1+r)^{d-1}-(1-r)^{d-1}].
\]
For odd $d\ge7$, take $l=1/[2(d+1)]$, $h=3/[2(d+1)]$.
Positivity follows from
$(3/(2d-1))^{d-2}<4^{-(d-2)}<1/(2d+1)$.
Combining with \eqref{eq:odd-disk} gives
\[
 \Lambda_d-|K_d|\ge\Lambda_d-S_d(\bar r)
 +2^{d-3}\gamma\sum_j(r_j-\bar r)^2
 +\frac H5\E\min(t,1-t,\chi).
\]
For $d=5$, $l=1/8$, $h=1/5$ give $\gamma=57/1000$.
Since $S_5(r)=4r(1-r^4)$ and $S_5''\le-432/25$ on $[3/5,3/4]$,
\[
 L_5-|K_5|\ge\frac{216}{25}(\bar r-5^{-1/4})^2
 +\frac{57}{250}\sum_j(r_j-\bar r)^2
 +\frac H8\E\min(t,1-t,1/25).
\]
The initial localisation and these estimates prove the full odd upper bounds.
Equality forces all means to be the unique optimal mean, and $t\in\{0,1\}$
almost surely: all coordinates have one common sign. Conversely that law
attains the signed scalar value. This proves the asserted equality cases.
The displayed deficit estimates concern the stated mean cubes; they do not
by themselves assert sharp total-variation stability for arbitrary laws.

\clearpage
\newgeometry{margin=1in}
\emergencystretch=4em
\markboth{Alexandr Martinevski}{GHZ proof supplement}
\counterwithout{theorem}{section}
\setcounter{theorem}{0}
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{equation}{0}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\theHsection}{supp.\arabic{section}}
\renewcommand{\theHtheorem}{supp.\arabic{theorem}}
\numberwithin{equation}{section}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\makeatletter
\let\@currentlabel\@empty
\makeatother
\pdfbookmark[0]{GHZ proof supplement}{ghz-supplement}
\begin{center}
{\large\bfseries Supplement to\\[4pt]
Sharp constants for Fourier factorization defects:\\
universal ceilings, strong mixing and interaction measures\par}
\medskip
Alexandr Martinevski\\
17 November 2026
\end{center}
\begin{quotation}\small
\noindent\textbf{Abstract.} We study the optimal local-model threshold for the planar full correlations
of GHZ states. A single divisor inversion links mixtures of square-wave
correlations to the Fourier functionals that test them. Its exact nonnegative
gap identity identifies the contact values required for sharpness; the
remaining problem is global admissibility, not interpolation at those contacts.
For $n\ge4$, Fourier concentration and a local-defect estimate prove
$\kappa_n=(\pi/2)^n\zeta(n)/(2(1+2^{-n})\zeta(2n))$.
For $n=3$, where the same infinite harmonic estimate loses summability,
a finite M\"obius witness gives
$\kappa_3\ge(\pi^3/16)\sum_{k\in D_{41}}k^{-3}
=2.0351194490139527\ldots$.
Its computer-assisted norm proof first preserves the signed cancellation,
then reduces physically admissible defect pieces to atom and window bounds.
Exact cell integration connects the continuous functionals to finite
measurement scenarios without a local-norm error and gives quantitative
grid approximations. These realizations use the norm theorems; they do not
replace them. The exact three-party constant remains undetermined.
\end{quotation}

\begin{center}
\begin{minipage}{0.93\textwidth}\footnotesize
\phantomsection\label{S-sec:author-ai-disclosure}
\textbf{AI assistance disclosure.} AI systems used in the research and manuscript workflow included
\href{https://openai.com/index/gpt-5-6/}{OpenAI GPT-5.6 Sol} and
\href{https://www.anthropic.com/claude-opus-5-5}{Anthropic Claude Opus 5.5}.
They were used for mathematical exploration, proof development and critique, symbolic and numerical verification,
literature search, and manuscript drafting and editing. AI systems are not authors. The author reviewed the
mathematical statements and proofs and takes full responsibility for the content.
\end{minipage}
\end{center}
\medskip

\section{Introduction}\label{S-sec:intro}
A local model and a Bell functional answer opposite sides of the same
question. The model shows that a visibility is attainable; the functional
excludes larger visibility only after its bound has been proved for every
local response. Our aim is to construct the two objects in a common
normalization and to identify precisely where their values coincide.
The main difficulty is the second step: prescribing equality at a family of
square waves does not control all measurable strategies.
This is the proof supplement to \emph{Sharp constants for Fourier factorization defects: universal ceilings, strong mixing and interaction measures}~\cite{S-P04Main}. Its notation for $\kappa_n$ agrees with the accompanying article, Section~\ref{sec:multi}. The factorization ceiling $C_d$ of that article is a different constant; we use $\mathcal K_n$ for the arithmetic expression occurring here.

Let $|\mathrm{GHZ}_n\rangle=(|0\cdots0\rangle+|1\cdots1\rangle)/\sqrt2$. Equatorial observables $\cos\theta\,\sigma_x+\sin\theta\,\sigma_y$ have full correlation $\cos(\theta_1+\cdots+\theta_n)$ \cite{S-Mermin1990}. The inverse locality threshold is the constant
\begin{equation}\label{S-eq:defk}
\kappa_n=\sup_{A,\theta}
\frac{\left|\sum_{j_1,\ldots,j_n}A_{j_1\ldots j_n}
\cos(\theta_{1,j_1}+\cdots+\theta_{n,j_n})\right|}
{\displaystyle\max_{\varepsilon_{i,j}=\pm1}
 \left|\sum_{j_1,\ldots,j_n}A_{j_1\ldots j_n}
                    \prod_i\varepsilon_{i,j_i}\right|},
\end{equation}
where the supremum is over nonzero finite real arrays and finite sets of angles. A common rotation of the settings of one party converts this real-part definition into the complex-norm definition in the article. Padding arrays with zero entries permits a common number of settings without changing the supremum.

Let $\odd=\{1,3,5,\ldots\}$, let $\mu$ be the M\"obius function, and let $\chi(j)=(-1)^{(j-1)/2}$ on $\odd$. Set
\begin{equation}\label{S-eq:Zn}
 Z_n=\prod_{p>2}(1+p^{-n})
 =\frac{\zeta(n)}{(1+2^{-n})\zeta(2n)},\qquad
 \mathcal K_n=\frac12\left(\frac\pi2\right)^n Z_n.
\end{equation}
Products indexed by $p$ are over primes.

\begin{theorem}[Square-wave local model]\label{S-thm:main}
For every integer $n\ge2$, the correlation $\mathcal K_n^{-1}\cos(\theta_1+\cdots+\theta_n)$ has an explicit local model. Consequently
\[
 \frac12(\pi/2)^n\le\kappa_n\le\mathcal K_n,
 \qquad \kappa_n=\frac12(\pi/2)^n(1+O(3^{-n})).
\]
\end{theorem}

\begin{theorem}[Sharpness for four or more factors]\label{S-thm:largen}
For every integer $n\ge4$, $\kappa_n=\mathcal K_n$. In particular,
\[
 \kappa_4=\frac{105}{34},\qquad
 \kappa_3\le\frac{105\zeta(3)}{2\pi^3}.
\]
The equality is a supremum over all finite numbers of settings; attainment at one fixed number of settings is not asserted.
\end{theorem}

The constructive direction is proved in Section~\ref{S-sec:inversion}. The sharpness proof in Section~\ref{S-sec:largen} has one main idea: it is enough to localize a hypothetical violation, rather than prove a sharp stability estimate for every response. A two-frequency Fourier inequality forces concentration, distinct leading frequencies are separated by Cauchy--Schwarz, and the remaining near-square-wave problem has a small defect budget. A single estimate handles all $n\ge5$. The separate fourth-moment lemma is used only at $n=4$.

For three factors the first-order harmonic tail of the same infinite
candidate is not summable. We instead prove the norm of a finite $D_{41}$
witness. Its coefficients are produced by the same vertex operator, but its
admissibility is a separate theorem, using signed defect profiles and exact
finite verification. The earlier K7 witness is part of the history of this
publication line; its proof is not used as a premise for the stronger D41
bound. Numerical Bell searches such as \cite{S-DVP} supply context, not a
premise of either proof.

\paragraph{How the proof is organized.}
Section~\ref{S-sec:symmetry} identifies the continuous multiplier problem with
the finite Bell problem. Section~\ref{S-sec:inversion} then supplies one divisor
operator: its transpose builds the local model, and its inverse determines
the candidate supporting functional. The gap identity records the exact
contact conditions. Section~\ref{S-sec:largen} proves global admissibility for
$n\ge4$ by excluding a possible violation. Sections~\ref{S-D-sec:M19}
and~\ref{S-D-sec:D41} handle the finite three-party witness: first the regular
frequency regimes, then the signed first-contact problem. The unresolved
infinite three-party face is separated in Section~\ref{S-sec:remaining}.

Appendix~\ref{S-app:finite-realization} contains the cell formulas and quantitative
finite-setting realizations. They explain how a proved continuous witness
becomes a finite experiment, but their mesh estimates are not needed to follow
the square-wave construction or the signed norm argument. Appendix~\ref{S-app:variation-controls}
collects auxiliary variation identities and counterexamples delimiting
possible simplifications of that argument.

\section{Reduction by symmetry}\label{S-sec:symmetry}
Throughout, $dm(t)=dt/(2\pi)$ on $\T=\R/(2\pi\Z)$ and
$\widehat f(j)=\int f(t)e^{-ijt}\,dm(t)$. A response is a real measurable function with $|f|\le1$. Averaging translations $(\theta_i)\mapsto(\theta_i+t_i)$ with $\sum_i t_i=0$ motivates an equivariant local model: independent uniform phases $\lambda_1,\ldots,\lambda_{n-1}$ and responses
\[
 A_i=f_i(\theta_i-\lambda_i)\quad(i<n),\qquad
 A_n=f_n(\theta_n+\lambda_1+\cdots+\lambda_{n-1}).
\]
Their correlation is the normalized convolution $f_1*\cdots*f_n$ at $S=\sum_i\theta_i$. A mixture of such models is again local. Responses in $[-1,1]$ can be realized with conditionally independent signs, so allowing them does not enlarge the local correlation set.

For a real even Fourier multiplier $K$ of bounded coefficients, the pairing
\[
 V_K(f_1,\ldots,f_n)=\sum_{j\in\Z}\widehat K(j)
                     \prod_i\widehat f_i(-j)
\]
is absolutely convergent for $n\ge2$: apply Cauchy--Schwarz to the first two Fourier sequences and use $|\widehat f_i(j)|\le1$ for the others. When the support is odd, replacing each response by $(f(t)-f(t+\pi))/2$ leaves the pairing unchanged. We may then assume antiperiodicity. The value on the cosine correlation is $\widehat K(1)$.

The following lemma makes the passage back to the finite-array definition explicit. It is needed because a bounded Fourier multiplier need not be an integrable kernel.
\paragraph{Dictionary of Fourier normalisations.}
For a real even kernel notation $\widehat K(-m)=\widehat K(m)$, its
pairing with $n$ real responses equals
$2\sum_{m>0}\widehat K(m)\Re\prod_j\widehat f_j(m)$.
Consequently the multiplier convention used below is
\[
 a_m=2(2/\pi)^n\widehat K(m),\qquad
 Q_n(a)=\tfrac12(\pi/2)^n a_1=\widehat K(1).
\]
The symbols $y_a(k)=V_a(q_k,\ldots,q_k)$ and, only when $n=3$,
$Y_a(k)=\chi(k)y_a(k)$ differ by this explicitly displayed character.

\begin{lemma}[Finite scenarios]\label{S-lem:finite}
A bounded odd-frequency multiplier of local norm at most one gives a lower
bound $Q_n(a)$ for the supremum over finite real Bell tensors. This assertion
does not require an $L^1$ kernel or attainment at a fixed finite scenario.
\end{lemma}
\begin{proof}
The direct cell-integration and offset-averaging argument in
Theorem~\ref{S-thm:constructive-duality} proves the assertion constructively.
For finite support no aliases occur once the grid is sufficiently fine.
\end{proof}
\subsection{The continuous problem has the same value}\label{S-sec:constructive-dual}
The following argument keeps the finite and continuous optimisation problems
in the same normalisation. It also avoids inferring attainment from an abstract
no-gap assertion. Let $n\ge2$, $dm(t)=dt/(2\pi)$, and let $\mathcal B$ be the
real antiperiodic functions on $\mathbb T$ with $|f|\le1$. Put
\[
 z_m(f)=\frac\pi2\widehat f(m),\qquad
 \gamma_n=\frac12(\pi/2)^n,\qquad
 V_a(f_1,\ldots,f_n)=\sum_{m>0,\ m\ {\rm odd}}
 a_m\Re\prod_j z_m(f_j),
\]
where $a$ is a bounded real sequence on the positive odd integers. Write
$\operatorname{Lo}_n(a)=\sup_{\mathcal B^n}|V_a|$ and $Q_n(a)=\gamma_na_1$.
The series is absolutely convergent: $|z_m|\le1$ and
$\sum_{m>0,\ m\ {\rm odd}}|z_m(f)|^2\le\pi^2/8$, so two factors and
Cauchy--Schwarz suffice.

There are two directions to check. Averaging a finite tensor under phase
translations and reflection produces a bounded multiplier without increasing
its local norm. In the other direction, integrating that multiplier on cells
produces a finite tensor whose sign strategies are actual step responses.
The norm is preserved in the required direction exactly; averaging the
origin of one grid removes the extra frequencies in the target pairing.
The cell and folding lemmas used in the proof are derived in
Appendix~\ref{S-app:finite-realization}.

\begin{theorem}[Constructive duality without filtering]
\label{S-thm:constructive-duality}
For every $n\ge2$,
\[
 \kappa_n=\sup_{\operatorname{Lo}_n(a)\le1}Q_n(a)
\]
over bounded real odd-frequency multipliers. Let $\kappa_{n,N}^{\rm rot}$
be the optimum on $N$ equally spaced settings in a half-circle for each
party, with the origin of the first grid also optimized. Then
\begin{equation}\label{S-eq:rotated-grid}
 \operatorname{sinc}\!\left(\frac\pi{2N}\right)^n\kappa_n
 \le\kappa_{n,N}^{\rm rot}\le\kappa_n,\qquad n\ge2,\quad N\ge2,
\end{equation}
and
\[
 0\le\kappa_n-\kappa_{n,N}^{\rm rot}
 \le\frac{n\pi^2}{24N^2}\kappa_n.
\]
The rotatable-grid optimum is distinct from the optimum on grids with all
origins prescribed. No optimality of this error coefficient is asserted.
\end{theorem}
\begin{proof}
Take a finite real tensor $T$ and phases attaining its complex norm;
rotate one party to make its value real and nonnegative. Average the
functional on shifted responses over $t_1+\cdots+t_n=0$, then over
simultaneous reflection. Its coefficients are
\[
 a_m=2(2/\pi)^n\sum_{r_1,\ldots,r_n}T_{r_1\ldots r_n}
                \cos\bigl(m\textstyle\sum_j\theta_{j,r_j}\bigr).
\]
They are bounded, $\operatorname{Lo}_n(a)\le\|T\|_{\pm1}$, and
$Q_n(a)$ equals the tensor value. The Fourier identification holds first
for trigonometric approximations; $L^2$ convergence in each response and
the two-factor $\ell^2$ estimate justify the limit. Thus the multiplier
supremum is at least $\kappa_n$.

Conversely, for each admissible $a$ and each even $L$, continuity and
\eqref{S-eq:offset-average} give an $\alpha$ whose finite cosine value is
at least $Q_n(a)\operatorname{sinc}(\pi/L)^n$. This is at most
$\kappa_n$. Letting $L\to\infty$ proves the other supremum inequality.
Only one mesh limit is needed; no positive filter occurs in this step.

For $L=2N$ each index shift by $N$ reverses the cell tensor's sign.
Lemma~\ref{S-lem:antipodal-fold} preserves both its norm and its
cosine value, also for shifted origins. Taking the supremum over $a$
proves \eqref{S-eq:rotated-grid}. Finally use
$1-\operatorname{sinc}x\le x^2/6$ and $1-b^n\le n(1-b)$ on $[0,1]$.
\end{proof}

This theorem settles the change of representation, not the sharp value of
$\kappa_n$. We now construct a local model and a candidate functional, then
prove the latter's admissibility. Quantitative fixed-grid and finite-support
consequences are deferred to Appendix~\ref{S-app:finite-realization} so that this
main argument can proceed without a mesh parameter.

\section{Square waves and Dirichlet inversion}\label{S-sec:inversion}
Let $\chi$ be the non-principal character modulo $4$ and $q_k(\theta)=\sgn\cos(k\theta)$ for odd $k$. Since
\[
\sgn\cos\theta=\frac4\pi\sum_{j\ \mathrm{odd}}\frac{\chi(j)}{j}\cos(j\theta),
\]
the equivariant model with $f_{i}=q_k$ for all $i$ has correlation
\[
F_k(S)=(q_k*\dots*q_k)(S)=2\Bigl(\frac2\pi\Bigr)^n\sum_{j\ \mathrm{odd}}\chi(j)^nj^{-n}\cos(jkS),
\]
and flipping one outcome gives $-F_k$. We seek $\cos S=\sum_{k\ \mathrm{odd}}c_kF_k(S)$. Comparing the coefficients of $\cos(NS)$, this is $\sum_{k\mid N}c_k\,a(N/k)=\frac12(\pi/2)^n\delta_{N,1}$ with $a(j)=\chi(j)^nj^{-n}$ on odd integers. As $a$ is completely multiplicative, its Dirichlet inverse is $\mu(j)a(j)$, whence
\[
c_k=\tfrac12(\pi/2)^n\,\mu(k)\chi(k)^nk^{-n}.
\]
Since $\sum_k|c_k|<\infty$ and $|F_k|\le1$, the series converges uniformly, and both sides have the same Fourier coefficients (rearrangements are justified by absolute convergence), so the identity holds for all $S$. Therefore $v\cos S$ with $v=1/\sum_k|c_k|$ is the convex combination $\sum_k(|c_k|/\sum|c|)\,\sgn(c_k)F_k$ of local models. Finally $\sum_{k\ \mathrm{odd}}|\mu(k)|k^{-n}=\prod_{p>2}(1+p^{-n})=\zeta(n)/((1+2^{-n})\zeta(2n))$. For $n=3$, $\zeta(6)=\pi^6/945$ gives $\sum|c_k|=105\zeta(3)/(2\pi^3)$; for $n=4$, $\zeta(4)/\zeta(8)=105/\pi^4$ gives $105/34$.

For the upper bound on $v$ (\.Zukowski), a deterministic strategy gives
\[
 (2\pi)^{-n}\int\!\prod_i A_i(\theta_i)
 \cos\Bigl(\sum_i\theta_i\Bigr)\,d\theta
 =\mathrm{Re}\prod_i\hat A_i(1).
\]
Since $|\hat A_i(1)|\le2/\pi$ while $v\cos S$ pairs to $v/2$,
Riemann sums over regularly spaced settings transfer the bound to
finitely many settings. $\qed$

\begin{remark}The construction need not be optimal in every dimension: $\mathcal K_2=3/2>\sqrt2=\kappa_2$. The absolute convergence argument above uses $n\ge2$; no endpoint $n=1$ inversion is needed.\end{remark}

We shall refer to the resulting identity as
\begin{equation}\label{S-eq:inversion}
 \cos S=\sum_{k\in\odd}c_kF_k(S),\qquad
 \sum_{k\in\odd}|c_k|=\mathcal K_n.
\end{equation}
For the asymptotic statement, $Z_n=1+3^{-n}+O(5^{-n})$ follows by separating the first odd prime in the absolutely convergent product. This completes Theorem~\ref{S-thm:main}.
\subsection{One vertex operator and its exact dual gap}
\label{S-sec:vertex-duality}
The same divisor inversion describes both the local model and its candidate
supporting functional. In the normalisation of Section~\ref{S-sec:constructive-dual},
put $q_k(t)=\sgn\cos kt$ and $y_a(k)=V_a(q_k,\ldots,q_k)$. Then
\begin{equation}\label{S-eq:vertex-dual-inverse}
 y_a(k)=\sum_{j\in\odd}\frac{\chi(j)^n}{j^n}a_{kj},\qquad
 a_k=\sum_{j\in\odd}\frac{\mu(j)\chi(j)^n}{j^n}y_a(kj).
\end{equation}
These are inverse operators on bounded real sequences. Indeed
$z_{kj}(q_k)=\chi(j)/j$, and substitution reduces the inverse identity to
$\sum_{d\mid l}\mu(d)=\mathbf1_{l=1}$. All double sums are absolutely
convergent for $n>1$. The local-model identity of
Section~\ref{S-sec:inversion} is the transposed version of this same operation.

\begin{proposition}[Exact dual gap]\label{S-prop:dual-gap}
For every bounded multiplier,
\begin{equation}\label{S-eq:dual-gap}
 \mathcal K_n-Q_n(a)
 =\gamma_n\sum_{\substack{k\in\odd\\\mu(k)^2=1}}
       \frac{1-\mu(k)\chi(k)^n y_a(k)}{k^n}.
\end{equation}
If $\operatorname{Lo}_n(a)\le1$, the summands are nonnegative, and
$Q_n(a)=\mathcal K_n$ precisely when
$y_a(k)=\mu(k)\chi(k)^n$ at every odd squarefree index. Coordinates at
non-squarefree indices do not enter the objective, although they can change
admissibility. For each fixed squarefree $k$,
\[
 0\le1-\mu(k)\chi(k)^ny_a(k)
 \le\frac{k^n}{\gamma_n}\,[\mathcal K_n-Q_n(a)].
\]
\end{proposition}
\begin{proof}
Set $k=1$ in the inverse identity and subtract it from
$Z_n=\sum_{k\in\odd}\mu(k)^2/k^n$. If the multiplier is admissible,
$|y_a(k)|\le1$. Equality in a convergent sum of nonnegative terms is
termwise equality. This also proves the final bound.
\end{proof}
The last estimate controls each fixed low-frequency contact, not uniform
closeness of all contacts and not a distance between original strategies.

The contact choice $y(k)=\mu(k)\chi(k)^n$ on all odd indices gives
\begin{equation}\label{S-eq:canonical-contact-coefficients}
 a_m^*=Z_n\mu(m)\chi(m)^n\prod_{p\mid m}(1+p^{-n})^{-1}.
\end{equation}
Its value is already $\mathcal K_n$. The substantive remaining theorem is
its admissibility on \emph{all} responses. Section~\ref{S-sec:largen} proves
that theorem for $n\ge4$; the divisor identity alone does not prove it.

For a finite set $D$ of odd squarefree indices containing one, the choice
$y_D(k)=\mu(k)\chi(k)\mathbf1_D(k)$ instead gives
\[
 a_m^D=\mu(m)\chi(m)\sum_{j:mj\in D}j^{-3},\qquad
 Q_3(a^D)=\frac{\pi^3}{16}\sum_{k\in D}k^{-3}.
\]
Once admissibility has been proved, its gap from the local-model upper
bound is exactly
\[
 \mathcal K_3-Q_3(a^D)=\frac{\pi^3}{16}
       \sum_{\substack{k\in\odd,\ \mu(k)^2=1\\k\notin D}}k^{-3}.
\]
This is the gap of a chosen witness, not an exact formula for
$\mathcal K_3-\kappa_3$.

\subsection{Eliminating one response and a common price lemma}
\label{S-sec:dual-tools}
For $n\ge3$ and fixed $f_1,\ldots,f_{n-1}\in\mathcal B$, define
\[
 T(t)=\frac\pi2\Re\sum_{m\in\odd}a_m
              \prod_{j<n}z_m(f_j)e^{-imt}.
\]
The series is absolutely uniformly convergent by the two-factor
Cauchy--Schwarz estimate. The function $T$ is real and antiperiodic, and
$V_a(f_1,\ldots,f_{n-1},h)=\int hT\,dm$. Choosing $h=\sgn T$ (zero on
its zero set) therefore proves the exact identity
\begin{equation}\label{S-eq:exact-last-response}
 \operatorname{Lo}_n(a)=\sup_{f_1,\ldots,f_{n-1}\in\mathcal B}\|T\|_1.
\end{equation}
For three parties this removes one function, but the remaining norm is
still a nonlinear optimisation over a pair of functions.

\begin{lemma}[A price for bounded defects]\label{S-lem:dual-price}
Let $0\le h\le1$, $\int wh\le s$ and $\int vh=b$. For $\lambda\ge0$ and
$\eta\in\mathbb R$, whenever the terms are integrable,
\[
 \int gh\le\lambda s+\eta b+\int(g-\lambda w-\eta v)_+.
\]
Equality requires saturation of a constraint with a positive price and
$h=1$ on the positive residual, $h=0$ on the negative residual.
\end{lemma}
\begin{proof}
Integrate $h(g-\lambda w-\eta v)\le(g-\lambda w-\eta v)_+$ and use the
constraints. No assertion about attainment of an infimum over prices is
required.
\end{proof}
This lemma explains the blocks and windows in the finite proof: they are
contact sets of a priced affine majorant. Any verified price is sufficient;
a chosen rational price is not thereby an optimal mathematical constant.

\begin{remark}[Vertex constraints do not imply admissibility]\label{S-rem:vertex-not-norm}
Let $S$ be the odd primes at most $31$. Put
$a_1=1+\sum_{p\in S}p^{-3}$,
$a_p=-\chi(p)$ and all other coefficients zero. Then $|y_a(k)|\le1$ for
all odd $k$. However the value on $(q_1,q_1,q_1(\cdot-\tau))$ is
\[
 R(\tau)=a_1\cos\tau-\sum_{p\in S}p^{-3}\cos(p\tau).
\]
Here $R(0)=1$ and
\[
 R''(0)=\sum_{p\in S}(p^{-1}-p^{-3})-1>1/64.
\]
One exact check of the last inequality uses lower bounds with common
denominator $100000$ and numerators
\[
 \begin{gathered}
 29629,\ 19200,\ 13994,\ 9015,\ 7646,\\
 5861,\ 5248,\ 4339,\ 3444,\ 3222.
 \end{gathered}
\]
Their sum is $101598>100000(65/64)$. Since $\sum_{p\in S}p=158$,
$\cos x\ge1-x^2/2$ and $1-\cos x\ge x^2/2-x^4/24$ yield
$R(1/32)-1>17/12582912>0$. Thus this multiplier is not admissible.
It is not the $D_{41}$ multiplier, which includes composite squarefree
indices and a separate full norm proof.
\end{remark}

\section{Sharpness for \texorpdfstring{$n\ge4$}{n >= 4}}\label{S-sec:largen}
\subsection{The functional for the reverse bound}
Define
\[
 z_j(f)=\frac\pi2\widehat f(j),\quad b_j(f)=|z_j(f)|,
 \quad w_n(j)=\prod_{p\mid j}(1+p^{-n})^{-1},
\]
and
\begin{equation}\label{S-eq:V}
 V_n(f_1,\dots,f_n)=Z_n\Rea\sum_{j\in\odd}
       \mu(j)\chi(j)^n w_n(j)\prod_{i=1}^n z_j(f_i).
\end{equation}
Cauchy--Schwarz on two Fourier sequences and boundedness of the remaining ones prove absolute convergence. The real even distribution with coefficients
\[
 \widehat K_n(j)=\mathcal K_n\mu(|j|)\chi(|j|)^n w_n(|j|)
 \quad(j\text{ odd}),\qquad \widehat K_n(j)=0\quad(j\text{ even})
\]
has pairing \eqref{S-eq:V} and first coefficient $\mathcal K_n$. We shall prove
\begin{equation}\label{S-eq:localnorm}
 |V_n(f_1,\dots,f_n)|\le1\qquad(n\ge4).
\end{equation}
The value $1$ is attained by the frequency-one square waves, because
$Z_n\prod_{p>2}(1-w_n(p)p^{-n})=1$.

\subsection{A two-frequency inequality and concentration}

Set $c=\pi^2/8$. Parseval and the sharp bound for a single Fourier coefficient give
\begin{equation}\label{S-eq:basic}
 0\le b_j\le1,\qquad \sum_{j\in\odd}b_j^2\le c.
\end{equation}
Indeed, maximizing the phase of $\widehat f(j)$ bounds it by $\int|\cos jt|\,dm=2/\pi$.

The following elementary two-frequency inequality is the starting point of the concentration argument.

\begin{lemma}[Two frequencies]\label{S-lem:line}
For distinct $j,k\in\odd$, every response satisfies
\[
 b_j+b_k\le\frac43.
\]
\end{lemma}
\begin{proof}
Optimizing the two phases bounds the left side by
\[
 \sup_{\alpha,\beta}\frac14\int_0^{2\pi}
       |\cos(jt+\alpha)+\cos(kt+\beta)|\,dt.
\]
Use the cosine product identity and remove the greatest common divisor of $(j+k)/2$ and $|j-k|/2$. The remaining frequencies $r,s$ are distinct positive integers of opposite parity. The absolutely convergent expansion
\[
 |\cos t|=\frac2\pi+\frac4\pi\sum_{\ell\ge1}
              \frac{(-1)^{\ell+1}\cos(2\ell t)}{4\ell^2-1}
\]
then gives, uniformly in the phases,
\[
 b_j+b_k\le\frac4\pi\left(1+2\sum_{\ell\ge1}
       \frac1{(4\ell^2r^2-1)(4\ell^2s^2-1)}\right).
\]
Each summand decreases in each frequency. After ordering $r,s$, the largest expression is obtained at $r=1,s=2$. For $r=1,s=2$ the nonconstant Fourier products have signs $(-1)^\ell$, all aligned by the phase difference $\pi$. Equivalently, use $\cos t-\cos3t=4\cos t\sin^2t$; its absolute integral is $16/3$. The displayed majorant is therefore $4/3$, and the bound is sharp.
\end{proof}

\begin{lemma}[Moment envelope]\label{S-lem:moment}
Let $t=\max_{j\in\odd}b_j$ and let $p\ge3$ be an integer. Then
\[
 L_p:=\sum_{j\in\odd}b_j^p\le U_p:=1+\frac{c-1}{3^{p-2}}.
\]
If $t\ge2/3$, the stronger bound
\begin{equation}\label{S-eq:Pp}
 L_p\le P_p(t):=t^p+(4/3-t)^{p-2}(c-t^2)
\end{equation}
is valid. For $p\ge4$ and $0\le a\le1/20$,
\begin{equation}\label{S-eq:localmoment}
 L_p\le(1-a)^{p-4}U_4(1-25a/8)
 \quad\text{when }t=1-a.
\end{equation}
\end{lemma}
\begin{proof}
The maximum exists unless every coefficient is zero, because $(b_j)\in\ell^2$. Once a largest coefficient is removed, the line bounds each remaining one by $4/3-t$, proving \eqref{S-eq:Pp}. If $t\le2/3$, instead use $L_p\le ct^{p-2}<1$.

On $[2/3,1]$, $P_p$ is convex. With $h=4/3-t$, the second derivative of its second term is
\[
 (p-2)(p-3)h^{p-4}(c-t^2)
 +4(p-2)t h^{p-3}-2h^{p-2}\ge0.
\]
Its endpoint values are $c(2/3)^{p-2}<1$ and $U_p$. This proves the first assertion.

For the last assertion, expand the quartic envelope:
\[
 U_4-P_4(1-a)
 =\left(\frac{40}9-\frac{2c}3\right)a
  -\left(\frac{56}9+c\right)a^2+\frac83a^3.
\]
Subtracting $(25/8)U_4a$ leaves $a$ times a quadratic. Dropping its positive quadratic term and using $a\le1/20$ and $c<121/98$ gives the lower bound
\[
 \frac{40}{9}-\frac{2}{3}\frac{121}{98}
 -\frac{25}{8}\frac{905}{882}
 -\frac1{20}\left(\frac{56}{9}+\frac{121}{98}\right)
 =\frac{1481}{35280}>0.
\]
Thus $L_4\le U_4(1-25a/8)$. For $p\ge4$, the inequality
$L_p\le t^{p-4}L_4$ proves \eqref{S-eq:localmoment}.
\end{proof}

\begin{proposition}[A small common defect budget]\label{S-prop:budget}
Suppose $n\ge4$ and $|V_n(f_1,\dots,f_n)|\ge1$. Each response has a unique largest positive odd Fourier coefficient $t_i>19/20$. Put $a_i=1-t_i$ and $A=\sum_i a_i$. Then
\begin{equation}\label{S-eq:budget4}
 A<\frac{13}{250}.
\end{equation}
For $n\ge5$ there is the stronger estimate
\begin{equation}\label{S-eq:budgetlarge}
 A<B_n:=\frac3{100}\left(\frac{23}{57}\right)^{n-5}.
\end{equation}
\end{proposition}
\begin{proof}
H\"older gives $1\le Z_n\prod_i L_{n,i}^{1/n}$. In particular,
\begin{equation}\label{S-eq:individualLn}
 L_{n,i}\ge (Z_n^n U_n^{n-1})^{-1}.
\end{equation}
For $n\ge4$,
\[
 Z_n-1<\sum_{j\in\odd,\ j\ge3}j^{-n}
 \le3^{-n}+5^{-n}+\frac{5^{1-n}}{2(n-1)}
 <\frac54\,3^{-n}.
\]
The last step follows from $(3/5)^n(1+5/(2(n-1)))\le297/1250<1/4$. Since $n3^{-n}$ and $(n-1)3^{2-n}$ decrease, we have
\[
 n(Z_n-1)<\frac5{81},\qquad (n-1)(U_n-1)<\frac{23}{294}.
\]
For an integer $m$ and $mx<1$, expansion of the binomial gives $(1+x)^m\le(1-mx)^{-1}$. Thus the right side of \eqref{S-eq:individualLn} is greater than
\[
 (1-5/81)(1-23/294)=\frac{10298}{11907}.
\]
If $t_i\le19/20$, the convex envelope for $p=4$, or the bound $ct_i^2$ when $t_i\le2/3$, gives
\[
 L_{n,i}\le L_{4,i}\le
 \max\{4c/9,P_4(19/20)\}
 <\frac{1522897}{1764000}<\frac{10298}{11907}.
\]
Here $c<121/98$ was substituted in $P_4$. The displayed rational bounds
are separated by
\[
 \frac{10298}{11907}-\frac{1522897}{1764000}
 =\frac{73781}{47628000}>\frac3{2000}.
\]
This is a contradiction. Uniqueness follows from the two-frequency line.

Now \eqref{S-eq:localmoment} implies
\[
 1\le Z_n U_4\exp\left(-\frac{n-7/8}{n}A\right),
 \qquad A\le\frac{n}{n-7/8}\log(Z_nU_4).
\]
Both factors on the right decrease with $n$, so it suffices to use $n=4$. The elementary bounds $333/106<\pi<22/7$ give
\[
 Z_4U_4=\frac{1680}{17\pi^4}\frac{8+\pi^2/8}{9}
 <\frac{1680}{17(333/106)^4}\frac{905}{882}
 <1+\frac{411}{10000}.
\]
For $u=411/10000$, $\log(1+u)\le u-u^2/2+u^3/3$, and
\[
 \frac{32}{25}(u-u^2/2+u^3/3)<\frac{13}{250}.
\]
The last rational comparison has margin
\[
 \frac{13}{250}-\frac{32}{25}(u-u^2/2+u^3/3)
 =\frac{346462823}{781250000000}>\frac1{2500}.
\]
This proves \eqref{S-eq:budget4}. The displayed bounds on $\pi$, if needed without decimal tables, follow directly from alternating series in Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$.

For the geometric estimate, set $r=23/57$ and $b=6511/17689$. In \eqref{S-eq:Pp} divide by $t^n$ and use $t>19/20$ to obtain
\[
 L_n\le t^n(1+b r^{n-2}).
\]
Therefore
\[
 A\le\log Z_n+\log(1+b r^{n-2})
 <\frac54\,3^{-n}+b r^{n-2}.
\]
At $n=5$ this last expression is less than $3/100$ by direct rational multiplication. Each of its two terms decreases by a factor at most $r$ on increasing $n$ by one. This proves \eqref{S-eq:budgetlarge}.
\end{proof}

\begin{proposition}[Separation of different frequencies]\label{S-prop:mixed}
If each $t_i>19/20$ and two dominant frequencies differ, then
$|V_n|<7/10$ for every $n\ge4$.
\end{proposition}
\begin{proof}
Take responses $1,2$ with dominant frequencies $k_1\ne k_2$. Put $u_j=b_j(f_1)^2$ and $v_j=b_j(f_2)^2$. At each of $k_1,k_2$ their difference in absolute value exceeds
\[
 d=(19/20)^2-(23/60)^2=\frac{34}{45}.
\]
Consequently $\|u-v\|_2^2>2d^2$, whereas $\|u\|_2^2,\|v\|_2^2\le U_4$. Polarization gives
\[
 \sum_j b_j(f_1)^2b_j(f_2)^2<U_4-d^2.
\]
For two other responses, Cauchy--Schwarz bounds the corresponding sum by $U_4$. Drop the remaining factors, which are at most one, and apply Cauchy--Schwarz once more in \eqref{S-eq:V}. We obtain
\[
 |V_n|<Z_4\sqrt{U_4(U_4-d^2)}
 <\frac{203}{200}\sqrt{\frac{905}{882}
                     \left(\frac{905}{882}-\frac{1156}{2025}\right)}
 <\frac7{10}.
\]
The last inequality follows by squaring two positive quantities.
\end{proof}

Thus every possible violation has one common dominant frequency. No comparison between least common multiples or partition of the parties into frequency classes is required.

\subsection{Defects of an aligned square wave}

After a rotation, let $z_k(f)=1-a$ be real and positive, with $k\in\odd$. Write
\[
 f=q_k-2g,\qquad g=q_k h,\qquad 0\le h\le1,
 \qquad W=\int h\,dm.
\]
Here $h$ is $\pi$-periodic, and $g$ is antiperiodic. The rotation is restored when the responses are combined.

\begin{lemma}[Mass and harmonics]\label{S-lem:mass}
With this notation,
\begin{equation}\label{S-eq:mass}
 \pi W\le w(a):=2\arccos(1-a/2)
 \le\frac{2\sqrt a}{\sqrt{1-a/4}},
\end{equation}
and for odd $j\ge1$,
\begin{equation}\label{S-eq:harmonic}
 |x(j)|\le j^2a,\qquad x(j):=\pi j\chi(j)\widehat g(jk),
 \qquad x(1)=a.
\end{equation}
For $a\le3/100$, writing $d_N=\pi|\widehat g(N)|$ on positive odd indices,
\begin{equation}\label{S-eq:crudeenergy}
 \|d\|_\infty\le\frac{201}{100}\sqrt a,
 \qquad \sum_{N>0}d_N^4\le13a^{3/2}.
\end{equation}
\end{lemma}
\begin{proof}
Let $s_\ell=(\pi/2+\ell\pi)/k$ be the switches. In the local coordinate $u=k(t-s_\ell)$, average the $k$ distinct window densities to obtain $0\le\rho(u)\le1$, $|u|\le\pi/2$. Then
\[
 \pi W=\int\rho(u)\,du,\qquad
 a=\int\rho(u)|\sin u|\,du.
\]
For fixed mass, moving density towards $u=0$ decreases the cost. Filling the interval $[-w/2,w/2]$ therefore gives $a\ge2(1-\cos(w/2))$ with $w=\pi W$. This proves the first inequality in \eqref{S-eq:mass}. The second follows from $\arcsin x\le x/\sqrt{1-x^2}$.

Alignment says $\int\rho(u)\sgn(u)\cos u\,du=0$, and the exact window representation is
\[
 x(j)=ij\int\rho(u)\sgn(u)e^{-iju}\,du.
\]
Subtract $\cos u$ inside the integral and use
\[
 e^{-iju}-\cos u=-i\sin u\left(1+2\sum_{r=1}^{(j-1)/2}e^{-2iru}\right).
\]
Its absolute value is at most $j|\sin u|$, proving \eqref{S-eq:harmonic}.

Finally $|\widehat g(N)|\le W$ and $\sum_N|\widehat g(N)|^2\le W$. Antiperiodicity and reality split the energy equally between positive and negative indices. Hence
\[
 \sum_{N>0}d_N^4\le\frac{\pi^4 W^3}{2}
                       =\frac\pi2(\pi W)^3.
\]
For $a\le3/100$, $2/\sqrt{1-a/4}<201/100$, and
$(\pi/2)(201/100)^3<13$. These give \eqref{S-eq:crudeenergy}.
\end{proof}

Only dimension four needs more than \eqref{S-eq:crudeenergy}. The following estimate keeps the entire Fourier spectrum, including indices which are not multiples of $k$.

\begin{lemma}[Quartic energy at small cost]\label{S-lem:sharpenergy}
For $0\le a\le27/500$, the full positive-frequency energy satisfies
\begin{equation}\label{S-eq:sharpenergy}
 \sum_{N>0}|\pi\widehat g(N)|^4\le7a^{3/2}.
\end{equation}
Thus $E_4(a)=7^{1/4}a^{3/8}$ is an increasing concave bound for its fourth root.
The constant seven is a convenient uniform bound, not an optimal constant.
\end{lemma}
\begin{proof}
Write $M(c)=\arccos(1-c)$. Split $g$ into near and far parts at local distance $\pi/4$ from each switch, with costs $a_0,a_1$. For the far part, $\pi W_1\le\sqrt2a_1$, so
\[
 \pi^{3/4}\|\widehat g_{\rm far}\|_4\le(\sqrt2a_1)^{3/4}.
\]
Here $\Corr(u,v)(y)=\int_{\R}u(x)v(x+y)\,dx$ uses unnormalized measure on $\R$. For the near part, let
$\psi_\ell(u)=\sgn(u)h(s_\ell+u/k)\mathbf1_{|u|<\pi/4}$, with cyclic index $\ell$ modulo $k$. Define
\[
 F_d(y)=\frac1k\sum_{\ell<k}\Corr(\psi_\ell,\psi_{\ell+d})(y).
\]
Extend the window indices periodically modulo $k$; the alternating sign of $g$ is kept outside $\psi_\ell$. Since each window has width at most $\pi/(2k)$, its correlation is supported in a displacement interval of width $\pi/k$. The $k$ intervals in one half-period have disjoint interiors. On the interval $t=d\pi/k+y/k$, direct substitution in the normalized autocorrelation gives $(-1)^d F_d(y)/\pi$. Its squared modulus has period $\pi$, and $dt=dy/k$. Thus Parseval gives the exact identity
\begin{equation}\label{S-eq:nearidentity}
 \sum_{N\in\Z}|\widehat g_{\rm near}(N)|^4
   =\frac1{\pi^3k}\sum_{d<k}\int_{\R}|F_d(y)|^2\,dy.
\end{equation}
This is an identity for all Fourier indices, not for a projection onto $k\Z$.

Write $R_\ell=\|\Corr(\psi_\ell,\psi_\ell)\|_2$. Plancherel and Cauchy--Schwarz give
$\|\Corr(\psi_\ell,\psi_m)\|_2\le\sqrt{R_\ell R_m}$.
Minkowski, followed by Cauchy--Schwarz in $\ell$, now bounds the right side of \eqref{S-eq:nearidentity} by
$\pi^{-3}(k^{-1}\sum_\ell R_\ell)^2$.

For one window write $\psi=P-N$, where $P,N$ are its nonnegative parts on the two half-lines, of masses $L\ge l$. Their cross-correlations have disjoint interiors of support. Expanding the squared autocorrelation and dropping negative terms yields
\[
 R^2\le\|\Corr(P,P)\|_2^2+\|\Corr(N,N)\|_2^2
                          +4\|\Corr(P,N)\|_2^2.
\]
The one-dimensional rearrangement inequality gives
\[
 \|\Corr(P,P)\|_2^2\le\frac23L^3,\quad
 \|\Corr(N,N)\|_2^2\le\frac23l^3,\quad
 \|\Corr(P,N)\|_2^2\le Ll^2-\frac13l^3.
\]
For completeness, Riesz' inequality implies the needed convolution estimate by $L^2$ duality: test a nonnegative convolution against a nonnegative $L^2$ function of norm one, rearrange all three factors, and use that rearrangement preserves the test norm. Thus rearranging nonnegative factors cannot decrease the $L^2$ norm of their convolution. Under $0\le P,N\le1$ and fixed masses, convexity in each density reduces its maximum to indicator functions, first on a fine finite partition and then by $L^1$ approximation. Rearrangement replaces the sets by intervals. Their convolution is a triangle or trapezoid, whose squared integral is the last displayed expression. The classical rearrangement theorem is stated and proved in \cite[Theorem~4.1]{S-Burchard}; no stability theorem for rearrangement is used.

Consequently
\[
 R^2\le\frac23(L^3-l^3)+4Ll^2\le\sqrt2(L^2+l^2)^{3/2}.
\]
The last step follows, with $r=l/L$, from the polynomial identity
\[
 2(1+r^2)^3-[\tfrac23(1-r^3)+4r^2]^2
 =\tfrac29(r-1)^2(7r^4+38r^3+24r^2+14r+7).
\]
If the two side costs are $c_+,c_-$, the mass estimate on each side gives $L\le M(c_+)$, $l\le M(c_-)$, where $M(c)=\arccos(1-c)$. The function $M(c)^2$ is convex and vanishes at zero, so
$M(c_+)^2+M(c_-)^2\le M(c_++c_-)^2$.
Also $M(c)^{3/2}$ is concave for $0\le c\le2-\sqrt2$, the entire range of a near-window cost. Its second derivative has the sign of $\sin M-2M\cos M$, which is nonpositive on that range. Indeed $M<23/20$ there. Taylor's inequalities give
\[
 2\cos M-\frac{\sin M}{M}\ge
 1-\frac56M^2+\frac3{40}M^4-\frac1{360}M^6>0.
\]
The polynomial decreases on $[0,23/20]$ and is positive at $23/20$. This proves the required concavity on the full near-window cost range, not only at the average cost. Jensen over the windows proves
\[
 \sum_N|\widehat g_{\rm near}(N)|^4
           \le\frac{\sqrt2}{\pi^3}M(a_0)^3.
\]
Taking fourth roots and using Minkowski,
\[
 \pi^{3/4}\|\widehat g\|_4
 \le2^{1/8}M(a_0)^{3/4}+(\sqrt2a_1)^{3/4}.
\]
Set $a_1=as$. The concave first term is bounded by its tangent at $a_0=a$, namely $\alpha(1-\lambda s)$, where
\[
 \alpha=2^{1/8}M(a)^{3/4},\quad
 \lambda=\frac{3a}{4M(a)\sin M(a)},\quad
 \beta=(\sqrt2a)^{3/4}.
\]
Maximizing $-\alpha\lambda s+\beta s^{3/4}$ over $s\ge0$ gives
$27\beta^4/(256\alpha^3\lambda^3)$, and direct simplification yields
\[
 \pi^{3/4}\|\widehat g\|_4
 \le2^{1/8}M(a)^{3/4}(1+\tfrac12\sin^3M(a)).
\]
Reality and antiperiodicity divide its fourth power by two on positive indices. Hence
\[
 \sum_{N>0}|\pi\widehat g(N)|^4
 \le\frac{\pi}{\sqrt2}M(a)^3(1+\tfrac12\sin^3M(a))^4.
\]
For the stated cost range $M(a)<1/3$, since
$1-\cos(1/3)\ge1/18-1/1944>27/500$.
Taylor's inequality gives
\[
 a\ge\frac{M^2}{2}(1-M^2/12),\qquad
 \frac{M^2}{a}\le\frac{216}{107},\qquad
 1+\tfrac12\sin^3M\le\frac{55}{54}.
\]
The coefficient of $a^{3/2}$ is therefore at most
\[
 2\pi\left(\frac{108}{107}\right)^{3/2}
               \left(\frac{55}{54}\right)^4<7.
\]
The last comparison follows by squaring and using $\pi<22/7$:
$(44/7)^2(108/107)^3(55/54)^8<49$.
The zero-cost case is immediate. All subsequent concavity statements now concern only the power $a^{3/8}$, not an auxiliary trigonometric function.
\end{proof}

\subsection{One common frequency}

We now estimate the functional near a common square-wave frequency $k$. After rotations, each response has cost $a_i$ as above. Let $\rho$ be the total phase, $v=1-\cos\rho$, and $A=\sum_i a_i$.

Assume first that $k$ is squarefree. Set $\epsilon=\mu(k)\chi(k)^n$ and $r_1=Z_nw_n(k)\ge1$. A shift by $\alpha_i/k$ that aligns the $k$th coefficient multiplies the $jk$th coefficient by $e^{ij\alpha_i}$. Thus all multiples acquire the single total phase $j\rho$, whereas their moduli are unchanged. At odd multiples $jk$ with $(j,k)=1$, the coefficients relative to the vertex are
\[
 r_j=r_1\mu(j)w_n(j)j^{-n},\qquad
 \sum_{j\in\odd,\ (j,k)=1}r_j=1.
\]
The equality is the Euler product over primes not dividing $2k$. Put $x_i(j)=\pi j\chi(j)\widehat g_i(jk)$. On this frequency class the response coefficient is $(1-x_i(j))/j$, with its square-wave sign and phase restored. Outside $k\Z$, it is a pure defect coefficient.

For $j=1$, set $P=\prod_i(1-a_i)$. The two elementary product bounds
$1-A\le P\le1-A+A^2/2$ imply
\begin{equation}\label{S-eq:principaldeficit}
 1-P\cos\rho\ge A-A^2/2+(1-A)v\ge(1-A)(A+v).
\end{equation}
For $j\ge3$, subtract the vertex before expanding. The phase error is at most $j^2v$, because $1-\cos(j\rho)\le j^2(1-\cos\rho)$. The first-order defect error is at most $j^2A$. Their total contribution divided by $r_1$ is bounded by
\[
 \theta_n(A+v),\qquad
 \theta_n=\sum_{j\in\odd,\ j\ge3}j^{2-n}.
\]
Only terms involving at least two defects remain.

\subsubsection{Two and three defects}
Split the odd multiples at $j=11$. Since $9$ is not squarefree, the low-frequency bounds are
\begin{equation}\label{S-eq:lowconstants}
 \Lambda_2\le4\,3^{4-n},\qquad
 \Lambda_3\le204\,3^{4-n}\qquad(n\ge4).
\end{equation}
Here $4$ counts $3,5,7,11$, and $204=3^2+5^2+7^2+11^2$; the factors $w_n(j)$ can be dropped.

For two defects interpolate $|x_i(j)|$ between $j^2a_i$ and $j d_{i,jk}$ with exponent $1/5$ on the first bound. For three defects use $|x_i(j)|\le j d_{i,jk}$. H\"older in the frequency then gives the tail constants
\begin{equation}\label{S-eq:tails}
 W_2<\frac{41}{1000}13^{4-n},\qquad
 W_3<\frac1{10}13^{4-n}.
\end{equation}
Indeed at $n=4$ their respective powers are
\[
 W_2\le\left(\sum_{j\ge13,\ j\in\odd}j^{-8/3}\right)^{3/5}
 \le\frac{(3/10)^{3/5}}{12}<\frac{41}{1000},
\]
\[
 W_3\le\left(\sum_{j\ge13,\ j\in\odd}j^{-4}\right)^{1/4}
 \le\left(\frac1{6\cdot12^3}\right)^{1/4}<\frac1{10}.
\]
We used midpoint integral bounds for decreasing convex powers. Each additional factor in the multilinear form supplies at least another factor $1/13$ on the tail.

If $E(a_i)$ bounds $\|d_i\|_4$ and the relevant scalar factors are concave, Maclaurin's inequality followed by Jensen bounds the sum over $t$-element subsets by $\binom nt$ times the equal-cost expression, with $a=A/n$. Thus the two- and three-defect remainders divided by $A$ are bounded by
\begin{align}
 T_2&=\frac{\binom n2}{A}\left(\Lambda_2a^2+
                   W_2a^{2/5}E(a)^{8/5}\right),\label{S-eq:T2}\\
 T_3&=\frac{\binom n3}{A}\left(\Lambda_3a^3+
                   W_3E(a)^3\right).\label{S-eq:T3}
\end{align}
For $n=4$, the relevant powers are $a^{3/8}$ and $a^{1/2}$; both are concave. For $n\ge5$, the power bounds used below make it immediate.

\subsubsection{Dimension four}
Take $E(a)=7^{1/4}a^{3/8}$ from Lemma~\ref{S-lem:sharpenergy}.
The term with four defects includes every frequency, whether divisible by $k$ or not. Divided by $r_1$, it is at most
\[
 Z_4\prod_{i=1}^4E(a_i)\le7Z_4(A/4)^{3/2}.
\]
Including all frequencies is a harmless enlargement; no second copy of the nonmultiple-frequency energy is added.

Put $a=A/4$. Substitution in \eqref{S-eq:T2}--\eqref{S-eq:T3} gives the single scalar bound
\begin{align*}
 D_4&:=\theta_4+T_2+T_3+\frac{7Z_4a^{3/2}}A\\
 &\le\theta_4+6a+\frac{123}{2000}7^{2/5}
                  +204a^2+\frac1{10}(7^6a)^{1/8}
                  +\frac{7Z_4}{4}\sqrt a.
\end{align*}
All terms are nondecreasing in $a$. By \eqref{S-eq:budget4},
$A<A_*=13/250$ and $a<a_*=13/1000$. At this endpoint use
\[
 \theta_4<\frac{117}{500},\quad
 7^{2/5}<\frac{109}{50},\quad
 (7^6a_*)^{1/8}<\frac{63}{25},\quad
 \sqrt{a_*}<\frac{23}{200},\quad Z_4<\frac{203}{200}.
\]
The root comparisons follow by positive integer powers. The bound on
$\theta_4=\pi^2/8-1$ follows from $\pi<355/113$; the latter follows from alternating series in Machin's identity. Consequently
\[
 D_4<\frac{117}{500}+6\frac{13}{1000}
 +\frac{123}{2000}\frac{109}{50}
 +204\left(\frac{13}{1000}\right)^2
 +\frac{63}{250}+\frac{7}{4}\frac{203}{200}\frac{23}{200}
 =\frac{3747259}{4000000}<\frac{47}{50}<1-A_*.
\]
Combining this with \eqref{S-eq:principaldeficit} gives
\begin{equation}\label{S-eq:finaldeficit}
 1-\epsilon V_n\ge r_1\{(1-A-\theta_n)v+A(1-A-D_n)\}\ge0.
\end{equation}
In particular the common-frequency branch is settled for $n=4$.

\subsubsection{A single estimate for all dimensions at least five}
Now $A<B_n\le3/100$. Use only the elementary bounds
\[
 E(a)=13^{1/4}a^{3/8},\qquad w_0(a)=\frac{201}{100}\sqrt a
\]
from Lemma~\ref{S-lem:mass}. For an order $t\ge4$, interpolation between $\ell^4$ and $\ell^\infty$ gives
\[
 \|d_i\|_t\le13^{1/t}(201/100)^{1-4/t}
                         a_i^{(t-1)/(2t)}.
\]
The exponent is in $(0,1)$, so Maclaurin and Jensen apply again. For $t<n$, the remaining wave factors at $j\ge3$ contribute at most $3^{-(n-t)}$. For $t=n$ combine all positive frequencies, including those outside $k\Z$. After division by $r_1$ the sum of all these orders is at most
\begin{align}
 R_{\ge4}&\le Z_n13a^{3/2}\sum_{t=4}^n
             \binom nt3^{-(n-t)}w_0(a)^{t-4}\notag\\
 &\le Z_n13\binom n4a^{3/2}
                  \left(\frac{1+3w_0(a)}3\right)^{n-4}.\label{S-eq:highorders}
\end{align}
The last step is the binomial theorem and
$\binom nt\le\binom n4\binom{n-4}{t-4}$.

Since $a\le(3/100)/5=3/500$, we have $w_0(a)<1/6$. Hence
\[
 \frac{R_{\ge4}}A\le H_n:=
 \frac{203}{200}\,13\binom n4 n^{-3/2}\sqrt{B_n}\,2^{4-n}.
\]
Every term in $\theta_n+T_2+T_3+H_n$, with \eqref{S-eq:lowconstants}--\eqref{S-eq:tails} substituted and $A$ replaced by $B_n$, is largest at $n=5$. Here is a direct check covering all integers, without a list of dimensions. The two finite-frequency terms have successive ratios at most $2r/3$ and $2r^2/3$, respectively, where $r=23/57$. The two tail terms have ratios at most $5/52$ and $2/13$. Finally
\[
 \frac{H_{n+1}}{H_n}
 =\frac{n+1}{n-3}\left(\frac{n}{n+1}\right)^{3/2}\frac{\sqrt r}{2}
 \le\frac32\sqrt r<1.
\]
Also $\theta_n\le(c-1)3^{4-n}<\tfrac14 3^{4-n}$.

At $n=5$, $a=3/500$. The inequalities $13^{2/5}<3$,
$E(a)<7/25$, and $\sqrt a<39/500$ give
\[
 T_2<\frac{227}{6500}<\frac1{25},\qquad
 T_3<\frac{74567}{1218750}<\frac1{15},\qquad
 H_5<\frac{102921}{200000}<\frac8{15}.
\]
For example $E(a)^4=13a^{3/2}<13a(39/500)<(7/25)^4$, so these are elementary rational comparisons. Consequently, uniformly for every $n\ge5$,
\begin{equation}\label{S-eq:uniformD}
 D_n:=\theta_n+T_2+T_3+R_{\ge4}/A
 <\frac1{12}+\frac1{25}+\frac1{15}+\frac8{15}
 =\frac{217}{300}<\frac34<1-A.
\end{equation}
Equation~\eqref{S-eq:finaldeficit} therefore settles the common-frequency branch in every such dimension. The sharper window-energy lemma was not used here.

\subsubsection{Squareful frequencies and zero defect}
If $\mu(k)=0$, every multiple of $k$ is annihilated by the multiplier. Only a product of $n$ defects remains. Its absolute value is bounded by the all-frequency term already included above: for $n=4$ it is less than $7Z_4(A_*/4)^{3/2}<1$, and for $n\ge5$ it is at most $R_{\ge4}<3A/4<1$.

If $A=0$, each response is a rotated square wave. For squarefree $k$, the same phase estimate gives
$1-\epsilon V_n\ge r_1(1-\theta_n)(1-\cos\rho)\ge0$.
For squareful $k$ its value is zero. The argument for a squarefree common frequency bounds $\epsilon V_n$ for every total phase. Changing the sign of one response preserves its dominant amplitude and cost and adds $\pi$ to its aligned phase; applying the same argument therefore bounds $-\epsilon V_n$ as well. Thus it bounds the absolute value, not merely one orientation.

\subsection{Completion}
\begin{proof}[Proof of \eqref{S-eq:localnorm}]
Suppose a tuple had $|V_n|>1$. Proposition~\ref{S-prop:budget} gives dominant amplitudes greater than $19/20$. Proposition~\ref{S-prop:mixed} forces all dominant frequencies to coincide. Their total cost satisfies \eqref{S-eq:budget4}, and also \eqref{S-eq:budgetlarge} when $n\ge5$. The preceding common-frequency estimates, including the squareful case, give $|V_n|\le1$, a contradiction.
\end{proof}

\begin{corollary}[Equality and a quantitative contact tube]
\label{S-cor:higher-contact-tube}
For $n\ge4$, equality $|V_n(f_1,\ldots,f_n)|=1$ holds precisely for
\[
 f_i(t)=\sgn\cos(kt+\phi_i)\quad\hbox{almost everywhere},
 \qquad \sum_i\phi_i\in\pi\mathbb Z,
\]
where $k$ is one common positive odd squarefree integer. In the
common-squarefree-frequency regime of the proof, with the stated cost
bounds, $v=1-\cos\rho$, and $\epsilon=\mu(k)\chi(k)^n$, one has
\[
 1-\epsilon V_n\ge
 \begin{cases}
  A/125+(7/10)v,&n=4,\\
  (6/25)A+(4/5)v,&n\ge5.
 \end{cases}
\]
This second assertion is a bound on the specified contact tube, not a
sharp global stability theorem for arbitrary strategies.
\end{corollary}
\begin{proof}
In \eqref{S-eq:finaldeficit}, $r_1=Z_nw_n(k)\ge1$.
For $n=4$, use $A<13/250$, $\theta_4<117/500$ and
$D_4<3747259/4000000$; the coefficients of $A,v$ exceed $1/125,7/10$.
For $n\ge5$ use $A<3/100$, $\theta_n<1/12$ and
$D_n<217/300$; they exceed $6/25,4/5$.
At equality the localization proposition applies with $|V_n|\ge1$.
Distinct dominant frequencies and squareful common frequencies are
strictly excluded. Changing the sign of one response if necessary,
the displayed bound forces $A=0$ and $\rho\in2\pi\mathbb Z$.
The equality case of the single Fourier-coefficient bound makes each
response a rotated square wave. Undoing the possible sign change gives
the stated phase condition. Conversely, vertex inversion and the odd
harmonics give absolute value one for each of these tuples.
\end{proof}

Apply Lemma~\ref{S-lem:finite} to $K_n$ and combine the result with \eqref{S-eq:inversion}. This proves Theorem~\ref{S-thm:largen}. The entire argument for $n\ge4$ is independent of the finite three-factor witnesses introduced next.

\subsection{Switch-point identities used by the finite proof}
\label{S-sec:finite-switch}
The switch notation below is first used for antiperiodic sign responses
with finitely many jumps. An alternating unit-charge measure $\nu$ on a
half-period, with total mass one, represents the response as a finite
linear combination of translates of the first square wave. To verify this,
compare jumps on the half-period and its translate; the difference has no
jumps and is antiperiodic, hence is zero. This is an exact representation,
not a numerical approximation of the functional.

For a finite multiplier normalized by $V(q_1,q_1,q_1)=1$, let $R(\tau)$
be its value when the third first-frequency response is shifted by $\tau$,
and put $\Phi=1-R$. Multilinearity gives
\begin{equation}\label{S-eq:switch}
 1-V(f,g,h)=\sum_{p,q,r}\varepsilon_p\varepsilon_q\varepsilon_r
                  \Phi(p+q+r-S^*).
\end{equation}
Here $S^*$ is the sum of the three reference switches; the product of the
three total masses is one. The identity itself assumes no global
admissibility of the multiplier. Arbitrary bounded responses are reached
by layer-cake and approximation when the corresponding cost estimates
have been established; the finite-configuration identity alone does not
perform that extension.

\begin{theorem}[Clustered switches]\label{S-thm:local}
Suppose, on the range of sums of three switch displacements,
$\Phi(\tau)=2\int_0^{|\tau|}\varphi(u)\,du$, where $\varphi(0)=0$,
$\varphi'(0)\ge0$ and $\varphi''\ge0$. Then the alternating pairing
in \eqref{S-eq:switch} is nonnegative for three switch configurations
contained in that range.
\end{theorem}
\begin{proof}
Write $\nu_i$ for the alternating measure and $H_i$ for its $0/1$
distribution function. The $H_i$ equal one on a right half-line and zero
on a left half-line. For $t\ge0$, three integrations by parts give
\[
 \int (|P|-t)_+^2\,d(\nu_1*\nu_2*\nu_3)(P)
 =2\{(\mathbf1_{H_1^c}*\mathbf1_{H_2^c}*\mathbf1_{H_3^c})(t)
      +(\mathbf1_{H_1}*\mathbf1_{H_2}*\mathbf1_{H_3})(-t)\}\ge0.
\]
The convolutions here are ordinary Lebesgue convolutions on the local line;
the relevant slices are bounded, so the integrations have no unaccounted
boundary terms. Taylor's formula
$\Phi(P)=\varphi'(0)P^2+\int_0^\infty\varphi''(t)(|P|-t)_+^2dt$
now proves the assertion. On a finite range one may extend the convex
$\varphi$ linearly beyond that range. The analogous one- and two-switch
identities follow by one and two integrations; they are the Peano
identities used below.
\end{proof}

For the mass estimate used below, an aligned defect has $f=q_k-2g$,
$g=q_kh$, $0\le h\le1$, cost $a=1-|\widehat f(k)|/(2/\pi)$ and mass
$W=\int h\,dm$. Its near/far splitting uses the elementary bathtub bound
\begin{equation}\label{S-lem:defect}
 \pi W\le2\arccos(1-a/2).
\end{equation}
Indeed, at fixed mass the integral of the weight $|\cos kt|$ is smallest
when $h$ occupies the closest regions to the switches, equally on their
two sides. If their width in the rescaled coordinate is $u$, then
$\pi W=2u$ and $a=2(1-\cos u)$; filling any more distant points cannot
lower that cost. No older fourth-energy estimate is used by this bound.

The elementary first-harmonic lower bound used above is the functional
Bell construction of \cite{S-Zukowski1993,S-SenDeSenZukowski2002}.

\section{General estimates for finite three-party witnesses}\label{S-D-sec:M19}
The estimates in this section are the common analytic inputs to the finite
$D_{41}$ norm theorem. We state the reductions as sufficient conditions;
their numerical hypotheses are checked on the exact rational witnesses in
Section~\ref{S-D-sec:D41}. Intermediate Euler and prime-only records are not
used as premises. Their original proofs remain in the source history.

\emph{Normalisation.} Put $z_N(f)=(\pi/2)\widehat f(N)$,
$a_N(f)=|z_N(f)|$, $\zeta_N=\prod_{i=1}^3z_N(f_i)$, and
$p_N(f)=N\chi(N)z_N(f)$. Then $p_N(q_1)=1$, and
$a(f)=1-|p_1(f)|$ is the cost. Write
$V=\sum_dc_d\Re\zeta_d$ and $c_1^*=\max_d|c_d|$.

\subsection{Reduction to the vertices}\label{S-D-ss:red}
The following estimates explain the finite global tests preceding the
vertex-by-vertex verification. Put $C=\pi^2/8$, $M=c_1^*$ and
\[
 t=\sqrt{\frac3{2M}-\frac C2},\qquad X_-=1-t,\qquad
 h=\frac43-t,\qquad Q=C-t^2.
\]
A response has \emph{type} $k$ if $a_k\ge t$; type $0$ means that
all its coefficients are smaller than $t$. We require the displayed
square root to be real, $0<t\le1$, $t^2>Q>h^2$, and the sufficient
monotonicity condition
\begin{equation}\label{S-eq:type-monotonicity}
 t h\sqrt{\frac{Q}{Q-h^2}}\le\frac43.
\end{equation}
All these conditions hold for $D_{41}$, as verified below. Parseval gives
$\sum_d a_d(f)^2\le C$; since $2t^2>C$, there is at most one type.
Lemma~\ref{S-lem:line} gives $a_j+a_k\le4/3$ at different positive
odd frequencies. Thus a response of type $k$ has $a_d\le h$ for $d\ne k$.
Write $a_{i,d}=a_d(f_i)$. In every pattern we bound
$|V|\le M\sum_d a_{1,d}a_{2,d}a_{3,d}$.

\paragraph{Two responses without type.}
Let $m=\max_d a_{3,d}$, attained at $j$, and put
$u=a_{1,j}$, $v=a_{2,j}$. If $m\le2/3$, Cauchy--Schwarz gives
$\sum_d a_{1,d}a_{2,d}a_{3,d}\le2C/3$.
Otherwise the other coefficients of the third response are at most
$q=4/3-m$, and two applications of Cauchy--Schwarz give
\begin{align*}
 \sum_d a_{1,d}a_{2,d}a_{3,d}
 &\le muv+q\sqrt{(C-u^2)(C-v^2)}\\
 &\le\sqrt{[mu^2+q(C-u^2)][mv^2+q(C-v^2)]}\\
 &\le mt^2+qQ\le t^2+Q/3.
\end{align*}
Here $u,v<t$, $m>2/3$, $m\le1$ and $t^2>Q$ justify the last two
monotonicities. The first case has the same upper bound because
$t^2>C/2$. By the definition of $t$, $M(t^2+Q/3)=1$.
Thus the pattern $(0,0,\cdot)$ cannot violate the norm bound.

\paragraph{Different supported types.}
For $(k,k,l)$, $k\ne l$, the contribution at $k$ is at most $h$;
Cauchy--Schwarz bounds all remaining contributions by $Q$. For three
distinct types $(j,k,l)$, the term at $l$ is at most $h^2$, and the
remaining terms are at most $h\sum_d a_{1,d}a_{2,d}\le hC$.
For $(0,k,l)$ put $b=a_{2,l}$, $c=a_{3,k}$; both are at most $h$.
The first response is bounded by $t$ on the remaining frequencies,
and $a_{1,k}+a_{1,l}\le4/3$. With $m=\max(b,c)$ this gives
\begin{align*}
 \sum_d a_{1,d}a_{2,d}a_{3,d}
 &\le a_{1,k}c+a_{1,l}b+
      t\sqrt{(Q-b^2)(Q-c^2)}\\
 &\le\frac43m+t\sqrt{Q(Q-m^2)}
 \le\frac43h+t\sqrt{Q(Q-h^2)}.
\end{align*}
The derivative of the penultimate expression is
$4/3-tm\sqrt{Q/(Q-m^2)}$, nonnegative on $[0,h]$ by
\eqref{S-eq:type-monotonicity}. Hence these three patterns are excluded
when, respectively,
\[
 M(h+Q)<1,\qquad M(h^2+hC)<1,\qquad
 M\left(4h/3+t\sqrt{Q(Q-h^2)}\right)<1.
\]
These are precisely the mixed-pattern tests used by the verifier.

\paragraph{A common type outside the support.}
There is no contribution at that type. The remaining sum is at most
$hQ$ for $(k,k,k)$, and at most $h\sqrt{CQ}$ for $(0,k,k)$:
use the pointwise bound $h$ on one typed response and
Cauchy--Schwarz on the other two. The corresponding tests are
$MhQ<1$ and $Mh\sqrt{CQ}<1$.

\paragraph{One common supported frequency.}
Only a common supported $k$, with possibly one response without type,
remains. Set $y_i=1-a_k(f_i)$, $A=\sum_i y_i$ and $s=A/3$.
At $k$, AM--GM gives $\prod_i(1-y_i)\le(1-s)^3$.
For the remaining frequencies, H\"older with exponent three and the
two-frequency bound give
\[
 \sum_{d\ne k}\prod_i a_{i,d}
 \le\prod_i\left[\sum_{d\ne k}a_{i,d}^3\right]^{1/3}
 \le\prod_i g(y_i)^{1/3},\qquad
 g(y)=(1/3+y)\bigl(C-(1-y)^2\bigr).
\]
For $0\le y\le1$ both factors of $g$ are positive, and
\[
 (\log g)''(y)
 =-\frac1{(y+1/3)^2}
  -\frac2{C-(1-y)^2}
  -\frac{4(1-y)^2}{[C-(1-y)^2]^2}<0.
\]
It follows that $\prod_i g(y_i)^{1/3}\le g(s)$. This is
log-concavity, not Jensen's inequality applied to $g$ itself.
We have proved the universal expression
\[
 |V|\le M\left[(1-s)^3+(1/3+s)
                   \left(C-(1-s)^2\right)\right].
\]
At least two responses have type $k$, so $s\le(1+2X_-)/3$.
Writing $U(s)$ for the bracket, direct differentiation gives
$U''(s)=28/3-12s>0$ on this interval for the $D_{41}$ thresholds
$X_-\le X^+<1/10$. Thus the two verified endpoint tests on
$[s_U,(1+2X_-)/3]$ exclude this interval; hence only
$A\le A_U:=3s_U$ remains.

\paragraph{An exact check of the additional hypothesis for $D_{41}$.}
Its rational coefficient sum satisfies
$21/20<M<5251/5000$. Using $157/50<\pi<22/7$ in the formulas
above gives $9/10<t<1$ and $Q>2/5$, hence $h<13/30$.
The rounded threshold $X^+=49587/500000\ge X_-$ used in the code
has the same bounds (and only increases $Q$). Therefore
\[
 \left(t h\sqrt{\frac Q{Q-h^2}}\right)^2
 <\frac{(13/30)^2(2/5)}{2/5-(13/30)^2}
 =\frac{338}{955}<\frac9{25}<\frac{16}{9}.
\]
Here $Q/(Q-h^2)$ decreases with $Q$ and increases with $h$.
Accordingly, a rational implementation uses a lower enclosure of
$Q$ to certify $Q>h^2$ and \eqref{S-eq:type-monotonicity}; the upper
bounds for the type contributions use an upper enclosure instead.
Thus \eqref{S-eq:type-monotonicity} holds with ample rational margin.
This analytic check adds no new numerical band or change of witness.

\emph{Decimation.} Let $g_i=D_kf_i$ with
$\widehat{D_kf_i}(N)=\widehat f_i(kN)$, so $a(g_i)=y_i$.
At a saturated vertex choose the sign so that
$b_N^{(k)}=\pm c_{kN}\chi(N)N^{-3}$ obeys
$\sum_Nb_N^{(k)}=1$ and $b_1^{(k)}=|c_k|$.
It suffices to show
\[
 F_{b^{(k)}}(g_1,g_2,g_3):=
 \sum_Nb_N^{(k)}\left(1-\Re\prod_ip_N(g_i)\right)
 \ge \sum_{k\nmid d}|c_d|\prod_i a_d(f_i).
\]
The right side is the contribution of frequencies not divisible by $k$.
All decimated coefficients are determined by the given finite witness;
no norm theorem for a different truncation is assumed.

\subsection{The prime harmonics: the osculating disc}\label{S-D-ss:spring}
No exact ``one-notch'' reduction of the physical response is needed here.
For an aligned measurable response write $g=q_1(1-2h)$, where
$0\le h\le1$ and $h$ is $\pi$-periodic, and put
$\widetilde h(v)=h(\pi/2-v)$ on $(0,\pi)$.
Alignment means $\int_0^\pi\widetilde h(v)\cos v\,dv=0$.
Direct Fourier integration gives, for $N=2n+1$,
\begin{equation}\label{S-eq:D41-defect-measure}
 p_N(g)=1-\int_0^\pi K_N(v)\,dm(v),\qquad
 dm(v)=\widetilde h(v)\sin v\,dv,\qquad m((0,\pi))=y,
\end{equation}
where $y=1-z_1(g)$ and
\[
 K_N(v)=N\frac{\sin Nv-i(\cos Nv-\cos v)}{\sin v}
       =N(1+2\zeta+\cdots+2\zeta^n),\qquad\zeta=e^{2iv}.
\]
The endpoint values are understood by continuity. Thus $m$ is a positive
measure of mass $y$. Dropping its density and alignment restrictions
only enlarges the attainable coefficient set. The disc and spring bounds
below apply to its convex average; they do not assert that an atom of this
relaxed measure is itself a physically realizable single notch.
In particular $K_N(0)=N^2$.

\begin{lemma}[osculating disc]\label{S-D-lem:disc}
For every odd $N=2n+1$ the curve $K_N$ lies in its osculating disc at $N^2$, the disc $D(c_N,r_N)$ with $c_N=\frac{N^2+3}4=n^2+n+1$, $r_N=\frac34(N^2-1)=3n(n+1)$.
\end{lemma}
\begin{proof}
The curvature calculation identifies the candidate disk; the issue is to
show that the rest of the curve remains inside it. We do this with two
elementary trigonometric regions. No location of a special-function zero
is needed.

The cases $n=0,1$ give a point and the circle $3+6e^{i\varphi}$.
For $n\ge2$ use
$K_N=N(1+2e^{i\varphi}+\cdots+2e^{in\varphi})$.
At $\varphi=0$ its first two derivatives are $iNn(n+1)$ and
$-Nn(n+1)(2n+1)/3$. The radius of curvature is therefore $3n(n+1)$,
and its centre is $N^2-3n(n+1)=c_N$.
Writing $u=\varphi/2$, direct expansion gives
\[
 r_N^2-|K_N-c_N|^2=\frac{2N T_n(u)}{\sin^2u},
\]
where
\[
 T_n(u)=n(n+1)(2n+1)\sin^2u
       +n(n-1)\sin^2((n+1)u)
       -(n+1)(n+2)\sin^2(nu).
\]
The endpoints follow by continuity, and $T_n(\pi-u)=T_n(u)$ reduces
the task to $0\le u\le\pi/2$. For $n=2$, $T_2=32\sin^6u$.
Assume henceforth $n\ge3$ and set $u_0=2/(n+1)$.

\emph{Near the contact: $0<u\le u_0$.}
Let $F(t)=\sin^2(u\sqrt t)$, $a=n^2$ and $b=(n+1)^2$. Then
\[
 n(n+1)T_n=ab(b-a)F(1)-b(b-1)F(a)+a(a-1)F(b).
\]
This is $a(a-1)b(b-1)(b-a)$ times the divided difference
$[0,1,a,b]F$, hence has the sign of $F'''(\xi)$ for some $0<\xi<b$.
Put $w=2u\sqrt\xi$. Differentiation gives
\[
 F'''(\xi)=\frac{4u^6}{w^5}h(w),\qquad
 h(w)=(3-w^2)\sin w-3w\cos w.
\]
Here $0<w<4$. On $(0,\pi)$, the identities
\[
 h'(w)=w(\sin w-w\cos w),\qquad
 (\sin w-w\cos w)'=w\sin w
\]
show $h(w)>0$, both auxiliary functions vanishing at zero.
On $[\pi,4]$, use $4<3\pi/2$: both terms in the expression for
$h$ are nonnegative and cannot vanish together. Thus $T_n(u)>0$
in the near region.

\emph{Away from the contact: $u_0\le u\le\pi/2$.}
Set $\sigma=|\sin(nu)|$ and $\delta=2\sin(u/2)$. Since
$|\sin((n+1)u)-\sin(nu)|\le\delta$,
\[
 T_n(u)\ge L_u(\sigma):=
 n(n+1)(2n+1)\sin^2u
 +n(n-1)(\sigma-\delta)_+^2-(n+1)(n+2)\sigma^2.
\]
For $\sigma\le\delta$, this is bounded below by
\[
 (n+1)\delta^2
 \left[n(2n+1)\cos^2(u/2)-(n+2)\right]\ge0.
\]
For $u\ge\pi/3$ this covers all $\sigma\le1$.
Otherwise $L_u$ is concave on $[\delta,1]$, so only its value at $1$
remains. Write
\[
 \Phi_n(u)=n(n+1)(2n+1)\sin^2u
       +n(n-1)(1-2\sin(u/2))^2-(n+1)(n+2).
\]
On $[u_0,\pi/3]$,
\[
 \Phi_n'(u)\ge n(n+1)(2n+1)\sin(2u)-2n(n-1)>0.
\]
Indeed, the minimum of $\sin(2u)$ is at an endpoint;
$\sin(2u_0)\ge10/[3(n+1)]$, because $2u_0\le1$, and
$\sin(2\pi/3)=\sqrt3/2>5/6$. Each endpoint bound makes the preceding
lower bound strictly positive.
Finally $\sin u_0\ge u_0-u_0^3/6$ and
$2\sin(u_0/2)\le u_0\le1/2$ give
\[
 \Phi_n(u_0)\ge\frac{2P(n)}{9(n+1)^5},\qquad
 P(n)=27n^5+15n^4-102n^3-134n^2-61n-9.
\]
This is positive for $n\ge3$: with $v=n-3\ge0$,
\[
 P(n)=27v^5+420v^4+2508v^3+7048v^2+8936v+3624.
\]
Both endpoint values of $L_u$ are therefore nonnegative.
The two regions cover $[0,\pi/2]$, completing the disk inclusion.
\end{proof}

\noindent\emph{Peeling.} For the harmonic $N$ put $\Delta_N=N^2A-|1-\prod_ip_N(g_i)|$; here $p_N(g_i)\in D(1-c_Nx_i,r_Nx_i)$. Since $\max_{u\in D(\alpha,\rho)}|\nu-uQ|=|\nu-\alpha Q|+\rho|Q|$, peeling the discs one at a time gives, while $c_NA\le1$ (the \emph{reach} $1/c_N$ of the harmonic $N$),
\[
\Delta_N\ge\kappa_Ne_2-\eta_Ne_3,\qquad\kappa_N=c_N^2+2r_Nc_N-r_N^2,\quad\eta_N=c_N^2N^2+r_N(r_N-2c_N)(r_N-c_N),
\]
$e_2,e_3$ the elementary symmetric functions of the costs. For $N=3$ the curve $K_3=3+6\zeta$ \emph{is} the circle, and the bound is sharp up to a natural threshold:

\begin{lemma}[Horodiscs and the exact three-disc threshold]\label{S-D-lem:horo}
For $|w|>1$ put $\tau(w)=|w-1|^2/(|w|^2-1)$, and include the
point $w=1$ with value zero. The closed sublevel sets $\{\tau\le c\}$,
$0\le c<1$, are exterior discs tangent to the unit circle at $1$.
For two such points,
$\tau(w_1w_2)\le\tau(w_1)+\tau(w_2)$.
Consequently, if $u_l\in D(\beta_l,\rho_l)$, $\rho_l\ge0$,
$\alpha_l=\beta_l-\rho_l>0$ and
$\sum_l\rho_l/\beta_l\le1-\prod_l\alpha_l$, then
\[
 |1-\prod_lu_l|\le1-\prod_l\alpha_l.
\]
For the three $N=3$ discs $D(1-3x_i,6x_i)$, $x_i\ge0$, this gives
\[
 |1-\prod_ip_3(g_i)|\le1-\prod_i(1-9x_i),\qquad
 \Delta_3\ge81e_2-729e_3,
\]
provided $A=\sum_i x_i\le A_3=(2-\sqrt[3]5)/3$.
The threshold is sharp for the stated disc-product inequality.
\end{lemma}
\begin{proof}
For $w=e^{s+i\theta}$, $s>0$,
\[
 \tau(w)=\tanh(s/2)+\frac{2\sin^2(\theta/2)}{\sinh s}.
\]
Use the subadditivity of $\tanh$, the superadditivity of $\sinh$,
$|\sin(u+v)|\le|\sin u|+|\sin v|$, and
$(a+b)^2/(h+k)\le a^2/h+b^2/k$ for $h,k>0$.
The point $1$ follows directly, or by taking a limit within a tangent disc.
Completing the square gives
$D(\beta,\rho)=\alpha\{\tau\le\rho/\beta\}$, where
$\alpha=\beta-\rho$. If $M_0=\prod_l\alpha_l$, the hypothesis implies
$M_0\le1$, and the target disc is
$D(1,1-M_0)=M_0\{\tau\le1-M_0\}$. Subadditivity proves the first assertion.

For the three-disc application let $s_i=3x_i$, $p=\sum s_i$,
$q=\sum_{i<j}s_is_j$, $r=s_1s_2s_3$, and $p_0=2-\sqrt[3]5$.
We have $0\le p\le p_0<7/24<3/10$, since $(41/24)^3<5$.
In particular all left endpoints $1-3s_i$ are positive.
Multiplying the required inequality by $\prod_i(1-s_i)>0$ gives
\begin{align*}
 \Psi(p,q,r)={}&p-5q+21r-3p^2+12pq-30pr\\
               &-9q^2+36qr-27r^2\ge0.
\end{align*}
The elementary bounds are $0\le q\le p^2/3$, $0\le r\le p^3/27$ and
\[
 9r\ge4pq-p^3.
\]
For completeness, after ordering $s_1\ge s_2\ge s_3$, the latter is
\[
 p^3+9r-4pq
 =(s_1-s_2)^2(s_1+s_2-s_3)
   +s_3(s_1-s_3)(s_2-s_3)\ge0.
\]
On the relevant box,
$\partial_r\Psi=21-30p+36q-54r>11$.
Thus one may replace $r$ by
$r_0=\max\{0,(4pq-p^3)/9\}$. There are two different ranges of $q$.

If $0\le q\le p^2/4$, use $r_0=0$.
Here $\partial_q\Psi(p,q,0)=12p-5-18q<0$, so the minimum is at
$q=p^2/4$ and equals
\[
 H(p)=p(1-p/2)(1-15p/4+9p^2/8).
\]
The last factor decreases for $0\le p\le7/24$ and equals $1/512$
at $p=7/24$. Hence $H(p)>0$ for $p>0$.

If $p^2/4\le q\le p^2/3$, set
$F_p(q)=\Psi(p,q,(4pq-p^3)/9)$. Direct differentiation gives
\[
 F_p''(q)=-\frac23(4p-9)(4p-3)<0.
\]
Its minimum on that interval is therefore at an endpoint. The left
endpoint is $H(p)$; the right is
\[
 F_p(p^2/3)=\frac p3(1-p/3)^2\bigl((2-p)^3-5\bigr)\ge0.
\]
The case $p=0$ is immediate. This proves the inequality on the entire
feasible region, including the threshold. For $p>0$, polynomial equality
at the threshold requires $p=p_0$ and $q=p^2/3$, hence equal costs.

Finally take equal costs $x_i=p/9$ and points on their circles
\[
 u_i(\theta)=1-p/3-(2p/3)e^{i\theta}.
\]
For $p_0<p<1/3$, expansion at $\theta=0$ yields
\[
 |1-u_1(\theta)^3|^2
 =[1-(1-p)^3]^2
 +\frac23p^2(1-p)\bigl[5-(2-p)^3\bigr]\theta^2+O(\theta^4).
\]
The quadratic coefficient is positive. The claimed inequality fails
arbitrarily close above the threshold, proving its sharpness for the disc
product. No assertion that every disc point is a measurable response is
needed or inferred.
\end{proof}

\begin{lemma}[the spring]\label{S-D-lem:spring}
Let $P$ be a set of frequencies $N>1$ with $b_N<0$, shares $\theta_N\in[0,1]$, $\beta_N=\theta_N|b_N|$ and $V=b_1-\sum_P\beta_NN^2$. If $V\ge b_1A$, then the spring $F^+=b_1(1-\mathrm{Re}\prod_ip_1)-\sum_P\beta_N(1-\mathrm{Re}\prod_ip_N)$ satisfies $F^+\ge V\!A+\sum_P\beta_N\Delta_N-b_1(e_2-e_3)$. Hence, if $c_NA\le1$ for $N\in P$ (and $A\le A_3$ if $3\in P$ is treated by Lemma~\ref{S-D-lem:horo}),
\[
F^+\ \ge\ \mathrm{lb}(A):=V\!A+\min\bigl(0,G_2-G_3^+\tfrac A9\bigr)\tfrac{A^2}3,\qquad G_2=\sum_P\beta_N\kappa_N-b_1,\ G_3=\sum_P\beta_N\eta_N-b_1,
\]
with $(\kappa_3,\eta_3)=(81,729)$ under Lemma~\ref{S-D-lem:horo}; and for $P=\emptyset$, $F^+\ge b_1(1-(1-\frac A3)^3)$.
\end{lemma}
\begin{proof}
With the total rotation $\rho$ and $P_N=\prod_i p_N(g_i)$ as given by \eqref{S-eq:D41-defect-measure}, $1-\mathrm{Re}(e^{iN\rho}P_N)\le|1-P_N|+(1-\cos N\rho)$ and $1-\cos N\rho\le N^2(1-\cos\rho)$; the rotation terms add up to $(b_1P_1-\sum\beta_NN^2)(1-\cos\rho)\ge(V-b_1A)(1-\cos\rho)\ge0$, and $1-P_1=e_1-e_2+e_3$. Then $e_3\le\frac A9e_2$, $e_2\le\frac{A^2}3$ (Maclaurin); for $P=\emptyset$ use $P_1\le(1-\frac A3)^3$.
\end{proof}

\subsection{All other frequencies: caps and the Parseval ball}\label{S-D-ss:ball}

The scalar constant in the linear-window barrier is
$\kappa_*:=\sup_{u>0}(-2\cos u)_+/u^2$. A sufficient exact bound is
\begin{equation}\label{S-eq:window-scalar-price}
 \kappa_*<\frac3{11}<\frac6{7\pi}.
\end{equation}
Here is an analytic check, avoiding a decimal maximisation. For
$u^2\le22/3$, the alternating cosine remainder gives
\[
 \cos u+\frac3{22}u^2\ge P(u^2),\qquad
 P(y)=1-\frac4{11}y+\frac1{24}y^2-\frac1{720}y^3.
\]
On $[0,22/3]$, $P''\ge1/45$, while
$P(6)=1/55$ and $P'(6)=-3/220$. Hence
$P(y)\ge1/55-(3/220)(y-6)+(y-6)^2/90\ge271/19360>0$.
For $u^2\ge22/3$, $-\cos u\le1\le3u^2/22$;
the supremum is still strict, by continuity on compact intervals and
decay at infinity. Finally $\pi<22/7$ proves the second inequality.
This checks the scalar margin in the barrier; it does not by itself
replace the cap or the global norm argument.

The frequencies outside the spring (the rest $(1-\theta_N)|b_N|$ of each spring frequency, the frequencies with $b_N>0$, the noise) are paid as follows. For a harmonic $N$ of $g$, $b_N(1-\mathrm{Re}\prod p_N)\ge b_N-|b_N|N^3\prod_ia_N(g_i)$, and $|p_N|\le1$ fails in general ($p_{15}=1+15a$ for a notch in the middle of a half-period). We use concave \emph{caps}: for a function of cost $y$,
\begin{itemize}
\item (Lemma W) $a_N\le\frac1N+y/\sin\frac{7\pi}{6N}$, proved by a linear barrier and one crossing of distribution functions, using the sufficient scalar margin \eqref{S-eq:window-scalar-price}; the complete distribution argument is given in Appendix~\ref{S-app:linear-cap-proof};
\item (Lemma II) $a_N\le\frac y{\sin\tau}+\frac\tau4+\frac{2\pi}{3N^2\tau}$ for $0<\tau<\frac\pi2$, by the two-end calculation in Corollary~\ref{S-cor:second-cap-proof};
\item (noise) for $k\nmid d$, $\nu=d/k$ and $M=2k/\gcd(d-k,2k)$: $a_d\le\frac y{\sin\tau}+\frac\tau4+\frac{2\pi}{3M^2\nu^2\tau}$, and for $\nu\tau<1$ a sharper bound of order $\sqrt y$ from the exact average over the orbit of the $M$ windows (Lemma~\ref{S-lem:orbit-cap-proof});
\end{itemize}
$\tau$ may be any admissible parameter. The verifier chooses a parameter for each band; its optimality is not required for the upper bound. With $X_d=(\prod_ia_d(f_i))^{1/3}$ the caps give $X_d\le\bar a_d(s)$, and the \emph{refined Parseval ball}
\[
\sum_dX_d^2\le R_2(s)=\frac{\pi^2}8-(1-s)^2-\sum_{j\ge3\ \mathrm{odd},\ j\ \text{not in the ball}}\Bigl(\frac{(1-j^2s)^+}j\Bigr)^2
\]
holds for the following reason. The defect representation
\eqref{S-eq:D41-defect-measure} gives $\Re p_j\ge1-j^2a$ and therefore
$|z_j|\ge(1-j^2a)_+/j$, in the common aligned phase.
For the retained frequency set $I$, put
$S_i=\sum_{d\in I}|z_d(f_i)|^2$. Subtracting the unused harmonics
from Parseval gives $S_i\le R_2(x_i)$, and hence
\[
 \sum_{d\in I}X_d^2
 \le(S_1S_2S_3)^{1/3}
 \le\frac13\sum_iS_i
 \le\frac13\sum_iR_2(x_i)\le R_2(s).
\]
The last step uses concavity: each subtracted function
$(1-j^2s)_+^2/j^2$ is convex. The series is dominated by
$\sum j^{-2}$, and at every positive $s$ only finitely many of its
terms are active. Their derivatives vanish at the switching points.
Thus a tangent at any positive anchor majorizes $R_2$ throughout the
band, even when the active set changes. Replacing $\pi$ by a verified
upper bound only adds a constant and preserves this property.

For clarity, let $I_{\rm h}$ be the retained harmonics and
$I_{\rm n}$ the retained noise frequencies. Put $\theta_N=0$ for a
harmonic not assigned to the spring. Its residual constant and absolute
weight are $(1-\theta_N)b_N$ and
$W_N=(1-\theta_N)|b_N|N^3$, respectively; a noise frequency has
$W_d=|c_d|$ and no constant term. For every $\mu\ge0$
(\emph{Lagrange lemma}),
\begin{align*}
 F_{b^{(k)}}-\mathrm{noise}\ge{}&\mathrm{lb}(A)
       +\sum_{N\in I_{\rm h}}(1-\theta_N)b_N-\mu R_2(s)\\
 &-\sum_{d\in I_{\rm h}\sqcup I_{\rm n}}
       \bigl(W_d\bar a_d(s)^3-\mu\bar a_d(s)^2\bigr)_+.
\end{align*}
The disjoint union keeps a harmonic index and a noise index distinct.
The scalar inequality behind this dual estimate is
\[
 W x^3-\mu x^2\le (W c^3-\mu c^2)_+,
 \qquad 0\le x\le c,\quad W,\mu\ge0.
\]
For $W>0$, the only interior stationary point other than zero is a
minimum. Moreover $H(x)=(Wx^3-\mu x^2)_+$ is convex and nondecreasing
on $x\ge0$: it is zero up to $\mu/W$, and thereafter
$H''(x)=6Wx-2\mu\ge4\mu$; the derivative jumps upwards at activation.
The cases $W=0$ or $\mu=0$ follow directly.
For a fixed branch and admissible $\tau$, every cap is a nonnegative
affine function of each individual cost. AM--GM first bounds the
geometric mean of the three caps by their value at $s=A/3$.
Consequently $H$ composed with the cap is convex in $A$.
The tangent contribution $\mu R_2$ is affine. Subtracting these losses
from the concave spring therefore produces a concave lower bound.
This proves why the two endpoint checks control the entire band.
All shares, branches, prices, and the tangent anchor are held fixed
on that band; their numerical optimality is not required.

For completeness, concavity of the spring follows directly from its
formula. With $c=G_3^+/9$, the nonlinear part is
$\min(0,G_2-cA)A^2/3$. If $G_2\le0$ its second derivative is
$(2G_2-6cA)/3\le0$. If $G_2>0$, the term is zero before its activation
and then has negative second derivative; its first derivative jumps
downwards at activation. The empty-spring expression is concave for
$0\le A\le3$, which includes all intervals used here.

\subsection{The vertex theorem}\label{S-D-ss:vertex}
At a vertex $k$ of $V$ let $P_k=\{N>1:b^{(k)}_N<0\}$. The \emph{natural points} are the scales of all frequencies of the vertex: $1/c_N=4/(N^2+3)$ for every harmonic $N>1$ of $b^{(k)}$ (the harmonic $N$ changes regime at $c_NA\approx1$, whether it is in the spring or in the ball), the switch $s_d$ of every noise frequency $d$ (the cost at which the better of the two noise caps, each with its optimal $\tau$, changes from the sharper bound for $\nu\tau<1$ to the other one), $A_3$ if $3\in P_k$, and $A_U$. The \emph{first spring change} $Z$ is the smallest reach $1/c_N$, $N\in P_k$ (or $A_3$).

\begin{theorem}[vertex theorem]\label{S-D-thm:vertex}
$F_{b^{(k)}}\ge\text{noise}$ for $0<A\le A_U$ if the following hold.
(a) \emph{From zero:} the Lagrange lemma with $\mu=0$, all shares $1$, the caps W and the noise caps with a common $\tau(s)=c\sqrt{s}$ ($s=A/3$ and $c$ fixed by any admissible endpoint parameter), is positive at $Z$ (or at a smaller point $R_k$, the reach of this check).
(b) \emph{Bands:} between consecutive natural points above $Z$ (resp.\ $R_k$), the spring consisting of the frequencies of $P_k$ within their reach, with branches, $\tau$ and the tangent of $R_2$ taken at one end of the band and any one fixed $\mu\ge0$, is positive at both ends.
\end{theorem}
\begin{proof}
(a) $\mathrm{lb}$ is concave with $\mathrm{lb}(0)=0$, so $\mathrm{lb}/A$ does not increase; with every negative weight in the spring the loss vanishes at $A=0$ (the cap W equals $1/N$ there) and loss$/A$ does not decrease (for the common-price noise caps with $\tau(s)=c\sqrt{s}$, noise$/\sqrt{s}$ is nondecreasing). So margin$/A$ does not increase and one check suffices. (b) Concave minus convex on the band is positive if it is positive at both ends.
\end{proof}

\noindent The shares $\theta_N\in[0,1]$ are free parameters.
The recorded rational choices were obtained by search, but neither their
optimality nor an exact noise-branch transition is a proof obligation.
The scale points merely suggest a partition. Any rational subdivision
with verified spring domains, fixed admissible prices, endpoint margins,
and complete coverage gives the same conclusion.

\paragraph{Application, rather than a second record calculation.}
The preceding theorem provides a sufficient inequality at each vertex and
cost band. For the present manuscript it is applied only to the $D_{41}$
witness below. Older Euler-family and prime-only verification tables are
not required for this implication and are not repeated as new norm claims.

\section{The M\"obius dual truncated at 41: \texorpdfstring{$\kappa_3\ge2.035119$}{kappa3 >= 2.035119}}\label{S-D-sec:D41}
The uncorrected contact candidate $K^*$ discussed in Section~\ref{S-sec:remaining} is determined by its values $\mu(k)\chi(k)$ at the square-wave triples. We truncate these values. A \emph{vertex set} is a finite set $D$ of odd squarefree numbers with $1\in D$; for it put
\[
V_D=\sum_Nc_N\,\mathrm{Re}\,\zeta_N,\qquad c_N=\mu(N)\chi(N)\,S_D(N),\qquad S_D(N)=\sum_{m\ \mathrm{odd}:\ Nm\in D}m^{-3}.
\]

\begin{lemma}[vertex sets]\label{S-D-lem:vset}
(i) The value of $V_D$ at the square-wave triple of frequency $k$ with zero total phase is $\mu(k)\chi(k)$ for $k\in D$ and $0$ otherwise. (ii) $c_1=\sum_{n\in D}n^{-3}$, so $|V_D|\le1$ implies $\kappa_3\ge\frac{\pi^3}{16}\sum_{n\in D}n^{-3}$. (iii) At the vertex $1$ the weights are $b_N=\mu(N)S_D(N)N^{-3}$, $\sum_Nb_N=1$, and
\[
K(0):=\sum_Nb_NN^2=\sum_{n\in D}\ \prod_{p\mid n}\bigl(p^{-3}-p^{-1}\bigr).
\]
\end{lemma}
\begin{proof}
(i) For the square wave $q_k$ of frequency $k$, $z_{kj}(q_k)=\chi(j)/j$ for odd $j$ and $z_N(q_k)=0$ for $k\nmid N$. Since $c_{kj}=0$ unless $kj$ is squarefree, $\mu(kj)\chi(kj)=\mu(k)\chi(k)\mu(j)\chi(j)$, and the value is
\[
\sum_jc_{kj}\frac{\chi(j)^3}{j^3}=\mu(k)\chi(k)\sum_j\frac{\mu(j)}{j^3}S_D(kj)=\mu(k)\chi(k)\sum_{n:\ kn\in D}n^{-3}\sum_{j\mid n}\mu(j)=\mu(k)\chi(k)\,[k\in D].
\]
(ii) is $S_D(1)$; the finite Bell bound then follows from Lemma~\ref{S-lem:finite} once the local norm has been proved. (iii) $b_N=c_N\chi(N)N^{-3}$, $\sum_Nb_N$ is the value at $q_1$, and $\sum_N\mu(N)N^{-1}S_D(N)=\sum_{n\in D}n^{-3}\sum_{N\mid n}\mu(N)N^2=\sum_{n\in D}n^{-3}\prod_{p\mid n}(1-p^2)$.
\end{proof}

\noindent For the set of all odd squarefree numbers, coefficientwise inversion gives
$c_N=\mu(N)\chi(N)\prod_{p\nmid2N}(1+p^{-3})$ at squarefree $N$, and zero
otherwise. This is an algebraic full-contact candidate, not a proof of
its local admissibility. The finite set below is a size truncation, to
which the independent norm theorem applies.

\begin{theorem}\label{S-D-thm:D41}
Let $D_{41}=\{1,3,5,7,11,13,15,17,19,21,23,29,31,33,35,37,39,41\}$ be the set of odd squarefree numbers up to $41$. For antiperiodic $f_1,f_2,f_3:\T\to[-1,1]$, $|V_{D_{41}}|\le1$; thus $\mathrm{Lo}(V_{D_{41}})=1$ and
\[
\kappa_3\ge\frac{\pi^3}{16}\sum_{n\in D_{41}}n^{-3}=\frac{\pi^3}{16}\cdot1.0501715\ldots=2.0351194\ldots,
\]
i.e.\ $v^{\mathrm{GHZ}_3}_{XY}\le0.491372$.
\end{theorem}
Write $\underline\kappa_3(D_{41})=(\pi^3/16)\sum_{m\in D_{41}}m^{-3}$
for this particular lower bound; it is denoted $B_{41}$ in the accompanying article.
\noindent The gap from the arithmetic upper bound is
$0.000209980139179\ldots$, exactly the missing squarefree tail in
Proposition~\ref{S-prop:dual-gap}. Everything except one corner follows from Section~\ref{S-D-sec:M19}. In \S\ref{S-D-ss:D41hard} we say what the corner is and why it is hard, in \S\ref{S-D-ss:D41idea} how it is solved; the proof follows in \S\S\ref{S-D-ss:D41red}--\ref{S-D-ss:D41win}, and Remark~\ref{S-D-rem:D41set} records the present limitation of this verification route.

\subsection{What remains, and why it is hard}\label{S-D-ss:D41hard}
The reduction of \S\ref{S-D-ss:red} holds with $c_1^*=c_1<1.0501716$ (all other $|c_N|\le1.0451$), $X_-\le0.0992$ and $A_U=0.2118$, and Theorem~\ref{S-D-thm:vertex} holds at all seventeen vertices $k\ne1$ and at the vertex $1$ on $[\frac1{13},A_U]$. At the vertices $k\ne1$ we cut every band into two halves; at the vertex $1$ we cut $[\frac1{13},A_3]$ and $[A_3,\frac17]$ into four equal parts and keep $[\frac17,A_U]$. This is allowed: the proof of Theorem~\ref{S-D-thm:vertex}(b) uses only that the spring frequencies are within their reach on the band (and $A\le A_3$ if $3$ is treated by Lemma~\ref{S-D-lem:horo}) and that the caps hold for every cost with the branch and $\tau$ fixed at one end; both pass to every sub-band of a band between consecutive natural points. On a narrow band the bounds at its ends are closer to the truth; without the halving the band $[s_{29},s_{23}]$ fails at the vertices $3$ and $7$ ($-0.0076A$, $-0.0094A$). With the reduction and the lemmas of \S\S\ref{S-D-ss:spring}--\ref{S-D-ss:ball} these are $564$ explicit inequalities; the smallest band margin is $0.0038A$, at $A=\frac1{13}$ at the vertex $1$.
The from-zero regimes have a smaller minimum normalized margin:
at $k=15$, with upper cost $657/10000$, the exact certificate margin
is strictly greater than $3.47\cdot10^{-5}$. This is a verification
reserve, not an optimal constant. The count of eight global output
rows includes two logical repetitions (one threshold test repeated,
and one endpoint also contained in a two-endpoint test); it counts
reported checks, not independent propositions. \emph{What remains is the vertex $1$ for small total cost, $0\le A\le\frac1{13}$.}

\emph{The problem.} At the vertex $1$ there is no noise, and by Lemma~\ref{S-D-lem:vset} the weights are $b_N=\mu(N)S_D(N)N^{-3}$, $D=D_{41}$, with $b_1=c_1$. Theorem~\ref{S-D-thm:vertex} bounds every harmonic by its modulus, and then the spring of the negative weights has the slope $V=b_1-\sum_{b_N<0}|b_N|N^2=-0.092<0$: the primes $3,\dots,41$ cost $\sum_pS_D(p)/p=1.142$, more than $b_1$. With the signs the slope is positive, because the composites $15$, $21$, $33$, $35$, $39$ have positive weights and give back $0.199$:
\[
K(0)=\sum_Nb_NN^2=\sum_{n\in D_{41}}\ \prod_{p\mid n}\bigl(p^{-3}-p^{-1}\bigr)=1.05017-1.14180+0.19880=0.107178 .
\]
So we keep the whole signed kernel. At the vertex $1$ the identity \eqref{S-eq:switch} reads
\[
F(\rho):=1-V_{D_{41}}=\bigl\langle\mu_f*\mu_g*\mu_h,\ \Phi_0(\rho+\cdot)\bigr\rangle,\qquad\Phi_0(z)=\sum_Nb_N(1-\cos Nz),\qquad K=\Phi_0'',
\]
where $f,g,h$ are the three functions, $\mu_f$ is the measure of the switch points of $f$ (alternating unit charges in a half period, of total $+1$) in the coordinate aligned with $q_1$, and $\rho$ is the total phase. $F$ is affine in each function under the linear constraints of alignment and cost, so the extremal functions take the values $\pm1$. Near $0$, $\Phi_0(z)\approx\frac12K(0)z^2$: $\Phi_0$ is the spring of the vertex and $K(0)$ its stiffness.

\emph{Three difficulties.} (a) \emph{The contact margin is small.}
The exact finite expression for $K(0)$ above is positive, but absolute
values of its harmonic contributions destroy the required cancellation.
Increasing the cutoff changes this balance and does not automatically
preserve the norm. Infinite unweighted comparison series must not be
identified with the coefficientwise weighted limit; see
Remark~\ref{S-D-rem:D41}.
(b) \emph{The kernel is rough.} $K'$ has $18$ harmonics of amplitude about $1$, one for each $N\in D_{41}$, up to the frequency $41$. Bounds by moduli lose the margin; what matters is decided by the signs $\mu(N)$.
(c) \emph{Three functions.} By Theorem~\ref{S-thm:local} and the remark after it, $\langle\nu_1*\dots*\nu_k,\Phi_0\rangle\ge0$ for $k$ clustered alternating measures if $\Phi_0^{(k)}\ge0$ (Taylor's formula with the kernels $(|P|-t)_+^{k-1}$; for $k=3$ also $K(0)\ge0$ is used). For one function this asks for $\Phi_0'\ge0$ on $(0,\pi)$, which holds; for two, for $K\ge0$ on $[0,\frac\pi2]$, which holds (property (K1$'$) below); for three, for $K'\ge0$, which holds only on $[0,0.369]$. Beyond $0.369$ there is no sign, only a balance of the spring against the ripple of $K$.

\paragraph{What the reported checks certify.}
The $564$ S2 outputs comprise four auxiliary checks, eight global
reduction tests, seventeen from-zero margins, $259$ band-end margins
(each output certifies both ends), and $276$ spring-validity checks.
The first auxiliary output still runs the archived proof of the disc
through a spherical-Bessel zero. It is a redundant cross-check: the
present Lemma~\ref{S-D-lem:disc} is proved analytically without that input.
Keeping the archived verifier does not make that zero a premise of the
present proof. The count $564+85=649$ is the number of reported checks,
not a minimal set of logically independent assertions; S0 is separate.

The small signed block is linked to the proof as follows. The supplementary
obligation map gives one row for each reported check, with the source
function, its exact inequality, and the corresponding manuscript label.
\begin{center}\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.27\linewidth}p{0.14\linewidth}>{\raggedright\arraybackslash}p{0.47\linewidth}}
\toprule
Proof obligation & Outputs & Checking function and meaning\\\midrule
Normalisation and outer signs & $4$ &
\texttt{replay\_all.worker}, \texttt{atom\_capacity.k1prime},
\texttt{replay\_all.outer}: $\sum b_m=1$, $K>0$ and outer derivative signs.\\
Atomic profiles & $55$ &
\texttt{core\_k0.band\_valley}, \texttt{band\_end}:
anchor value minus both upper bounds for the variation debts is positive.\\
Window centring & $2$ &
\texttt{fw\_centred.main}: the centring price is positive and
$x+\sigma/\sin x$ is increasing.\\
Frayed windows & $24$ &
\texttt{fw\_centred.band}: the anchor value minus its adverse
fraying contribution and both variation debts is positive.\\
\bottomrule
\end{tabular}
\end{center}
The mapping is a specification of the verification, not a substitute for
checking the directed-arithmetic routines and the analytic envelopes.

\subsection{The idea}\label{S-D-ss:D41idea}
\emph{1. Exclude the worst function.} $F$ is linear in $\mu_h$. Let $h$ be the most expensive of the three functions and forget its cost: $F\ge\mathcal W(\Theta_{fg})\ge\mathcal V_I(\Theta_{fg})$, where $\Theta_{fg}=\mu_f*\mu_g*\Phi_0$ is the profile of the pair and $\mathcal V(\varphi)$ is the smallest value of $\langle\mu,\varphi\rangle$ over all measures of switch points $\mu$ on an arc, the cleverest third function. $\mathcal V(\varphi)\ge0$ says that the extra valleys of $\varphi$ together are not deeper than its value at an anchor.

\emph{2. The pair is the spring plus a smeared kernel.} By the case of two functions, $\Theta_{fg}=\Phi_0+\int P(t)K(\cdot+t)\,dt$ with a Peano kernel $P\ge0$ of small cost $\int P\cos\le\beta'=13/250$ (the bound is derived in Lemma~\ref{S-D-lem:measurable-pair-budget}).

\emph{3. Cut $P$ into pieces and share the spring.} $P$ is a superposition of pieces $W$, one for each defect point $x$ of $f$ or $g$: a half-window $(0,x)$, frayed by the defects of the partner. $\mathcal V$ is superadditive, so each piece may receive the share $c(W)/\beta'$ of the spring, $c(W)$ its cost, and must then be nonnegative on its own.

\emph{4. Small pieces are atoms, paid in one currency.} An atom $K(\cdot+t)$, a point mass of $P$ at $t$, costs $\cos t$, and it carries a fixed \emph{currency} $\omega$ times its cost: $\mathcal V(\Phi_0+\omega\cos t\,K(\cdot+t))\ge0$ up to $t_K=1.1$, with $\omega=\frac9{100}$ (Lemma~\ref{S-D-lem:atoms}). This estimate uses the signs of the actual M\"obius kernel; it is not a
generic theorem for every finite cutoff. Within a piece the atoms pool their springs, and the cheap atoms pay for the expensive ones; the joint fraying budget gives one analytic inequality on $x\le11/20$ (Lemma~\ref{S-D-lem:pool}); we retain the old interface $x_P=0.539165$ for the unchanged large-window estimates. The pooling needs $\omega>\beta'$, so that the near atoms have a surplus.
The chosen price $9/100$ is sufficient for the verified atom inequalities.
Neither the stiffness $K(0)$ nor a failed attempt to certify a larger price
is substituted for those inequalities, and no optimality of $\omega$ is
claimed.

\emph{5. Large pieces are windows.} A window sums its atoms, $\int_0^xK(\cdot+t)\,dt=\Phi_0'(\cdot+x)-\Phi_0'$, which damps the frequency $N$ by about $1/(Nx)$: the ripple averages out. The fraying of the end is centred like the defects of one function (Lemma~\ref{S-D-lem:centre}) and enters only through cheap smoothings of $K$ and $\Phi_0'$, bounded by linear-programming duality at prices in the same currency $\omega$; three bands of the end (below $x_P$, the plateau of $K$ and its edge), each cut into eight parts, pass with certified margin at least $0.0169$ (Lemma~\ref{S-D-lem:fw}).

\noindent One construction appears on three levels:
\begin{center}\small
\begin{tabular}{llllll}\toprule
level & object & centred at & kernel & cost & budget\\\midrule
atom & $K(\cdot+t)$ & --- & --- & $\cos t$ & weight $\omega\cos t$\\
pair & $\mu_f*\mu_g$ & its centre & $P\ge0$ & $\int P\cos$ & $\beta'=13/250$\\
window end & fraying $m$ & $x'=x+\Delta$ & $Q\ge0$ & $\int Q\cos$ & $\sigma=0.0393$\\\bottomrule
\end{tabular}
\end{center}
The repeated mechanism is centring, retaining a nonnegative Peano kernel,
and assigning a share of the baseline profile in proportion to the cosine
cost. The final test is the alternating variational minimum
$\mathcal V_I$, or equivalently its endpoint-minus-total-variation formula
below. It is \emph{not} the ordinary minimum of the profile at one point:
several secondary valleys can contribute to the worst third response.

The constants in the reduction play different roles. The total cost cutoff
$A\le1/13$ comes from the preceding vertex cover. The bound $\beta'$ is
then the available pair budget after the most expensive response is removed,
and $\sigma$ bounds the partner's fraying at its centre. The price $\omega$
and the interface $x_P$ are sufficient choices used to join two estimates;
they are not additional extremal constants of the Bell problem. Their exact
definitions and overlap conditions, rather than their rounded decimals,
are used in the proof.

\subsection{Reduction to pieces}\label{S-D-ss:D41red}
The atom and window bounds used here are checked on the fixed interval
$I=[-\pi/2-\delta_I,\pi/2+\delta_I]$, where
$\delta_I=1/15+2/39$. This enlargement is retained solely as a
conservative verification domain. It is no longer required to locate
the third response by a separate phase estimate.
\emph{The functional $\mathcal V$.} A measure of switch points on an interval $I$ consists of alternating unit charges, the first and the last $+1$. For $\varphi$ on $I$ let $\mathcal V_I(\varphi)=\min_\mu\langle\mu,\varphi\rangle$ over these measures. Then:
(V1) for every anchor $r\in I$, $\mathcal V_I(\varphi)=\varphi(r)-\int_{w<r}(\varphi')^+-\int_{w>r}(\varphi')^-$ (the worst $\mu$ puts its charges at the bottoms of valleys and the tops of ridges); we call the two integrals the \emph{debts};
(V2) $\mathcal V_I$ is concave and positively homogeneous, so $\mathcal V_I(\sum\varphi_i)\ge\sum\mathcal V_I(\varphi_i)$, also for integrals;
(V3) $\mathcal V_I(\Phi_0)=0$, and $\varepsilon\mapsto\mathcal V_I(\Phi_0+\varepsilon\psi)$ is concave, so if it is nonnegative at $\varepsilon_0>0$, it is nonnegative on $[0,\varepsilon_0]$.

For the trigonometric polynomials used here, (V1) is equivalently
\begin{equation}\label{S-eq:alternating-TV}
 \mathcal V_{[a,b]}(\varphi)
 =\frac{\varphi(a)+\varphi(b)-\int_a^b|\varphi'(w)|\,dw}{2}.
\end{equation}
Indeed substitute $(u)^+=(|u|+u)/2$ and
$(u)^-=(|u|-u)/2$ into (V1). Formula~\eqref{S-eq:alternating-TV}
is independent of an anchor and includes every secondary oscillation.
It is not a replacement for the variation estimates in the atom lemma:
a perturbed profile need not have a single valley. For an arbitrary
absolutely continuous function the same formula describes the infimum
over finite alternating measures; finite critical sets suffice for
attainment in the present polynomial case.

\begin{lemma}[The exact half-period minimum]\label{S-lem:halfperiod-minimum}
Let $\varphi$ be absolutely continuous and satisfy
$\varphi(w+\pi)=2c-\varphi(w)$. Then the infimum over finite
alternating unit-charge measures of total mass one on any half-period is
\begin{equation}\label{S-eq:halfperiod-minimum}
 \mathcal W(\varphi)
 :=c-\frac12\int_r^{r+\pi}|\varphi'(w)|\,dw
 =\mathcal V_{[r,r+\pi]}(\varphi),
\end{equation}
independently of $r$. It is invariant under translation of the profile,
concave and positively homogeneous. If $I$ contains a half-period,
$\mathcal W(\varphi)\ge\mathcal V_I(\varphi)$.
\end{lemma}
\begin{proof}
The endpoint sum on a half-period is $2c$, and $|\varphi'|$ is
$\pi$-periodic almost everywhere. Substitute in
\eqref{S-eq:alternating-TV}. The last assertion is inclusion of the
classes of alternating measures. Concavity and positive homogeneity
follow from the integral norm formula. Finite alternating measures
approach the infimum in the absolutely continuous case; for the
trigonometric polynomials here a finite critical set attains it.
\end{proof}
Every profile used below has this form: $\Phi_0(w+\pi)=2-\Phi_0(w)$
and $K(w+\pi)=-K(w)$. Thus a piece
$(c(W)/\beta')\Phi_0+B_W$ has constant part $c(W)/\beta'$.
For an unfrayed window $W=(0,x)$ the exact target is therefore
\begin{equation}\label{S-eq:direct-window-halfperiod}
 \mathcal W\left(\frac{\sin x}{\beta'}\Phi_0
                 +\Phi_0'(\cdot+x)-\Phi_0'\right)
 =\frac{\sin x}{\beta'}-
 \frac12\int_r^{r+\pi}
 \left|\frac{\sin x}{\beta'}\Phi_0'(w)+K(w+x)-K(w)\right|\,dw.
\end{equation}
This is an exact whole-window criterion. It does not assert a new
nonnegativity bound for arbitrary frayed windows. The stronger
bounds on $\mathcal V_I$ remain sufficient, including all their atom
and window checks.

The superadditive lower bound suffices for the present proof. Its exact
cancellation remainder is retained in Appendix~\ref{S-app:variation-controls};
that refinement is not assumed in any of the atom or window estimates below.

\emph{Two tools.} (K1$'$) $K\ge0$ on $[0,\frac\pi2]$; hence $\Phi_0'$ increases on $[-\frac\pi2,\frac\pi2]$, $\Phi_0'(\pi-z)=\Phi_0'(z)$, and $\Phi_0$ decreases and then increases on every interval $I\subset(-\pi,\pi)$ around $0$. (Debts on a cell.) For a trigonometric polynomial $u$ on $J=[a,b]$,
\[
\int_Ju^+\le\min\Bigl\{\tfrac12\Bigl(\int_Ju+\sqrt{|J|{\textstyle\int_J}u^2}\Bigr),\ |J|\max\Bigl(0,\tfrac12\bigl(u(a)+u(b)+\sqrt{|J|{\textstyle\int_J}u'^2}\bigr)\Bigr)\Bigr\}
\]
(Cauchy--Schwarz twice; the moments are integrals in closed form). The bound holds for every partition; we use the \emph{natural cells} between consecutive critical points of $K$ (and of $K'$ where stated), which make it sharp, and bisect a cell where the bound is too coarse.

\begin{lemma}[Phase-free exclusion of the third response]\label{S-D-lem:phase}
Let $A\le1/13$, let $h$ be a most expensive response, and let
$\Theta_{fg}=\mu_f*\mu_g*\Phi_0$ be written about the centre of the
other pair. For every total phase $\rho$,
\begin{equation}\label{S-eq:phase-free-reduction}
 1-V_{D_{41}}(f,g,h)
 \ge\mathcal W(\Theta_{fg})\ge\mathcal V_I(\Theta_{fg}).
\end{equation}
\end{lemma}
\begin{proof}
There is a direct proof for every bounded measurable pair, without an
approximation by switch measures. Write $a_m=\mu(m)\chi(m)S_{D_{41}}(m)$
and, before centring the coordinates, set
\[
 \Theta_{fg}(w)=1-\Re\sum_m
       \frac{\chi(m)a_m}{m}\,\overline{z_m(f)z_m(g)}e^{imw},
 \qquad
 T_{fg}(t)=\frac\pi2\Re\sum_m
       a_m z_m(f)z_m(g)e^{-imt}.
\]
Both sums are finite. For finite switch responses the first formula is
exactly $\mu_f*\mu_g*\Phi_0$, by the Fourier switch identity; it also
defines the pair profile for arbitrary measurable responses.
Since $e^{im\pi/2}=i\chi(m)$ for odd $m$,
\[
 T_{fg}(t)=\frac\pi2\Theta_{fg}'(t+\pi/2),\qquad
 V_{D_{41}}(f,g,h)=\int h(t)T_{fg}(t)\,\frac{dt}{2\pi}.
\]
The function $T_{fg}$ is real and antiperiodic. Thus its sign is an
admissible last response (assign zero on its zero set), and
\begin{equation}\label{S-eq:direct-halfperiod-dual}
 \sup_h V_{D_{41}}(f,g,h)=\|T_{fg}\|_{L^1(dt/(2\pi))}
 =\frac12\int_r^{r+\pi}|\Theta_{fg}'(w)|\,dw.
\end{equation}
Consequently the first infimum of $1-V_{D_{41}}$ is exactly
$\mathcal W(\Theta_{fg})$. Centring the pair or introducing the total
phase only translates the profile, which leaves this value unchanged.
Lemma~\ref{S-lem:halfperiod-minimum} gives
$\mathcal W(\Theta_{fg})\ge\mathcal V_I(\Theta_{fg})$.
The cost hypothesis and the choice of the most expensive response are
needed for the subsequent pair budget, not for this dual identity.
\end{proof}
The elimination is exact for every total phase. Thus the remaining task is
entirely a property of the physically admissible pair. Its normalization
$\sum b_N=1$, its Peano decomposition, and the positive atom and window
bounds are separate necessary inputs; the dual identity does not supply them.

A finite list of checks can cover the pair only after its geometry and its
budget have been derived from the actual responses. We do this directly for
bounded measurable functions. The following construction is not an
approximation by switching measures. It also explains why a positive density
with only a small scalar cost is an insufficient replacement for the pair.

Put $b_0=\pi/2$ and $E(u)=\mathbf1_{(-\infty,0)}(u)$. After alignment,
$z_1(f)=1-a_f$. For a cut $s$ define
\[
 Q_f(u)=\begin{cases}
 1,&u<-b_0,\\
 (1+f(s+\pi/2+u))/2,&|u|<b_0,\\
 0,&u>b_0,
 \end{cases}
 \qquad d_f=Q_f-E.
\]
The transfer $d_f$ is nonpositive on the left, nonnegative on the right,
compactly supported, and bounded in modulus by one. Integration by parts on
the fixed half-period, or direct integration of $f$, gives for odd $N$
\begin{equation}\label{S-eq:D41-transfer-fourier}
 \mathfrak m_f(N):=1-iN\int d_f(u)e^{-iNu}\,du
       =e^{iNs}N\chi(N)z_N(f).
\end{equation}
The symbol $\mathfrak m_f$ is a Fourier multiplier, not a positive measure.

\begin{lemma}[Balanced cuts for measurable responses]\label{S-D-lem:balanced-cut}
If $0\le a\le1/26$, a cut $|s|<1/2$ can be chosen so that
$\int d_f=0$. With
\[
 z_f=\int|d_f(u)|\sin|u|\,du,\qquad
 \varsigma(a)=\frac{1-\sqrt{1-4a+2a^2}}2,
\]
one has $z_f\le\varsigma(a)\le\sigma:=\varsigma(1/26)<1/25$.
\end{lemma}
\begin{proof}
The continuous function $F(s)=\frac12\int_s^{s+\pi}f(t)\,dt$ equals
$-s$ for the reference square wave on $|s|\le\pi/2$.
Antiperiodicity and the defect-mass estimate \eqref{S-lem:defect} imply
\[
 |F(s)+s|\le2\arccos(1-a/2)<2/5.
\]
The last inequality at $a=1/26$ follows from
$\cos(1/5)\le1-1/50+1/15000<51/52$.
Thus $F(-1/2)>0>F(1/2)$; at a zero, $\int d_f=F(s)=0$.
The Fourier identity at $N=1$ reads
\[
 e^{is}(1-a)=1-z_f+iY_f,\qquad
 Y_f=-\int d_f(u)\cos u\,du.
\]
Subtract $\int d_f=0$ and use $1-\cos u\le|\sin u|$ on the
half-period to obtain $|Y_f|\le z_f$. Also
$z_f=1-(1-a)\cos s\le a+s^2/2<1/2$.
Consequently $(1-a)^2\le(1-z_f)^2+z_f^2$, and the smaller quadratic
root gives $z_f\le\varsigma(a)$. The case $a=0$ has $s=0$.
\end{proof}

\begin{lemma}[A proved budget for the two cheaper responses]
\label{S-D-lem:measurable-pair-budget}
If $a_f+a_g+a_h\le1/13$ and $a_h\ge\max(a_f,a_g)$, the balanced
transfers satisfy
\begin{equation}\label{S-eq:D41-rational-pair-budget}
 1-(1-a_f)(1-a_g)\cos(s_f+s_g)
 \le\varsigma(a_f)+\varsigma(a_g)
 \le1-\frac{\sqrt{1367}}{39}<\beta':=\frac{13}{250}.
\end{equation}
Each partner has sine cost at most $\sigma=\varsigma(1/26)$.
\end{lemma}
\begin{proof}
The two costs are at most $1/26$. Multiplication of the exact coefficients
$1-z_i+iY_i$, rather than separate bounds on the two centre angles, gives
\[
 1-\Re[(1-z_f+iY_f)(1-z_g+iY_g)]
 =z_f+z_g-z_fz_g+Y_fY_g\le z_f+z_g.
\]
Put $x=\max(a_f,a_g)$ and $y=\min(a_f,a_g)$. Then
$2x+y\le1/13$, and
\[
 1\le\varsigma'(a)=\frac{1-a}{\sqrt{1-4a+2a^2}}
 \le\frac{25}{\sqrt{574}}<\frac{11}{10}.
\]
If $x\le1/39$, increase both arguments to $1/39$.
If $x\ge1/39$, first increase $y$ to $1/13-2x$; along that boundary
$\varsigma'(x)-2\varsigma'(1/13-2x)<0$.
The maximum is therefore $2\varsigma(1/39)=1-\sqrt{1367}/39$.
The last comparison in \eqref{S-eq:D41-rational-pair-budget} follows from
$1367\cdot250^2>9243^2$.
The final strict comparison with $13/250$ is exactly
$1367\cdot250^2-9243^2=4451>0$, since $39\cdot237=9243$.
\end{proof}

The same proved rational budget $\beta'=13/250$ is used in all subsequent
pooling and window estimates. It is a sufficient bound, not the optimal
pair cost. The interval $I$ used by the variation checks is a fixed interval
of length greater than $\pi$; it need not contain particular switches of
the eliminated response, by Lemma~\ref{S-D-lem:phase}.

Windows are allowed to have fractional densities. Thus $W$ denotes a
measurable $\omega_W$ with $0\le\omega_W\le1$, $\int_W F:=\int\omega_WF$,
and $|W|:=\int\omega_W$. The expression
$W=((0,x)\setminus H)\cup S$ means
$\omega_W=\mathbf1_{(0,x)}-\omega_H+\omega_S$, with hole and shift
densities supported in $(0,x)$ and $(x,2x)$. Below $\mathbf1_W$ also
denotes this density. The centring and pricing proofs use these density
bounds, not discreteness; Dirac masses cannot be substituted for them.

\begin{lemma}[Positive Peano pieces before verification]\label{S-D-lem:pieces}
For the two balanced responses put
\[
 (T_fF)(w)=F(w)+\int d_f(u)F'(w+u)\,du,
 \qquad B_f(t)=-\int_{-\infty}^t d_f(u)\,du.
\]
Then $B_f\ge0$ has compact support, and the centred pair profile has the
exact representation
\begin{equation}\label{S-eq:D41-measurable-Peano}
 \Theta_{fg}=T_fT_g\Phi_0
 =\Phi_0+\int P(t)K(\cdot+t)\,dt,
 \qquad P=B_f+B_g+d_f*d_g\ge0.
\end{equation}
It is a positive mixture of fractional windows and their reflections.
Every window satisfies
\[
 W=((0,x)\setminus H)\cup S,\quad0<x\le\pi/2,\quad
 \gamma+|\Delta|\sin x\le\sigma,
\]
where
\[
 \gamma=\int_H\sin(x-t)\,dt+\int_S\sin(t-x)\,dt,
 \qquad\Delta=|S|-|H|.
\]
Moreover $c(W)=\int_W\cos t\,dt\ge0$, and
\begin{equation}\label{S-eq:D41-exact-pair-cost}
 \int P(t)\cos t\,dt
 =1-(1-a_f)(1-a_g)\cos(s_f+s_g)<\beta'.
\end{equation}
Consequently, to prove the norm bound it suffices that every such window
satisfy
\begin{equation}\label{S-D-eq:piece}
 \mathcal V_I\left(\frac{c(W)}{\beta'}\Phi_0+B_W\right)\ge0,
 \qquad B_W=\int_WK(\cdot+t)\,dt.
\end{equation}
\end{lemma}
\begin{proof}
The signs of $d_f$ and zero total mass imply $B_f\ge0$ and zero outer
tails. Integration by parts gives $T_fF=F+\int B_fF''$.
Expanding $T_fT_g$ proves the formula for $P$ without differentiating
any response. Since $E*d_f=B_f$ and $(1-E)*d_f=-B_f$,
\[
 P(t)=(Q_f*Q_g)(t)-(-t)_+
     =((1-Q_f)*(1-Q_g))(t)-t_+.
\]
The first identity proves positivity for $t\ge0$, the second for $t\le0$.
The convolutions on each fixed slice are finite.

For the actual mixture define $r_f(x)=d_f(x)$,
$h_f(x)=-d_f(-x)$ on $(0,b_0)$, extended by zero, and
\[
 \omega_{g,x}(t)=
 (1-h_g(x-t))\mathbf1_{(0,x)}(t)
 +r_g(t-x)\mathbf1_{(x,2x)}(t).
\]
Splitting the convolution at $0,t/2,t$ gives, for $t>0$,
\[
 P(t)=\int_0^{b_0}r_f(x)\omega_{g,x}(t)\,dx
      +\int_0^{b_0}r_g(x)\omega_{f,x}(t)\,dx.
\]
Reflection gives the negative side; $K$ and $\Phi_0$ are even and the fixed interval $I$ is symmetric, so the same variational bounds apply. The hole and shift densities of a
piece are the partner's prefixes up to $x$. Since the full densities
$r_g,h_g$ have equal mass, a prefix imbalance $\Delta$ is compensated
outside $(0,x)$, at sine cost at least $|\Delta|\sin x$.
The full sine cost is at most $\sigma$, proving the joint budget.
All integrands here are bounded and compactly supported, so Fubini is valid.

For completeness, the allocation weights are nonnegative. If $x\le\pi/4$,
the whole support of $W$ is in $[0,\pi/2]$. If $x\ge\pi/4$, write
$c(W)=\sin x+\Delta\cos x-E_x$, where $E_x\ge0$ and
$E_x\le2\gamma$; the latter follows from
$|\cos t-\cos x|\le2\sin|t-x|$ on $0\le t\le2x\le\pi$.
Thus $c(W)\ge\sin x-2(\gamma+|\Delta|\sin x)>0$ in this case.

Applying $T_fT_g$ to $e^{-iw}$ and using
\eqref{S-eq:D41-transfer-fourier} yields
\[
 1-\int P(t)e^{-it}\,dt
  =(1-a_f)(1-a_g)e^{i(s_f+s_g)},
\]
which proves the exact cost identity. Hence the weights $c(W)/\beta'$
of all pieces sum to less than one. The remaining weight multiplies
$\Phi_0$, whose variational margin is zero. Superadditivity of
$\mathcal V_I$ therefore proves the claimed reduction, and
Lemma~\ref{S-D-lem:phase} finishes the exclusion of the last response.
This argument already applies to measurable fractional responses; no
cost-preserving sign approximation is being tacitly assumed.
\end{proof}

The joint prefix budget and the positive-mixture representation must be kept
together. They express what two responses can actually generate; the much
larger class of arbitrary positive densities with the same scalar cost is
not interchangeable with it (Remark~\ref{S-D-rem:budget-not-sufficient}).

\subsection{Atoms: the arithmetic core}\label{S-D-ss:D41atoms}
A small piece is assembled from translated copies of $K$. To control it we
first determine a common amount of the baseline profile sufficient for one
translate, and then distribute that amount using the physical budget.
The atomic inequality is the arithmetic input checked on a finite cover;
the subsequent pooling step is analytic. The chosen $\omega=9/100$ is a
verified common price, not a claimed optimum.
\begin{lemma}[atoms]\label{S-D-lem:atoms}
Let $\omega=\frac9{100}$. Then $\mathcal V_I\bigl(\Phi_0+\omega\cos t\,K(\cdot+t)\bigr)\ge0$ for $0\le t\le t_K=1.1$.
\end{lemma}
\noindent An \emph{atom} $K(\cdot+t)$ is a point mass of the Peano kernel at $t$; it costs $\cos t$. The lemma says that an atom carries the currency $\omega$ times its cost: the profile $\Phi_0+\varepsilon K(\cdot+t)$, $\varepsilon=\omega\cos t$, has nonnegative alternating variation margin. This is a total-variation statement, not only pointwise nonnegativity.
\begin{proof}[Verification]
\emph{Outer sign.} Let $M_1\ge\max|K'|$ ($M_1=8.96$) and let $w_{\rm out}=0.8916$ be the first critical point of $K$ with $\Phi_0'(w_{\rm out})\ge\omega M_1$ ($0.8150\ge0.8064$). By (K1$'$), for $|w|\ge w_{\rm out}$ on $I$ and $\varepsilon\le\omega$ the profile $\varphi$ satisfies $\sgn(w)\varphi'(w)\ge|\Phi_0'(w)|-\varepsilon|K'(w+t)|\ge0$: the slope points outwards on those two outer regions. For an anchor
$r$, the right debt is integrated from $r$ up to $w_{\rm out}$ and the
left debt from $-w_{\rm out}$ up to $r$, with an empty integral when its
endpoints are reversed. In particular, an anchor to the left of
$-w_{\rm out}$ can have right debt outside the central interval; no such
interval between the anchor and the central region is discarded.
\emph{Bands.} On each of the $55$ bands $[t_1,t_2]=[\frac j{50},\frac{j+1}{50}]$ of $[0,t_K]$ we use a rational weight
\[
 \varepsilon_j=\min\!\left\{\omega,
 10^{-9}\left\lceil10^9\omega\,\overline c_j\right\rceil\right\},
 \qquad \overline c_j\ge\cos t_1,
\]
where $\overline c_j$ is a directed upper enclosure. Since
$\cos t_1\le1$, this satisfies
$\omega\cos t_1\le\varepsilon_j\le\omega$. Thus the outer-sign bound
applies to the actual tested weight and (V3) covers every smaller weight
$\omega\cos t$ on the band. In particular, $\varepsilon_0=\omega$
exactly, rather than a decimal rounding above it. The anchor moves with the atom: it is the valley $w=-t$ of the atom, where $\varphi=\Phi_0(t)+\varepsilon K(0)\ge\Phi_0(t_1)+\varepsilon K(0)$, or the point $w=z_0-t$ of an end $z_0\in\{t_1,t_2\}$ of the band, where $\varphi\ge\varepsilon K(z_0)$. In the coordinate $v=w+t$ the anchor is fixed, and since $\Phi_0'$ increases on $|w|<\frac\pi2$ by (K1$'$), the debt to the right of the anchor, $\int(-\Phi_0'(v-t)-\varepsilon K'(v))^+dv$, grows with $t$ and the debt to its left, $\int(\Phi_0'(v-t)+\varepsilon K'(v))^+dv$, falls: the ends of the band suffice. The debts are bounded on the natural cells. All $55$ margins are positive (the valley serves $10$ bands, an end of the band $45$); the smallest is $+0.0004$, on $[1.08,1.1]$ with the weight $0.042$, and on $[0,1.06]$ all margins are at least $+0.0019$. The anchor at an end of the band matters on the edge of $K$, where $K$ falls steeply inside a band: an anchor fixed in $w$ would count this fall twice, in the value and in the debt. We stop at $t_K=1.1$, which is all that Lemma~\ref{S-D-lem:pool} needs; the margins fall towards it.
\end{proof}

\begin{proposition}[A limit on a uniform atom price]\label{S-prop:atom-price-ceiling}
If $\mathcal V_I(\Phi_0+\omega\cos t\,K(\cdot+t))\ge0$ for every
$0\le t\le11/10$, then
\[
 \omega<\frac{68067}{605405}<\frac9{80}.
\]
This is a necessary bound for this atom family, not the optimum price
and not an obstruction to the proved price $9/100$.
\end{proposition}
\begin{proof}
Take $t=3/10$ and the alternating measure with coefficients
$+1,-1,+1,-1,+1,-1,+1$ at
\[
 -\frac7{25},\quad\frac7{100},\quad\frac{13}{100},\quad
 \frac14,\quad\frac8{25},\quad\frac{13}{20},\quad\frac{18}{25}.
\]
All points lie in $I$. Write its pairing with the profile as $A+\omega B$.
The exact finite cosine formulas give
\[
 \frac{68066}{10^6}<A<\frac{68067}{10^6},\qquad
 -\frac{605406}{10^6}<B<-\frac{605405}{10^6}.
\]
For reproducibility, these rational enclosures follow by substituting
$C_{80}(x)=\sum_{j=0}^{80}(-1)^jx^{2j}/(2j)!$ for every cosine and using
$|\cos x-C_{80}(x)|\le |x|^{162}/162!$; all arguments have
$|x|\le2091/50$. The coefficients are the rational $b_m$ of
Lemma~\ref{S-D-lem:vset}, so this is a finite rational verification, not a
search over critical points. Nonnegativity of the alternating infimum
would imply $A+\omega B\ge0$, hence
$\omega\le A/(-B)<68067/605405$. At $\omega=9/80$ the displayed
witness is less than $-657/16000000$. The proof concerns this auxiliary
atom inequality only; it does not test the full norm of $V_{D_{41}}$.
\end{proof}

\begin{lemma}[Pooling with the joint fraying budget]\label{S-D-lem:pool}
Put $\omega=9/100$ and $\psi(t)=\cos t/\beta'-1/(\omega\cos t)$.
Every actual piece $W_x$ with $0<x\le11/20$ satisfies
$\int_{W_x}\psi\ge0$ and hence \eqref{S-D-eq:piece}.
More precisely, put
\[
 \psi_0(t)=\frac{250}{13}\cos t-\frac{100}{9}\sec t,
 \qquad \tau=\arccos\sqrt{26/45}.
\]
For $\tau/2<x\le11/20$ one has $\int_{W_x}\psi_0>3x$.
The former interface $x_P=539165/10^6<11/20$ may therefore be retained
without changing the large-window verification.
\end{lemma}
\begin{proof}
By Lemma~\ref{S-D-lem:measurable-pair-budget} the sufficient pair budget
is $\beta'=13/250$. Thus $\psi=\psi_0$ on the support of the piece.
Also $\sigma<1/25$.
The function $\psi_0$ is decreasing and concave on $[0,11/10]$;
its zero is $\tau$. If $2x\le\tau$, it is nonnegative on the entire
support $W_x\subset(0,2x)$.
Otherwise $\psi_0(x)>0>\psi_0(2x)$. Use the one common price
\[
 \lambda=\frac{\psi_0(x)-\psi_0(2x)}{\sin x}.
\]
Concavity of $\psi_0$ and of sine gives, for $0\le u\le x$,
\[
 \psi_0(x-u)-\psi_0(x)\le\lambda\sin u,
 \qquad
 \psi_0(x)-\psi_0(x+u)\le\lambda\sin u.
\]
For the first inequality use the tangent at $x$ and then the secant on
$[x,2x]$; for the second use the chord of the convex difference.
In both cases $u/x\le\sin u/\sin x$.
Thus, with the same $\gamma,\Delta$ as in the piece lemma,
\[
 \int_H\psi_0-\int_S\psi_0
 \le-\psi_0(x)\Delta+\lambda\gamma
 \le\lambda(\gamma+|\Delta|\sin x)<\lambda/25.
\]
The last step uses $0<\psi_0(x)\le\lambda\sin x$.
Writing $\Psi_0(x)=\int_0^x\psi_0$, it suffices to bound
$\Psi_0(x)-\lambda/25$ uniformly, not to check a partition.
For $0<x\le11/20$, Taylor's inequalities give
\[
 \frac{\sin x}{x}>\frac{19}{20},\qquad
 \cos x>\frac{17}{20},\qquad \cos2x>\frac9{20}.
\]
The first follows from the sine polynomial through degree seven at
$11/20$; the other two follow from the cosine polynomial through
 degree six, at $11/20$ and $11/10$. Monotonicity extends these endpoint
bounds to the whole interval. Convexity of $\sec$ gives
\[
 \Psi_0(x)\ge\frac{250}{13}\sin x
 -\frac{50}{9}x(1+\sec x)>\frac{24575}{3978}x.
\]
Also $\cos x-\cos2x\le3x^2/2$, and hence
\[
 \frac\lambda{25}
 =\frac{\cos x-\cos2x}{25\sin x}
    \left(\frac{250}{13}+\frac{100}{9\cos x\cos2x}\right)
 <\frac{345700}{113373}x.
\]
Subtracting yields $\int_{W_x}\psi_0>
(709375/226746)x>3x$.
Finally $2x\le11/10=t_K$, so every atom lies in the proved atom range.
Split the profile exactly as
\[
 \frac{c(W_x)}{\beta'}\Phi_0+B_{W_x}
 =\int_{W_x}\frac{\Phi_0+\omega\cos t K(\cdot+t)}{\omega\cos t}\,dt
       +\left(\int_{W_x}\psi(t)dt\right)\Phi_0.
\]
Concavity, positive homogeneity, the atom lemma and
$\mathcal V_I(\Phi_0)=0$ prove \eqref{S-D-eq:piece}.
\end{proof}
The joint price pays for holes and shifts together, including their
imbalance; bounding these two losses with separate full budgets is
unnecessary. This replaces the five pooling bands and their two auxiliary
guards. The 55 atom bands are unchanged. The number $3x$ is a surplus
of spring allocation, not a claimed strict margin for the final profile.

\subsection{Windows}\label{S-D-ss:D41win}
For $x\ge x_P$ the piece is a long window, and its fraying is handled using the joint sine-cost budget of Lemma~\ref{S-D-lem:pieces} and a further centring step. Move the end of the window by the imbalance, $x'=x+\Delta$, and let $m=\mathbf 1_W-\mathbf 1_{(0,x')}$ be what remains of the fraying.

\begin{lemma}[Centring by two trigonometric moments]\label{S-D-lem:centre}
Put
\[
 \eta_1=\sin x_P-\sigma,\qquad
 \eta_0=\sin x_P-\sigma-\frac{\sigma}{2\sin x_P}.
\]
Then $\eta_1>23/50$, $\eta_0>21/50$, and every piece with $x\ge x_P$
has the following properties, with $d=|\Delta|$.
\begin{enumerate}
\item[(i)] $m\le0$ before $x'$, $m\ge0$ after it, $\int m=0$,
$|m|\le1$, and the new sine cost satisfies
\begin{align}
 \gamma'&=\int|m(t)|\sin|t-x'|\,dt\notag\\
 &\le \gamma(1+d)-\frac{d^2}{3}
 \le \sigma-\eta_1d-(\sin x+1/3)d^2
 \le\sigma-\eta_0d.\label{S-eq:D41-two-moment-cost}
\end{align}
In particular, if $x'<x_P$, then
$\gamma'\le\sigma-\eta_1(x_P-x')$.
For the numerical envelopes below we retain the weaker, already fixed
$s(x')=\sigma-\eta_0(x_P-x')$ on $x'<x_P$.
\item[(ii)] The Peano kernel $Q$ of $m(x'+u)=-Q'(u)$ is nonnegative;
$\int m(x'+u)G(u)\,du=\int QG'$ and $\int Q\cos=\gamma'$.
\item[(iii)] One has
\[
 c(W)\ge\sin x'-(\sin x'+|\cos x'|\tan(v_*/2))\gamma',
\]
where $v_*=\min(x'+2\sigma/\sin x_P,\pi/2+\sigma)$.
\item[(iv)]
$x'\in[x_P-\sigma/\sin x_P,\pi/2+\sigma]\subset[0.4626,1.6101]$.
\end{enumerate}
\end{lemma}
\begin{proof}
The signs and zero mass of $m$ follow from $|W|=x+\Delta=x'$.
The exact rational inequality
$x_P-x_P^3/6>1/2$ gives $\sin x_P>1/2$, while
$\sigma<1/25$. Thus $d\le\sigma/\sin x<2/25<x$, and $0<x'<2x$.
For $0\le y\le2x$ define
\[
 C(y)=\int_0^y(1-\mathbf1_W(t))\sin(y-t)\,dt
       +\int_y^{2x}\mathbf1_W(t)\sin(t-y)\,dt.
\]
Since $2x\le\pi$, this is the sine cost about $y$. Moreover
\[
 C(y)=1-\cos y+\int_W\sin(t-y)\,dt,\qquad C''+C=1.
\]
Consequently $C(x)=\gamma$, $C(x')=\gamma'$, and
\begin{equation}\label{S-eq:D41-cost-rotation}
 \gamma'=\gamma\cos\Delta+(1-\cos\Delta)+C'(x)\sin\Delta.
\end{equation}
The other trigonometric moment satisfies
\[
 C'(x)+\Delta
 =\int_S(1-\cos(t-x))\,dt-\int_H(1-\cos(x-t))\,dt,
 \quad |C'(x)+\Delta|\le\gamma\tan(x/2)\le\gamma.
\]
Both signs of $\Delta$ are therefore covered at once. From
\eqref{S-eq:D41-cost-rotation}, $\sin d\le d$,
$1-\cos d\le d^2/2$ and $\sin d\ge d-d^3/6$, with $d<1$,
\[
 \gamma'-\gamma
 \le(1-\gamma)(1-\cos d)-d\sin d+\gamma\sin d
 \le\gamma d-d^2/3.
\]
Substituting $\gamma\le\sigma-d\sin x$ proves (i).
The rational bounds above also give $\eta_1>23/50$, $\eta_0>21/50$.
For (ii), let $Q(u)=\int_u^\infty m(x'+v)\,dv$
(equivalently $-\int_{-\infty}^u m(x'+v)\,dv$). Its nonnegativity
follows from the signs and zero integral of $m$. Integration by parts,
first with general $G$ and then with $G=\sin$, gives the assertions.
For (iii), use
$c(W)=\sin x'-\int Q(u)\sin(x'+u)\,du$.
The component with $\cos x'$ is
$\int m(x'+u)(1-\cos u)\,du$; on the side where its sign hurts,
$1-\cos u=\sin|u|\tan(|u|/2)$ and $|u|\le v_*$.
Finally $x\pm\sigma/\sin x$ increase on $[x_P,\pi/2]$:
$1-\sigma/\sin^2x_P>21/25$. This gives (iv) and the same reach
bounds as before.
\end{proof}

\begin{lemma}[A common price at the balanced end]\label{S-D-lem:balanced-price}
Let $x_P\le x\le\pi/2$ and let an actual piece satisfy
$\gamma+|\Delta|\sin x\le q\le1/25$. Put $y=|W|=x+\Delta$.
Then
\begin{equation}\label{S-eq:D41-balanced-price}
 |c(W)-\sin y|\le\frac65q.
\end{equation}
This is an additional analytic bound; the existing envelope verification
continues to use Lemma~\ref{S-D-lem:centre}(iii), so no numerical input is
silently changed.
\end{lemma}
\begin{proof}
Expanding about the original end gives
\[
 c(W)-\sin x=\Delta\cos x-E,\qquad
 0\le E\le D(x)\gamma,\quad
 D(x)=\sin x+\cos x\tan(x/2).
\]
For holes the cosine difference is at most $\sin x\sin u$; for
right shifts it is at most $D(x)\sin u$, $0\le u\le x$.
Write $t=\tan(x/2)\in[0,1]$. Then $D(x)=t(3-t^2)/(1+t^2)<6/5$,
because
\[
 5t^3+6t^2-15t+6
 =(t-2/3)^2(5t+38/3)+(10-9t)/27>0.
\]
Taylor's theorem gives
$|\sin(x+\Delta)-\sin x-\Delta\cos x|\le d^2/2$.
Since $d<2/25$ and $\sin x>1/2$,
$d^2/2\le(6/5)d\sin x$; hence
$|c(W)-\sin y|\le D(x)\gamma+d^2/2\le6q/5$.
\end{proof}
The same $6/5$ price at the \emph{unbalanced} end is false on this
larger range. For example, take $x=11/20$, $d=1/100$ and $W=(0,x-d)$.
Then $q=1-\cos d+d\sin x<111/20000<\sigma$, whereas
\[
 |c(W)-\sin x|=\sin x-\sin(x-d)
 >\frac{17}{2000}>\frac65\frac{111}{20000}>\frac65q.
\]
Here the balanced end is $y=x-d$, so its cost error is zero. The balance
must be performed before transferring the common price to the larger range.

\noindent So the piece is the window $[0,x']$ whose end is smoothed by the cheap balanced fraying: with
\[
\nu*\varphi:=\varphi+\int m(x'+u)\,\varphi'(\cdot+u)\,du=\varphi+\int Q(u)\,\varphi''(\cdot+u)\,du,
\]
we have $B_W=(\nu*\Phi_0')(\cdot+x')-\Phi_0'$. The signed change of end is controlled by the exact two-moment identity; after charging the displacement budget it leaves a negative quadratic remainder. The fraying enters through the smoothed kernel $\nu*K$ and the smoothed end $\nu*\Phi_0'$.

\begin{lemma}[frayed windows]\label{S-D-lem:fw}
Every piece with $x\ge x_P$ satisfies \eqref{S-D-eq:piece}.
\end{lemma}
\begin{proof}
\emph{Spring.} Let $X=[\xi_1,\xi_2]$ be a band of the end $x'$, $s_X=s(\xi_2)$ if $\xi_2\le x_P$ and $s_X=\sigma$ otherwise. By Lemma~\ref{S-D-lem:centre}(iii), $c(W)/\beta'\ge\lambda_X:=\bigl(\min_X\sin x'-s_X\max_X(\sin x'+|\cos x'|\tan\frac{v_*}2)\bigr)/\beta'$, and by (V2) the spring may be lowered to $\lambda_X$. The profile is then $\varphi=\lambda_X\Phi_0+(\nu*\Phi_0')(\cdot+x')-\Phi_0'$, with the slope $\varphi'=\lambda_X\Phi_0'-K+(\nu*K)(\cdot+x')$.

\emph{Envelopes.} Let $y$ lie in a rational cell $C$ of a fully covered partition, with interior cuts proposed near zeros of $K'$ and $K''$. The estimates do not assume those cuts are exact zeros. Put $R_*=\pi/2+\sigma$; by the centring lemma the fraying is supported on $[-R_*,R_*]$. For every such fraying $m$ (written as a function of $u=t-x'$) with $|m|\le1$, $m\le0$ for $u<0$, $m\ge0$ for $u>0$, $\int m=0$, $\int|m(u)|\sin|u|\,du\le s$, and for every price $\lambda\ge0$ of the cost and every level $c$ of the balance,
\[
\int m(u)G(y+u)\,du\ \le\ \lambda s+\int_{0<u\le R_*}\bigl(G(y+u)-\lambda\sin u-c\bigr)^++\int_{-R_*\le u<0}\bigl(c-G(y+u)-\lambda\sin|u|\bigr)^+,
\]
since $\int mG=\int_{u>0}m(G-\lambda\sin u-c)+\int_{u<0}|m|(c-G-\lambda\sin|u|)+\lambda\int|m|\sin|u|+c\int m$ (weak duality for the bathtub, a linear program). With $G=\pm K'$ and $G=-K$ this gives step functions $k_{\rm lo}\le\nu*K\le k_{\rm hi}$ and $\nu*\Phi_0'\ge\Phi_0'-\Omega$ on the cells: the caps of the vertex theorem, one level down. The constraint $|m|\le1$ is essential, since $|K''|$ reaches about $205$. The prices are natural, in the currency of the atoms: $\lambda=1/\omega$ for the slope and $\lambda=h_0/\omega$ for the value, where $h_0=\arccos(1-\frac\sigma2)=0.1985$ is the reach of the balanced block of cost $\sigma$; the level $c$ is guided by the mean of $G$ over $[y-h_0,y+h_0]$. In the actual certificate these are proposed prices: $h_0$, $\lambda$ and $c$ are replaced by explicit rational approximations, with $\lambda\ge0$. Weak duality holds for every such choice, so neither exact evaluation of $h_0$ nor optimality of the prices is assumed.

\emph{Outer sign.} Beyond a chosen positive rational point to the right of the anchor at which $\lambda_X\min\Phi_0'\ge\max K-\min k_{\rm lo}$, and to the left of a chosen negative rational point where $\lambda_X\min\Phi_0'\ge\max(-K)^++\max k_{\rm hi}$, the slope has the right sign. So the debts live in a central zone, at most $[-0.4388,0.5392]$, and $[-0.3692,0.3692]$ for $x'\ge z_e$ ($0.3692$ is the first critical point of $K$: up to it $K$ rises from $K(0)$).

\emph{Check.} Choose a rational anchor $r$ in the certified central zone, guided by a numerical minimum of the unfrayed profile $\lambda_X\Phi_0+\Phi_0'(\cdot+\xi_1)-\Phi_0'$. The bound below holds for every such $r$; the search is not used to certify a global minimum. By (V1),
\[
\mathcal V_I(\varphi)\ \ge\ \lambda_X\Phi_0(r)+\min\bigl(\Phi_0'(r+\xi_1),\Phi_0'(r+\xi_2)\bigr)-\Phi_0'(r)-\max_{r+X}\Omega-D^+-D^-:
\]
the value of the unfrayed profile, minus the harm of the fraying to the value, minus the debts $D^\pm$ of the slope, bounded on the cells of the central zone with the envelopes taken over $J+X$.
For the endpoint minimum of $\Phi_0'$, the verifier enforces
$r+X\subset[-\pi/2,3\pi/2]$. By (K1$'$), $K=\Phi_0''$ is
nonnegative on $[-\pi/2,\pi/2]$ and nonpositive on
$[\pi/2,3\pi/2]$, using its half-period sign change. Hence $\Phi_0'$
increases and then decreases on this interval, so its minimum on any
subinterval is attained at an endpoint. The three natural bands are $[0.4626,x_P]$, where the budget grows; the plateau $[x_P,z_e]$; and the edge $[z_e,\frac\pi2+\sigma]$, where $z_e=1.0517$ is the first valley of the edge of $K$ ($K(z_e)=0.302$). We cut each of them into $8$ equal parts. On them $\lambda_X\ge8.4$, and the strictly positive margins for the rational pair budget $13/250$ are recorded in the addressed window-verification log. The displayed decimals are descriptive only; the proof uses the directed rational lower bounds. The thinnest part is the first one of the plateau, $[x_P,0.6032]$: the fraying has its full budget $\sigma$, the spring is still weak, and the part is much longer than those below $x_P$ ($0.064$ against $0.0096$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{S-D-thm:D41}]
By Lemma~\ref{S-D-lem:vset}, the reduction and Theorem~\ref{S-D-thm:vertex}, it remains to show $F(\rho)\ge0$ at the vertex $1$ for $0\le A\le\frac1{13}$. For $A=0$, $F(\rho)=\Phi_0(\rho)\ge0$ by (K1$'$) and $\Phi_0(\pi-z)=2-\Phi_0(z)$. For every $\rho$, the phase-free Lemma~\ref{S-D-lem:phase} and Lemma~\ref{S-D-lem:pieces} reduce it to \eqref{S-D-eq:piece} for every piece. The pieces with $x\le x_P$ satisfy \eqref{S-D-eq:piece} by Lemmas~\ref{S-D-lem:atoms} and~\ref{S-D-lem:pool}, those with $x\ge x_P$ by Lemma~\ref{S-D-lem:fw}, and the pieces on the negative side by the reflection $w\mapsto-w$.
\end{proof}

\begin{remark}[Scope of the finite certificate]\label{S-D-rem:D41}
The theorem concerns this finite multiplier, not every larger cutoff.
An unsuccessful estimate for another set does not prove that its local norm
exceeds one. If $D$ increases through the odd squarefree integers, the
coefficientwise limit of its curvature coefficient is
\[
 \frac{\mu(N)}N\prod_{p\nmid2N}(1+p^{-3})
\]
for squarefree $N$. Thus the unweighted series
$\sum\mu(N)N^{-1}\cos Nt$ is a different comparison model, not this limit.
Coefficientwise convergence alone does not justify convergence of the full
kernel. No such infinite-kernel claim is needed for the finite theorem.
\end{remark}

\begin{remark}[Scope of the finite truncation]\label{S-D-rem:D41set}
A vertex $n$ adds only $\frac{\pi^3}{16}n^{-3}$ to the bound, but it adds to $K'$ a harmonic of amplitude $S_D(n)\approx1$ at the frequency $n$. Truncating by size keeps the frequencies of the kernel small for a given bound: the largest frequency of $V_{D_{41}}$ is $41$, while the Euler truncation $K_{\{3,5,7\}}$ already has the frequency $105$, which adds only $1.7\cdot10^{-6}$ to the bound but a harmonic of amplitude $1$ to $K'$. A product of two primes $n=pq$ has $b_n>0$: a ridge of $K$ at $0$ that gives back stiffness, so a few small ones help (in $D_{41}$, $15,21,33,35,39$ give back $0.199$). The limit is the stiffness: each prime $p$ lowers $K(0)$ by about $1/p$. The next odd squarefree number, $43$, would raise the bound to $2.035143$, but it lowers $K(0)$ to about $0.084$, and in our runs (grid $\frac1{50}$, up to four bisections) the check of Lemma~\ref{S-D-lem:atoms} fails near the notch: at $t\approx0$ for $\omega=\frac1{10}$ and at $t\approx0.2$ for $\omega=\frac8{100}$. This is a failure of these particular prices and subdivisions, not a proof that the $43$-truncation is inadmissible. No impossibility of an analytic proof or of a different verification is asserted.
\end{remark}

\subsection{Exact boundary of the circular regime}
\label{S-sec:circle-boundary}
Every use of the circular estimate is restricted to
$A\le A_3=(2-\sqrt[3]5)/3$. The rational bounds
$29/300<A_3<967/10000$ follow by cubing $2-3A$.
Some certificate bands have upper endpoint $967/10000$; this endpoint is
not the algebraic boundary. The positive concave expression verified on such
a band is used as an estimate for the original functional only on its
intersection with $A\le A_3$. For the five affected vertices
$1,5,7,11,13$, the next noncircular band starts at or below $29/300$ and
extends at least to $967/10000$. The overlap therefore leaves no gap.
The supplied coverage audit records this restriction explicitly.
Rational prices, including $\omega=9/100$, are sufficient witnesses and
are not asserted to be optimal constants.

\paragraph{Exact coverage of the window envelopes.}
The envelope table must cover the integration domain, not merely contain
approximate critical points. If the tested kernel arguments lie in
$[Y_-,Y_+]$ and a balanced defect has reach $R$, we adjoin the exact rational
points $Y_--R,Y_-,Y_+,Y_++R$ to the proposed partition. In particular every
selected target cell $[a,b]\subset[Y_-,Y_+]$ has its full enlarged interval
$[a-R,b+R]$ covered by the integration cells. All queries and signed-cost
estimates are checked against this coverage before a bound is accepted.
The rounded critical points may be arbitrary internal cuts: their being
exact zeros is not a hypothesis of the Cauchy--Schwarz bounds. By contrast,
coverage of the entire support is indispensable. A missing tail cannot be
assigned zero simply because the root search did not return an endpoint.

\paragraph{Checking witnesses without repeating their search.}
The verification data also record, for every from-zero regime and every
band, its rational endpoints, shares, harmonic branches, admissible
$\tau$, tangent anchor, and nonnegative multiplier $\mu$.
A separate rational reader recomputes the inequalities and verifies
coverage, including the overlap at the algebraic circle threshold.
It does not optimize prices or locate transition points. The search
program remains available for provenance, but is not needed to verify
these fixed witnesses. Four historical auxiliary checks in the printed
S2 count are kept separate from the $560$ regime and reduction checks;
none replaces the analytic lemmas proved in the text.

\paragraph{Reproducible verification.}
The source-mode verifier has one entry point, \texttt{replay\_all.py}.
It retains the supplied rational reaches and shares without regenerating
them; its auxiliary search may reconstruct cap parameters and dual prices.
Their exact recorded values can alternatively be checked by the separate
rational reader just described. The source-mode route
checks the 564 general inequalities and the 85 residual first-vertex
inequalities, and sets the proved pair budget to $13/250$ explicitly.
The residual block consists of one normalization, three kernel/outer-sign
checks, 55 atom bands and 26 centred-window checks. The exact circular
boundary is audited separately as described above. The certificate includes the environment selected by this entry point:
\texttt{K3SET=R239A}, \texttt{K3\_V1\_SPLIT=4},
\texttt{K3\_BAND\_SPLIT=2}, \texttt{K3\_KAPPA=9/100},
\texttt{K3\_GRID=1/50}, \texttt{K3\_BISECT=4},
\texttt{K3\_TK\_MAX=11/10}, and \texttt{K3\_FW\_SPLIT=8}.
The receipt records these settings and the source hashes. Running a
historical module with its default environment is not the declared
D41 certificate. The original checking
sources are preserved. The window module is supplied with the explicit
endpoint-coverage patch and guards just described; its 26 conditions were
rechecked with that patch. NumPy selects candidate internal rational
partition points, whereas complete support coverage is enforced exactly
and the inequalities are validated by directed rational enclosures. This computational evidence
is used only after the measurable-response and harmonic reductions have
been proved.

The proved norm yields explicit finite Bell tensors, not only a limiting
lower bound. Appendix~\ref{S-app:finite-realization} gives the exact algebraic
130-setting example and distinguishes its finite-grid loss from the bound on
$\kappa_3$. The construction depends on the norm proof just completed.

\section{The remaining infinite-face problem}\label{S-sec:remaining}
For $n=3$, the finite witness does not reach the arithmetic upper bound.
By the vertex inversion, a functional attaining that bound must have
$Y(k)=\chi(k)y(k)=\mu(k)$ on every odd squarefree index. Its remaining
coordinates may change admissibility without changing the objective.
Admissibility of this entire face remains open. The $D_{41}$ witness has
zero vertex values at squarefree indices above $41$ and is not on this face.

The companion arithmetic study \cite{S-RH2026} proves necessary zero-free
regions for specified correction classes under the full-face and local-norm
hypotheses. It does not exclude all multiplicative corrections. In
particular the Liouville assignment is still an open admissibility problem;
its admissibility would imply both the proposed value of $\kappa_3$ and RH.
A vanishing Abel limit of a vertex Dirichlet series is not, without further
hypotheses, an assertion about an ordinary derivative of a boundary profile.
These arithmetic results are not premises of the finite norm theorem or of
the proof for $n\ge4$.

\appendix
\renewcommand{\theHsection}{supp.app.\Alph{section}}
\section{Exact finite-setting realization}\label{S-app:finite-realization}
The main norm proofs act on measurable responses. This appendix supplies the
precise finite experiment associated with such a functional and quantifies
its loss on an equally spaced grid. Throughout, the normalization is the one
in Section~\ref{S-sec:constructive-dual}. The cell construction preserves the
local bound because every sign array extends to a genuine step response;
only the quantum target acquires a mesh factor and possible aliases.

\paragraph{Relation to polygon shrinking.}
A related but different comparison is the regular-polygon shrinking
inequality of Designolle, V\'ertesi and Pokutta
\cite[Sec.~IX.B, Eq.~(36)]{S-DVP}. In their notation,
$v_{XY}^{\mathrm{GHZ}_n}\ge\cos(\pi/(2m))^n
v_m^{\mathrm{GHZ}_n}$: a local model on a fixed polygon gives a
local model for all planar settings after shrinking. The existence of a
finite-to-continuous regular-polygon approximation is therefore not a new
claim here. The statements below instead start with a Fourier functional
and construct cell-integrated finite tensors with no error in their local
norm. Their $\operatorname{sinc}$ factor with an optimized grid origin,
and the separate alias bound with prescribed origins, concern distinct
optimization classes. They must not be compared as though those classes
were identical. We make no priority claim for the general approximation
principle. Rotating one party's regular polygon is also already discussed
in \cite[Sec.~VIII]{S-DVP}; choosing a shifted polygon is not itself a novelty
claim here.

The extraction of residue classes by a uniform grid is the classical Fourier
aliasing identity; see \cite[Secs.~2 and~12, Eqs.~(2.17) and~(12.6)]{S-TrefethenWeideman2014}.
Here the target frequency is one, so the two surviving classes are
$qL+1$ and $qL-1$. The statements below combine that identity with exact
cell integration and a contraction of the Bell local norm. They use absolute
summability, not analyticity or an exponential quadrature-error theorem.
Their particular uniform bounds must be distinguished from the classical
aliasing and shift-averaging operations used to derive them.

Uniform shift averaging also belongs to the classical theory of lattice
quadrature; see Cranley and Patterson~\cite{S-CranleyPatterson1976} and the
shifted Fourier identity in \cite[Eq.~(1)]{S-Kabaila2014}.
Here averaging is used deterministically to select one grid origin after
cell integration. The norm-preserving Bell tensor construction and its
stated target-value estimates are the claims being proved; neither shift
averaging itself nor a general randomization principle is claimed as new.

\subsection{Cells, aliases and a finite choice of origin}
\begin{lemma}[Cell integration, without a local-norm error]
\label{S-lem:cell-transfer}
Suppose $a_m=0$ for $m>M$ and $L>M+1$. Let
$\theta_r=2\pi(r+1/2)/L$, $0\le r<L$, and let $I_r$ be the cell of length
$2\pi/L$ centred at $\theta_r$. The real tensor
\[
 A_{r_1\ldots r_n}=\int_{I_{r_1}\times\cdots\times I_{r_n}}
 (\pi/2)^n\sum_{m\le M,\ m\ {\rm odd}}a_m
       \cos\bigl(m(t_1+\cdots+t_n)\bigr)\,dm^{\otimes n}
\]
has sign norm at most $\operatorname{Lo}_n(a)$ and satisfies
\[
 \sum_{r_1,\ldots,r_n}A_{r_1\ldots r_n}
       \cos(\theta_{r_1}+\cdots+\theta_{r_n})
 =Q_n(a)\left(\frac{\sin(\pi/L)}{\pi/L}\right)^n.
\]
\end{lemma}
\begin{proof}
Any signs on the cells define bounded step responses. Their tensor value is
exactly the continuous pairing; projection onto the odd part preserves every
coefficient used here and does not increase the bound on the responses. This
proves the norm assertion, with no quadrature error. Moreover
\[
 \int_{I_r}e^{-imt}\,dm(t)=L^{-1}e^{-im\theta_r}
                  \frac{\sin(m\pi/L)}{m\pi/L}.
\]
In the pairing with $e^{i\sum_j\theta_{r_j}}$, discrete orthogonality eliminates
all frequencies except $m=1$: $m+1<L$ and $|m-1|<L$. The surviving factor is
$\gamma_na_1\operatorname{sinc}(\pi/L)^n$, which is real. Here and below
$\operatorname{sinc}x=\sin x/x$.
\end{proof}

\begin{lemma}[Direct cell transfer and its exact aliases]
\label{S-lem:direct-alias}
Let $a$ be any bounded real odd-frequency multiplier, $n\ge2$, and let
$L\ge4$ be even. Set $\theta_r=2\pi(r+1/2)/L$. Shift the first party's
cells and settings by $\alpha$, leaving the other parties fixed, and put
$S_{\boldsymbol r}=\sum_j\theta_{r_j}$. The tensor
\[
 A^{\alpha}_{\boldsymbol r}=\frac{(\pi/2)^n}{L^n}
 \sum_{m>0,\ m\ {\rm odd}}a_m\operatorname{sinc}(m\pi/L)^n
                    \cos\bigl(m(S_{\boldsymbol r}+\alpha)\bigr)
\]
is well defined by an absolutely convergent series, and
$\|A^{\alpha}\|_{\pm1}\le\operatorname{Lo}_n(a)$. Its cosine value is
\begin{align}
 J_L(a,\alpha)
 &=\gamma_n\operatorname{sinc}(\pi/L)^n
 \left[a_1+\sum_{q\ge1}\left\{
 \frac{a_{qL+1}}{(qL+1)^n}
 +(-1)^n\frac{a_{qL-1}}{(qL-1)^n}\right\}\cos(qL\alpha)\right].
 \label{S-eq:direct-alias}
\end{align}
In particular,
\begin{equation}\label{S-eq:offset-average}
 \frac L{2\pi}\int_0^{2\pi/L}J_L(a,\alpha)\,d\alpha
       =Q_n(a)\operatorname{sinc}(\pi/L)^n.
\end{equation}
No integrable kernel or finite Fourier support is assumed.
\end{lemma}
\begin{proof}
Let $E_L^\alpha$ extend values on the shifted cells to step responses.
It is a contraction for the supremum norm. Its adjoint averages over the
cells. Odd projection is also a contraction and preserves all frequencies
in $V_a$. Consequently $A^\alpha$ is exactly the pullback of $V_a$ under
these cell embeddings, and its sign norm cannot increase. Cell indicators
have Fourier coefficients
$L^{-1}e^{-im(\theta_r+\alpha)}\operatorname{sinc}(m\pi/L)$.
Thus the entry formula is valid and absolutely convergent, even without
an integrable kernel.

For an independent computation of the target pairing, extend the complex
settings to $g_L^\alpha(t)=e^{i(\theta_r+\alpha)}$ on their cells. Direct
cell integration gives, for every integer $m$,
\[
 \widehat g_L^\alpha(m)=
 \begin{cases}
 \operatorname{sinc}(\pi/L)\,e^{i(1-m)\alpha}/m,&m\equiv1\pmod L,\\
 0,&m\not\equiv1\pmod L.
 \end{cases}
\]
Here $m=0$ is in the second case. The complex extension of the real form
$V_a$ pairs the positive and negative frequencies with weight $1/2$.
The surviving positive indices are $qL+1$, and the negative indices are
$-(qL-1)$; the latter give the factor $(-1)^n$. Taking the real part
proves \eqref{S-eq:direct-alias}. Its absolute uniform convergence permits
averaging, which proves \eqref{S-eq:offset-average}.
\end{proof}

\begin{corollary}[A finite list of grid origins]\label{S-cor:finite-origins}
Under Lemma~\ref{S-lem:direct-alias}, let $R\ge1$ and
$\alpha_j=2\pi j/(LR)$, $0\le j<R$. Then
\begin{align*}
 \frac1R\sum_{j=0}^{R-1}J_L(a,\alpha_j)
 =\gamma_n\operatorname{sinc}(\pi/L)^n
 \left[a_1+\sum_{q\ge1}
 \left(\frac{a_{qRL+1}}{(qRL+1)^n}
       +(-1)^n\frac{a_{qRL-1}}{(qRL-1)^n}\right)\right].
\end{align*}
In particular, one of these $R$ origins has value at least
\[
 \operatorname{sinc}(\pi/L)^n
 \bigl[Q_n(a)-\gamma_n\|a\|_\infty E_{n,RL}\bigr],\qquad
 E_{n,H}=\sum_{q\ge1}\bigl((qH-1)^{-n}+(qH+1)^{-n}\bigr).
\]
If $a_m=0$ for $m>M$ and $RL>M+1$, the average has no alias term.
\end{corollary}
\begin{proof}
Finite averaging of $\cos(2\pi qj/R)$ keeps exactly the multiples of $R$.
Absolute convergence justifies the interchange. The remainder is bounded
term by term, and a maximum is at least its average. This reduces the
choice of origin to a finite list; for an arbitrary bounded multiplier,
the tensor entries may still be infinite convergent series.
\end{proof}

\subsection{Folding the grid and controlling a fixed origin}
The norm-preserving reduction comes first because it is independent of all
optimization statements. The optional positive filter then gives one of two
bounds for a prescribed grid; it is not a premise of constructive duality.

\begin{lemma}[Norm-preserving antipodal folding]\label{S-lem:antipodal-fold}
Let $A$ be a real tensor with $2N$ settings at each party and suppose
$A_{\ldots,r+N,\ldots}=-A_{\ldots,r,\ldots}$ in every index.
Then $\widetilde A=2^nA|_{\{0,\ldots,N-1\}^n}$ has the same sign norm.
If each pair of settings is separated by $\pi$, the two tensors also have
the same cosine value, including when a party's grid is translated.
\end{lemma}
\begin{proof}
Group the signs of each antipodal pair into
$u_{j,r}=(x_{j,r}-x_{j,r+N})/2\in[-1,1]$.
The full tensor value is the reduced tensor evaluated at these $u_{j,r}$,
so it cannot exceed the reduced sign norm. Conversely, any reduced sign
strategy extends with opposite signs on the antipodal settings, proving
equality of the norms. The cosine changes sign under the same antipodal
shift; grouping the target pairing gives its equality as well.
This argument uses neither duality nor a quantitative grid bound.
\end{proof}

The following optional filter is the classical Carath\'eodory--Fej\'er
extremal polynomial, in probability-kernel normalization
\cite[Theorem~1.4]{S-KreneditsRevesz2015}. It is useful for a fixed-origin
bound, but is not needed for the duality proof below.
\begin{lemma}[A classical positive filter]
\label{S-lem:sine-filter}
For $M\ge1$ set $\vartheta=\pi/(M+2)$,
\[
 u_j=\sqrt{\frac2{M+2}}\sin((j+1)\vartheta)\quad(0\le j\le M),
 \qquad \rho_M(t)=\left|\sum_{j=0}^{M}u_je^{ijt}\right|^2.
\]
Then $\rho_M\ge0$, $\int\rho_M\,dm=1$, its degree is $M$, and
$\widehat\rho_M(1)=\cos\vartheta$. Thus $a^{(M)}_m=
\widehat\rho_M(m)a_m$ satisfies
\[
 \operatorname{Lo}_n(a^{(M)})\le\operatorname{Lo}_n(a),\qquad
 Q_n(a^{(M)})=\cos\!\frac\pi{M+2}\,Q_n(a).
\]
\end{lemma}
\begin{proof}
The elementary sine sum gives $\sum_{j=0}^{M}u_j^2=1$.
The recurrence $u_{j-1}+u_{j+1}=2\cos\vartheta\,u_j$, with
$u_{-1}=u_{M+1}=0$, yields
$\sum_{j=0}^{M-1}u_ju_{j+1}=\cos\vartheta$.
Convolution of the last response with $\rho_M$ is an average of translates,
remains real and antiperiodic, and has modulus at most one. Its pairing is
exactly $V_{a^{(M)}}$, proving the contraction. The first coefficient gives
the second assertion. The number $\cos\vartheta$ is also the largest value
of $\sum_{j=0}^{M-1}v_jv_{j+1}$ for a real unit vector $v$: diagonalise the
path matrix with off-diagonal entries $1/2$ using the sine vectors. This
optimality concerns this filter construction, not the original Bell constant.
\end{proof}

\begin{proposition}[Prescribed origins: two quantitative bounds]
\label{S-prop:fixed-grid-alias}
Let $\kappa_{n,L}^{\rm grid}$ be the cosine optimum at the fixed common
midpoints $\theta_r=2\pi(r+1/2)/L$, $L\ge4$ even, and set
\[
 E_{n,L}=\sum_{q\ge1}\bigl((qL-1)^{-n}+(qL+1)^{-n}\bigr).
\]
Then
\begin{align*}
 \kappa_{n,L}^{\rm grid}
 &\ge\operatorname{sinc}(\pi/L)^n
             \bigl(\kappa_n-\mathcal K_n E_{n,L}\bigr),\\
 \kappa_{n,L}^{\rm grid}
 &\ge\cos(\pi/L)\operatorname{sinc}(\pi/L)^n\kappa_n,
 \qquad \kappa_{n,L}^{\rm grid}\le\kappa_n.
\end{align*}
In particular,
\[
 0\le\kappa_n-\kappa_{n,L}^{\rm grid}
 \le \frac{n\pi^2}{6L^2}\kappa_n+
       \mathcal K_n\zeta(n)\bigl((L-1)^{-n}+(L+1)^{-n}\bigr).
\]
The filtered bound $(n+3)\pi^2\kappa_n/(6L^2)$ remains valid as well;
one may take the smaller estimate. For $n\ge3$ the alias term is
$O_n(L^{-n})$, so the direct bound improves the leading quadratic
coefficient without changing the prescribed grid.
\end{proposition}
\begin{proof}
Vertex inversion, proved in Section~\ref{S-sec:vertex-duality}, gives
$|a_m|\le Z_n\operatorname{Lo}_n(a)$ and does not use a finite-setting
approximation. Apply \eqref{S-eq:direct-alias} at $\alpha=0$ and take the
supremum over admissible $a$. Since $\gamma_nZ_n=\mathcal K_n$, this
proves the first bound. For the second, the optional positive filter of
Lemma~\ref{S-lem:sine-filter} with $M=L-2$ removes every alias; then apply
Lemma~\ref{S-lem:cell-transfer}. For the tail estimate observe that
$(L-u)^{-n}+(L+u)^{-n}$ increases with $u\in[0,1]$.
Apply this with $u=1/q$, then sum with weight $q^{-n}$.
This proves the displayed bound on $E_{n,L}$; the sinc estimate completes
it. The two alias classes must be bounded together in this argument.
\end{proof}

\begin{corollary}[Removing antipodal duplicates]
\label{S-cor:antipodal-grid}
For $L=2N$, the cell tensor of Lemma~\ref{S-lem:cell-transfer} uses only
odd harmonics and obeys $A_{\ldots,r+N,\ldots}=-A_{\ldots,r,\ldots}$.
The reduced tensor $\widetilde A=2^n A|_{\{0,\ldots,N-1\}^n}$ therefore
has the same sign norm and the same cosine value, using only $N$ settings
per party. In particular, for the half-circle midpoint grid,
\[
 \cos\!\frac\pi{2N}\,\operatorname{sinc}\!\left(\frac\pi{2N}\right)^n
 \kappa_n\le\kappa_{n,N}^{\rm half}\le\kappa_n,\qquad N\ge2.
\]
The relative loss is at most $(n+3)\pi^2/(24N^2)$.
\end{corollary}
\begin{proof}
Every cell tensor here has the required antisymmetry because its harmonics
are odd. Apply Lemma~\ref{S-lem:antipodal-fold}, then
Proposition~\ref{S-prop:fixed-grid-alias} with $L=2N$.
The relative loss follows from
$1-\cos x\le x^2/2$, $1-\operatorname{sinc}x\le x^2/6$, and
$1-b^n\le n(1-b)$ for $b\in[0,1]$.
\end{proof}

\begin{remark}[Finite support does not need the filter]
For a multiplier of degree $M$ with $\operatorname{Lo}_n(a)\le1$,
Lemma~\ref{S-lem:cell-transfer} alone gives the stronger finite-setting value
$Q_n(a)\operatorname{sinc}(\pi/L)^n$ for $L>M+1$.
In particular the $D_{41}$ norm theorem gives an explicit real
finite tensor for every even $L\ge44$, with value
$\underline\kappa_3(D_{41})\operatorname{sinc}(\pi/L)^3$.
This construction uses the norm theorem; it does not replace its proof. For example $L=260$ gives
$\underline\kappa_3(D_{41})\operatorname{sinc}(\pi/260)^3
=2.03497088992741\ldots$, strictly above the old endpoint
$2.03496815354849\ldots$. For an entirely rational comparison, cancel
$\pi^3/16$ and bound the sinc factor below by
$[1-22^2/(6\cdot7^2\cdot260^2)]^3$. This is an explicit construction,
not a claim that 260 is the smallest sufficient grid.
\end{remark}

\subsection{An explicit algebraic witness with 130 settings}
\label{S-sec:finite130}
The transfer above gives more than a limiting finite-scenario assertion.
Let $L=260$, $N=130$, and $\theta_r=\pi(r+1/2)/N$ for $0\le r<N$.
For $a_m=c_m=\mu(m)\chi(m)S_{D_{41}}(m)$, define the real tensor
\[
 \widetilde A_{rst}=
 \sum_{m\in D_{41}}a_m\frac{\sin^3(m\pi/260)}{m^3}
 \cos\!\left(\frac{m\pi(2(r+s+t)+3)}{260}\right).
\]
Its entries are explicitly given real algebraic numbers. This is precisely
the antipodally reduced cell tensor, since the factors of $\pi$ cancel in
$(\pi/2)^3L^{-3}\operatorname{sinc}(m\pi/L)^3$.
The $D_{41}$ norm theorem and Corollary~\ref{S-cor:antipodal-grid} give
$\|\widetilde A\|_{\pm1}\le1$ and the cosine value
\[
 \frac{260^3}{16}\sin^3\!\frac\pi{260}
       \sum_{m\in D_{41}}m^{-3}
 =\underline\kappa_3(D_{41})\operatorname{sinc}(\pi/260)^3
 =2.0349708899\ldots .
\]
This exceeds the previous arithmetic lower endpoint
$2.0349681535\ldots$. The comparison is rigorous without a floating-point
norm test: put $S_{41}=\sum_{m\in D_{41}}m^{-3}$ and let $S_{\rm old}$
be the previous rational sum. The exact rational inequality
\[
 S_{41}\left(1-\frac{22^2}{6\cdot7^2\cdot260^2}\right)^3>S_{\rm old}
\]
combined with $\pi<22/7$ and $\operatorname{sinc}x\ge1-x^2/6$ proves it.
This is an explicit finite-setting consequence of the $D_{41}$
norm, not a better value of that norm, a minimal-setting assertion, or a
world-record priority claim. The tensor is stored by its 18 rational
multipliers and cyclic formula; decimal entries are only diagnostic.

\section{Auxiliary variation identities and a false relaxation}
\label{S-app:variation-controls}
The norm proof in Section~\ref{S-D-sec:D41} uses the superadditivity of
$\mathcal V_I$ and retains the exact geometry of physical pieces.
The following results explain both choices: pooling can gain additional
cancellation, but dropping the geometric constraints can make the bound false.
Neither result is used as a replacement for the atom or window verification.

\begin{lemma}[The exact gain from pooling variations]\label{S-lem:pool-cancellation}
Let $\nu$ be a finite positive measure and $\varphi_t\in AC(I)$, with
$\int(|\varphi_t(a)|+|\varphi_t(b)|+\|\varphi_t'\|_1)\,d\nu(t)<\infty$.
Write $\varphi=\int\varphi_t\,d\nu(t)$ and
$P(w)=\int(\varphi_t'(w))_+\,d\nu(t)$,
$N(w)=\int(\varphi_t'(w))_-\,d\nu(t)$. Then
\begin{equation}\label{S-eq:pool-cancellation}
 \mathcal V_I(\varphi)=\int\mathcal V_I(\varphi_t)\,d\nu(t)
                    +\int_I\min\{P(w),N(w)\}\,dw.
\end{equation}
\end{lemma}
\begin{proof}
Endpoint values are linear, $\varphi'=P-N$, and the integrated sum of
individual variations is $\int_I(P+N)$. Substitute in
\eqref{S-eq:alternating-TV} and use $(P+N-|P-N|)/2=\min(P,N)$.
The integrability assumption justifies all interchanges.
\end{proof}
Thus the superadditive estimate (V2) discards an explicit nonnegative
cancellation term. Nonnegativity of each atom is sufficient but not
necessary for nonnegativity of a pooled profile. For example, on $[-1,1]$
the two profiles $w^2\pm2aw$, $0<a<1$, each have alternating minimum
$-a^2$, whereas their equally weighted average $w^2$ has alternating
minimum zero. Formula~\eqref{S-eq:pool-cancellation} supplies exactly $a^2$.
This observation does not replace the atom or window estimates for $D_{41}$;
a lower bound for their actual cancellation term must still be proved.

\begin{remark}[The pair constraints cannot be replaced by a scalar budget]
\label{S-D-rem:budget-not-sufficient}
Positivity of a density and its cosine budget do not by themselves imply
nonnegativity of the pair profile, even if the density is at most one.
Indeed take $P=\mathbf1_{[4/3,3/2]}$ and put
\[
 \Psi(w)=\Phi_0(w)+\Phi_0'(w+3/2)-\Phi_0'(w+4/3).
\]
For the exact rational coefficients $b_m$ above,
\[
 \frac{2555}{100000}<\int P(t)\cos t\,dt
 <\frac{2556}{100000}<\frac1{20}<\frac{77}{1521}<\beta',
 \qquad
 -\frac{437}{10000}<\Psi(9/20)<-\frac{436}{10000}.
\]
Hence $\mathcal W(\Psi)\le\Psi(9/20)<0$.
These strict finite inequalities follow from the Taylor polynomials of
$\sin$ through degree $321$ and $\cos$ through degree $320$, each with
the global remainder $|x|^{d+1}/(d+1)!$; no root search is used.
The accompanying exact-arithmetic calculation retains all eighteen
rational coefficients and these remainders.
This is not a physical counterexample. If this interval were a piece
$W_x$ in Lemma~\ref{S-D-lem:pieces}, its support would force $x\ge3/4$.
For $x\le4/3$, all of $(0,x)$ is a hole, giving
$\gamma\ge1-\cos x\ge1-\cos(3/4)>1/4$.
For $x\ge4/3$, the holes include $(0,4/3)$, giving
$\gamma\ge\cos(x-4/3)-\cos x\ge1-\cos(4/3)>1/4$.
Both contradict $\gamma+|\Delta|\sin x\le\sigma<1/25$.
The geometry and balance of actual pieces, not merely their scalar
budget, must therefore be retained in any replacement of the window proof.
\end{remark}

\section{The linear harmonic cap used at zero cost}
\label{S-app:linear-cap-proof}
The endpoint verification in Theorem~\ref{S-D-thm:vertex} uses a cap that
is exact at zero defect. A scalar bound on $\kappa_*$ alone is not that
cap: the distribution comparison below supplies the intervening argument.
This is the linear-barrier proof used in the accompanying analytic notes,
with its inverse branches and sign change made explicit.

\begin{lemma}[The two-end linear barrier]\label{S-lem:two-end-barrier}
Put $r=7\pi/6$, $\varepsilon=1/r$, and
\[
 S(\phi)=\int_0^\infty(-\sin(w+\phi)-\varepsilon w)_+\,dw.
\]
Then $S(\phi)+S(-\phi)\le1-\cos\phi$ for every real $\phi$.
\end{lemma}
\begin{proof}
Periodicity and reflection reduce the assertion to $0\le\phi\le\pi$.
Let $\delta=\pi-\phi$, $g(y)=y-r\sin y$ on $[0,\pi]$, and
\[
 N(v)=|\{y\in(0,\pi):|g(y)|<v\}|.
\]
The function $H(z)=z+r\sin z$ is positive for $z>0$ and exceeds $\pi$
for $z\ge2\pi$. Indeed, on $(0,\pi)$ and $[2\pi,3\pi]$ this follows
from the sign of the sine; on $[\pi,r]$ use $\sin z\ge-1/2$,
on $[r,\infty)$ use $H(z)\ge z-r$, and on $[3\pi,\infty)$ use
$3\pi-r>\pi$. Oddness handles the negative half-line.
Changing variables $z=w\pm\phi$ therefore gives
\[
 \frac{S(\phi)+S(-\phi)}{\varepsilon}
 =\int_0^\pi(-\delta-g(y))_+\,dy
  +\int_\delta^\pi(\delta-g(y))_+\,dy.
\]
To make the boundary cancellation explicit, set
$\mathcal S(\delta)=(S(\pi-\delta)+S(\delta-\pi))/\varepsilon$.
Differentiation of these two integrals almost everywhere gives
\[
 \mathcal S'(\delta)=N(\delta)-\delta-r\sin\delta.
\]
The last term cancels the derivative of $(1+\cos\delta)/\varepsilon$.
Since $S(0)=0$, integration from $\delta=\pi$ proves
\begin{equation}\label{S-eq:linear-cap-distribution}
 1-\cos\phi-S(\phi)-S(-\phi)
 =\varepsilon\int_\delta^\pi(N(v)-v)\,dv.
\end{equation}
The two positive-part integrals are absolutely continuous in $\delta$.
Thus the almost-everywhere derivative calculation is sufficient, including
at the turning value of the inverse branches; no bounded derivative of
an inverse at that turning point is assumed.

Write $y_0=\arccos(1/r)$ and $m=-g(y_0)$; then $0<m<\pi$.
On $(y_0,\pi)$ let $G$ be the increasing inverse of $g$.
For $0<v<m$ let $p(v)\in(0,y_0)$ solve $g(p(v))=-v$.
Then
\[
 N(v)=p(v)+G(v)-G(-v),\qquad N(0)=0.
\]
On the increasing branch put $\kappa(y)=g''(y)/g'(y)^3$.
A direct calculation gives
\[
 \kappa'(y)=
 \frac{r\cos y+2r^2\cos^2y-3r^2}{(1-r\cos y)^4}<0.
\]
For $\cos y\in[-1,1/r]$ the numerator, a convex quadratic, is
negative at both endpoints. Consequently
\[
 N''(v)=-\frac{g''(p(v))}{g'(p(v))^3}
          +\kappa(G(-v))-\kappa(G(v))>0.
\]
Thus $N(v)/v$ increases on $(0,m)$. For $m\le v<\pi$,
$N(v)=G(v)>v$, since $g(y)<y$ in the interior. Therefore $N(v)-v$
has at most one sign change, from negative to positive.

It remains to check its total integral. Let $y_*\in(y_0,\pi)$ be
the nonzero root of $g$. Layer integration and an elementary integration
of $g$ give
\[
 \int_0^\pi(N(v)-v)\,dv
 =\frac{\pi^2}{2}-\int_0^\pi|g(y)|\,dy
 =y_*^2+2r\cos y_*\ge0.
\]
The last inequality follows from
$(-2\cos y_*)_+/y_*^2\le\kappa_*<\varepsilon$,
proved in \eqref{S-eq:window-scalar-price}.
Every terminal integral $\int_\delta^\pi(N-v)$ is therefore
nonnegative: before the sign change one removes only a nonpositive
initial part, and afterwards the integrand is nonnegative.
Equation~\eqref{S-eq:linear-cap-distribution} proves the lemma.
\end{proof}

\begin{corollary}[The harmonic cap W]\label{S-cor:linear-cap-W}
For every odd $N\ge3$ and an aligned response of defect cost $y$,
\[
 |z_N(g)|\le\frac1N+\frac{y}{\sin(7\pi/(6N))}.
\]
\end{corollary}
\begin{proof}
Use the density $0\le\widetilde h\le1$ from
\eqref{S-eq:D41-defect-measure}. The modulus is the supremum over a phase:
\[
 |z_N(g)|-\frac1N
 =\max_\phi\left[-\frac{1-\cos\phi}{N}
                  +\int_0^\pi\widetilde h(v)(-\sin(Nv+\phi))\,dv\right].
\]
The sign convention for $\phi$ is immaterial to the supremum.
Set $t_0=7\pi/(6N)<\pi/2$ and $\lambda=1/\sin t_0$.
Subtract $\lambda\int\widetilde h\sin v=\lambda y$ and bound the
remaining density by one on the positive part. In the middle interval
$[t_0,\pi-t_0]$ that positive part vanishes. On either end use
$\lambda\sin v\ge v/t_0$ after reflection, and put $w=Nv$.
Because $N$ is odd, the two end contributions are bounded by
$[S(\phi)+S(-\phi)]/N$. The barrier lemma cancels the phase penalty,
leaving precisely $\lambda y$.
\end{proof}

\begin{lemma}[The averaged oscillatory remainder]\label{S-lem:oscillatory-cap-remainder}
For $\varepsilon>0$, let $S_\varepsilon$ be the integral in
Lemma~\ref{S-lem:two-end-barrier} with that value of $\varepsilon$.
Then
\[
 S_\varepsilon(\phi)+S_\varepsilon(-\phi)
 =\frac1{4\varepsilon}-\cos\phi+R_\varepsilon(\phi),
 \qquad |R_\varepsilon(\phi)|\le\frac{2\pi\varepsilon}{3}.
\]
If $\phi_j=\phi_0+2\pi j/M$, $M\ge2$, the same remainder averaged
over this orbit has modulus at most $2\pi\varepsilon/(3M^2)$.
\end{lemma}
\begin{proof}
For $0<c<1$ put $\alpha=\arccos c$. The periodic indicator of
$\{-\sin\theta>c\}$ has mean $p_c=\alpha/\pi$ and a zero-mean
primitive
\[
 U_c(\theta)=\sum_{m\ge1}A_m(c)\sin(m(\theta-3\pi/2)),
 \qquad A_m(c)=\frac{2\sin(m\alpha)}{\pi m^2}.
\]
This series is absolutely uniformly convergent. Layer integration gives
\[
 S_\varepsilon(\phi)=\frac1{8\varepsilon}
 +\int_0^1U_c(c/\varepsilon+\phi)\,dc
 -\int_0^1U_c(\phi)\,dc.
\]
Here $\int_0^1c\arccos(c)\,dc/\pi=1/8$.
In the sum of the two lower-end terms the even harmonics vanish, and
$\int_0^1\sin(m\arccos c)\,dc=0$ for odd $m>1$.
The $m=1$ term gives precisely $\cos\phi$.
The upper-end remainder is therefore
\[
 R_\varepsilon(\phi)=2\sum_{m\ge1}\cos(m\phi)
 \int_0^1 A_m(c)\sin(mc/\varepsilon-3m\pi/2)\,dc.
\]
Integration by parts has zero boundary terms: $A_m(1)=0$, and
$A_m(0)\cos(3m\pi/2)=0$. Also
\[
 \int_0^1|A_m'(c)|\,dc
 =\frac2{\pi m}\int_0^{\pi/2}|\cos(m\alpha)|\,d\alpha
 =\frac2{\pi m}.
\]
Thus each paired harmonic contributes at most
$4\varepsilon/(\pi m^2)$. Summing gives $2\pi\varepsilon/3$.
Orbit averaging retains only multiples of $M$, giving the factor
$M^{-2}$. All limiting interchanges follow from these summable bounds.
\end{proof}

\begin{corollary}[The second harmonic cap]\label{S-cor:second-cap-proof}
For odd $N\ge3$ and any $0<\tau<\pi/2$,
\[
 |z_N(g)|\le\frac y{\sin\tau}+\frac\tau4+
                         \frac{2\pi}{3N^2\tau}.
\]
\end{corollary}
\begin{proof}
Repeat the density estimate in Corollary~\ref{S-cor:linear-cap-W} with
$\lambda=1/\sin\tau$. On each end the chord replaces $\lambda\sin v$
by $v/\tau$, so the two-end bound uses $\varepsilon=1/(N\tau)$.
The terms $-\cos\phi$ and the phase penalty combine to $-1$,
cancelling the original $1/N$. The preceding lemma gives the result.
\end{proof}

\begin{lemma}[The off-harmonic orbit bounds]\label{S-lem:orbit-cap-proof}
In a response aligned at odd frequency $k$, let $d$ be odd with $k\nmid d$,
$\nu=d/k$ and $M=2k/\gcd(d-k,2k)\ge2$. For $0<\tau<\pi/2$,
\[
 a_d\le\frac y{\sin\tau}+\frac\tau4+
                        \frac{2\pi}{3M^2\nu^2\tau}.
\]
If $a=\nu\tau<1$, put $b=\sqrt{1-a^2}$, $\rho=a/(1+b)$, and
\[
 f_0(a)=\frac1{1+b},\qquad
 \operatorname{al}_M(a)=
 \frac{(1-\rho^2)^2\rho^{M-2}}{2b(1-\rho^M)}.
\]
Then also
\[
 a_d\le\frac y{\sin\tau}+
                 \frac\tau2\bigl(f_0(a)+\operatorname{al}_M(a)\bigr).
\]
Continuous limits apply when $a=0$.
\end{lemma}
\begin{proof}
Split a period into the $2k$ cells about the switches of $q_k$ and use
$u\in[-\pi/2,\pi/2]$ within each cell. The defect densities $h_j$
satisfy $0\le h_j\le1$ and
\[
 y=\frac1{2k}\sum_j\int h_j(u)|\sin u|\,du.
\]
The reference wave has no $d$th coefficient. Direct integration of its
defect gives the modulus as the maximum over $\beta$ of
\[
 \frac1{2k}\sum_j\int h_j(u)\operatorname{sgn}(u)
 \cos(2\pi j(d-k)/(2k)-\beta-\nu u)\,du.
\]
The phases visit an $M$-point orbit with equal multiplicities.
Subtract $\lambda y$, $\lambda=1/\sin\tau$, and bound the positive
part with $h_j\le1$. On $|u|\le\tau$ replace the cost by $|u|/\tau$;
outside this interval it dominates the kernel.
The two sides of each cell are $S_\varepsilon(\phi)+S_\varepsilon(-\phi)$
divided by $\nu$, where $\varepsilon=1/(\nu\tau)$ and
$\phi=-\theta-\pi/2$. The $\sin\theta$ boundary term averages to zero.
Lemma~\ref{S-lem:oscillatory-cap-remainder} proves the first bound.

For the second, the side whose kernel is nonpositive at zero contributes
nothing, since its increase is at most $\nu|u|<|u|/\tau$.
On the other side use the tangent to the cosine while it is positive.
The resulting positive triangular area is at most
\[
 \frac{\tau\cos^2\theta}{2(1-a\sin\theta)}.
\]
The constant Fourier coefficient of
$\cos^2\theta/(1-a\sin\theta)$ is $f_0(a)$; for $|m|\ge2$
its coefficient modulus is
$(1-\rho^2)^2\rho^{|m|-2}/(4b)$.
For completeness, after $u=\theta-\pi/2$ the Poisson expansion is
\[
 \frac1{1-a\cos u}=\frac1b
       \sum_{j\in\mathbb Z}\rho^{|j|}e^{iju}.
\]
Multiplication by $\sin^2u=(2-e^{2iu}-e^{-2iu})/4$ gives the constant
coefficient $(1-\rho^2)/(2b)=1/(1+b)$ and, for $m\ge2$, the coefficient
\[
 -\frac{(1-\rho^2)^2\rho^{m-2}}{4b}.
\]
This also verifies the displayed coefficient moduli after returning to
$\theta$. The expansion is absolutely convergent for $a<1$.
Summing only the multiples of $M$ bounds the orbit average by
$f_0(a)+\operatorname{al}_M(a)$, as claimed.
\end{proof}

For the endpoint check at zero total defect, fix the top average cost
$s_1>0$ and an admissible $\tau_1$. At a smaller average $s$ use
$\tau(s)=\tau_1\sqrt{s/s_1}$, the \emph{same} price for all three
responses. For this fixed price the cap is affine in each individual
cost, so AM--GM gives the cap at $s$. No concavity of a separately
optimized square-root cap in the three individual costs is assumed.
The domains $0<\tau<\pi/2$ and $\nu\tau<1$ hold throughout
$0<s\le s_1$. The stronger orbit cap with $\tau=c\sqrt s$ divided
by $\sqrt s$ is nondecreasing. Indeed
$\sqrt s/\sin(c\sqrt s)$ increases, and
\[
 f_0+\operatorname{al}_M
 =\frac{1+\rho^2}{2}\left(1+
 \frac{\rho^{M-2}(1+\rho)}{1+\rho+\cdots+\rho^{M-1}}\right)
\]
increases with $\rho$. For $M=2$ the fraction is one; for $M>2$ its
reciprocal is $1+\sum_{j=1}^{M-2}\rho^{-j}/(1+\rho)$ and decreases.
Together with the concavity of the spring and the positive coefficients
of the harmonic loss, this justifies the monotonicity used in the
``from zero'' part of Theorem~\ref{S-D-thm:vertex}.

\section*{Verification and review status}
Independent human peer review has not been completed.
The exact verification data accompanying the three-party proof are part of
that proof, not independent external peer review. This supplement belongs to the same Zenodo version as the main article.

\end{document}